\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Similarity of operators: Borel complexity and the Schroeder-Bernstein problem},pdfauthor={Tejasvi Singh Tomar}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\bE}{\mathbf{E}}
\newcommand{\bF}{\mathbf{F}}
\newcommand{\br}{\mathbf{r}}
\newcommand{\bs}{\mathbf{s}}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf{1}}
\newcommand{\im}{\mathrm{i}}
\newcommand{\ip}[2]{\langle #1, #2\rangle}
\newcommand{\EK}{E_{K_\sigma}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\HS}{\mathrm{HS}}
\DeclareMathOperator{\Arg}{Arg}
\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\dom}{dom}
\DeclareMathOperator{\Tr}{Tr}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Similarity of operators]{Similarity of operators: Borel complexity\\ and the Schroeder--Bernstein problem}
\author{Tejasvi Singh Tomar}
\date{}

\begin{document}

\begin{abstract}
Two bounded operators on Hilbert spaces are similar if they are intertwined by an invertible operator. We show that similarity of operators on a separable infinite-dimensional Hilbert space is a complete analytic equivalence relation, already for nilpotent operators of order three: every analytic equivalence relation on a standard Borel space, for instance isomorphism of separable Banach spaces, has a Borel reduction to it. For compact operators and for operators with square zero, on the other hand, similarity is a Borel relation, and it is Borel bireducible with the complete $K_\sigma$ equivalence relation. We also answer the first of Kaplansky's test problems for similarity, the Schroeder--Bernstein problem, in the negative: there is a compact operator $X$ with $X^3=0$ that is similar to the direct sum of three copies of $X$ but not to the direct sum of two copies. More generally, to the spaces of any countable family of nonzero complex Banach spaces one can assign compact operators with cube zero such that isomorphic spaces correspond to similar operators and direct sums are preserved. Finally, we show that a countable group is amenable if and only if equivalence of its uniformly bounded representations on a separable infinite-dimensional Hilbert space is Borel reducible to the orbit equivalence relation of a Borel action of a Polish group.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Hilbert spaces are complex and separable, and operators are bounded and linear. Two operators $T$ on $H$ and $T'$ on $H'$ are \emph{similar} if $RT=T'R$ for an invertible operator $R:H\to H'$; we also write $T\sim T'$. On finite-dimensional spaces the Jordan form decides whether two operators are similar. On infinite-dimensional spaces there are similarity criteria for special classes, for instance for weighted shifts \cite{Shi74} and for Cowen--Douglas operators \cite{Jia04,JGJ05}. For larger classes coarser relations have been studied: quasisimilarity, with Jordan models for nilpotent operators \cite{ADF76} and for bitriangular operators \cite{DH90}, and equality of the norm closures of similarity classes \cite{AHV82,AFHV84}.

In this paper we ask how complicated the relation of similarity is, and how it behaves with respect to direct sums. In both cases operators with square zero are easy, and nilpotent operators of order three show all difficulties. The following table contains the main results on these two questions; the second column is explained below, and the third column is about the question whether two operators are similar if each of them is similar to a direct summand of the other one.
\begin{center}
\begin{tabular}{lll}
operators $T$ on $\ell^2$&similarity&Schroeder--Bernstein\\\hline
all $T$; all $T$ with $T^3=0$&complete analytic&no\\
compact $T$; compact $T$ with $T^3=0$&complete $K_\sigma$&no\\
all $T$ with $T^2=0$&complete $K_\sigma$&yes
\end{tabular}
\end{center}
So compact operators are much simpler from the first point of view, but not from the second one. Further results are about strongly irreducible operators close to the unilateral shift of infinite multiplicity, Cowen--Douglas operators, abelian groups and semigroups of similarity classes, representations of quivers, systems of subspaces, and uniformly bounded representations of groups.

\subsection*{The complexity of similarity}
We use Borel reductions; see \cite{Kec95,Gao09} for the background. A \emph{standard Borel space} is a set with the $\sigma$-algebra of the Borel sets of a separable complete metric, and a subset of such a space is \emph{analytic} if it is the image of a standard Borel space under a Borel map. We regard $\cB(\ell^2)$ as a standard Borel space with the Borel structure of the strong operator topology. Let $E$ and $E'$ be equivalence relations on standard Borel spaces $Z$ and $Z'$. A \emph{Borel reduction} of $E$ to $E'$ is a Borel map $g:Z\to Z'$ such that $z_1\mathrel Ez_2$ if and only if $g(z_1)\mathrel{E'}g(z_2)$. If there is such a map, then $E$ is \emph{Borel reducible} to $E'$, and the two relations are \emph{Borel bireducible} if each of them is Borel reducible to the other one. The relation $E$ is \emph{analytic} if it is an analytic subset of $Z\times Z$. It is a \emph{complete analytic equivalence relation} if it is analytic and if every analytic equivalence relation on a standard Borel space is Borel reducible to it. Such relations exist, and they are not Borel; see Louveau and Rosendal \cite{LR05}. Ferenczi, Louveau and Rosendal \cite{FLR09} proved that isomorphism of separable Banach spaces is a complete analytic equivalence relation. Unitary equivalence of operators on $\ell^2$, on the other hand, is a Borel relation by results of Hjorth and T\"ornquist \cite{HT12} and of Ding and Gao; see \cite{DG14}.

Let $2^\N$ be the Cantor space. Two operators are \emph{quasisimilar} if they are intertwined in both directions by injective operators with dense range.

\begin{theorem}\label{thm:nil}
Let $E$ be an analytic equivalence relation on $2^\N$, and let $0<\eps<1$. There is a norm continuous map $x\mapsto N_x$ from $2^\N$ to $\cB(\ell^2)$ such that $N_x^3=0$ and $\|N_x\|\le1$ for all $x$ and such that the following holds. If $x\mathrel Ey$, then $RN_x=N_yR$ for an invertible operator $R$ with $\|R-V\|\le\eps$ for some unitary operator $V$. If $x$ and $y$ are not equivalent, then $N_x$ and $N_y$ are not similar. All operators $N_x$ are quasisimilar to the orthogonal sum of infinitely many Jordan blocks of size three.
\end{theorem}

A linear map $N$ with $N^3=0$ on a vector space of any dimension is a direct sum of Jordan blocks of size at most three, so it is determined up to similarity by three cardinal numbers. On a Hilbert space three cardinal numbers determine such an operator up to quasisimilarity, by a theorem of Apostol, Douglas and Foia\c{s} \cite{ADF76}. So the complexity in Theorem~\ref{thm:nil} comes from the condition that $R$ and $R^{-1}$ are bounded.

\begin{corollary}\label{cor:main}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Similarity on $\cB(\ell^2)$ is a complete analytic equivalence relation.
\item There is an operator $N_0$ on $\ell^2$ with $N_0^3=0$ such that the set of all operators that are similar to $N_0$ is a complete analytic set. In particular, it is not Borel, neither for the strong operator topology nor for the norm topology.
\item One can assign to every separable Banach space $X$, given as a closed subspace of $C[0,1]$, in a Borel way an operator $N_X$ on $\ell^2$ with $N_X^3=0$ such that $X$ and $Y$ are isomorphic if and only if $N_X$ and $N_Y$ are similar.
\item For every $c>1$ the set of all pairs $(T,T')$ of operators on $\ell^2$ for which there is an invertible operator $R$ with $RT=T'R$ and $\|R\|\|R^{-1}\|\le c$ is not Borel.
\end{enumerate}
\end{corollary}

For the classification of operators this has the following meaning. The orbits of a Borel action of a Polish group are Borel sets \cite{Kec95}. Since the similarity class of $N_0$ is not a Borel set, similarity of operators is not Borel reducible to the orbit equivalence relation of such an action. Isomorphism of countable structures is a relation of this kind. Hence there is no Borel map $F$ that assigns to every operator $T$ on $\ell^2$ a sequence of numbers, or a countable group or another countable structure, such that $T$ and $T'$ are similar if and only if $F(T)$ and $F(T')$ are equal or isomorphic.

Isomorphism of separable $C^*$-algebras is Borel reducible to the orbit equivalence relation of a Borel action of a Polish group, by a theorem of Elliott, Farah, Paulsen, Rosendal, Toms and T\"ornquist \cite{EFP13}, and by a theorem of Sabok \cite{Sab16} it is the most complicated relation of this kind. So similarity of operators is strictly more complicated than isomorphism of separable $C^*$-algebras: by~(a) the second relation is Borel reducible to the first one, but the first one is not Borel reducible to the second one.

Similarity is itself the orbit equivalence relation of the group of all invertible operators on $\ell^2$, which acts by conjugation, and $(R,T)\mapsto RTR^{-1}$ is a Borel map. Therefore the Borel structure of this group does not come from a Polish group topology.

The operators that are similar to a unitary operator are characterized by a condition on the norms of their powers \cite{SN47}, and the operators that are similar to a contraction by conditions on the norms of matrices of polynomials in the operator \cite{Pau84}. These conditions involve only countably many norms, and therefore they define Borel sets. By~(b) the operators that are similar to $N_0$ cannot be described in this way. For $c=1$ the set in~(d) is unitary equivalence, and it is Borel.

An operator is \emph{strongly irreducible} if it commutes with no idempotent operator except $0$ and $1$. On a finite-dimensional space these are the operators that are similar to one Jordan block. For the role of strongly irreducible operators in infinite dimension see \cite{JW98}. For an open set $\Omega\subseteq\C$ and $n\in\{1,2,\dots,\infty\}$ let $\cB_n(\Omega)$ be the class of all operators $T$ on $\ell^2$ such that for all $z\in\Omega$ the operator $T-z$ is surjective and $\dim\ker(T-z)=n$, and such that the spaces $\ker(T-z)$, $z\in\Omega$, span a dense subspace. For finite $n$ and connected $\Omega$ this is the class of Cowen and Douglas \cite{CD78}.

\begin{theorem}\label{thm:shift}
Let $S$ be the unilateral shift of infinite multiplicity on $\ell^2$, let $E$ be an analytic equivalence relation on $2^\N$, and let $0<\eps<1$. There is a norm continuous map $x\mapsto T_x$ from $2^\N$ to $\cB(\ell^2)$ such that $\|T_x-S\|\le\eps$ for all $x$ and such that the following holds. If $x\mathrel Ey$, then $RT_x=T_yR$ for an invertible operator $R$ with $\|R-V\|\le\eps$ for some unitary operator $V$. If $x$ and $y$ are not equivalent, then $T_x$ and $T_y$ are not similar. All operators $T_x$ are strongly irreducible, and there is an open disc $D$ with center $0$ such that $T_x^*\in\cB_\infty(\Omega)$ for every $x$ and every nonempty open set $\Omega\subseteq D$.
\end{theorem}

If $E$ is a complete analytic equivalence relation, then similarity is a complete analytic equivalence relation on the norm compact set $\{T_x:x\in2^\N\}$, which consists of strongly irreducible operators. It is also a complete analytic equivalence relation on $\cB_\infty(\Omega)$, which is a Borel set by Section~\ref{sec:cd}, for every nonempty bounded open set $\Omega$; for this we use the operators $aT_x^*+b$ with suitable numbers $a>0$ and $b\in\C$.

For several classes similarity is a Borel relation. A relation is $K_\sigma$ if it is a countable union of compact sets. Let $\EK$ be the relation
\[
x\mathrel{\EK}y\iff\sup_j|x_j-y_j|<\infty\qquad\text{on}\quad\prod_{j\ge1}\{0,1,\dots,j\}.
\]
This is a $K_\sigma$ equivalence relation on a compact space, and every $K_\sigma$ equivalence relation is Borel reducible to it, by a theorem of Rosendal \cite{Ros05}. It is called the \emph{complete $K_\sigma$ equivalence relation}.

\begin{theorem}\label{thm:borel}
On each of the following sets of operators on $\ell^2$ similarity is Borel bireducible with the complete $K_\sigma$ equivalence relation. In particular, it is a Borel relation on these sets.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The set of all compact operators.
\item The set of all operators $T$ with $T^2=0$.
\item The class $\cB_n(\Omega)$ for a nonempty bounded open set $\Omega$ and $1\le n<\infty$.
\end{enumerate}
\end{theorem}

So a nilpotent operator of order three whose similarity class is not a Borel set cannot be compact, and the number three in Theorem~\ref{thm:nil} is optimal. The relations in Theorem~\ref{thm:borel} are Borel, but they are not simple. Let $E_1$ be the relation of eventual equality of sequences $(u_i)_{i\ge1}$ of elements $u_i\in2^\N$. This is a $K_\sigma$ equivalence relation, and therefore it is Borel reducible to $\EK$. By a theorem of Kechris and Louveau \cite{KL97} it is not Borel reducible to the orbit equivalence relation of a Borel action of a Polish group. Hence the same is true for similarity on each of the sets in Theorem~\ref{thm:borel}. In particular, there is no Borel map that assigns to every compact operator a countable structure such that two compact operators are similar if and only if their structures are isomorphic. The classes in~(c) have been classified up to similarity in terms of the $K$-theory of commutants by Jiang \cite{Jia04} and by Jiang, Guo and Ji \cite{JGJ05}.

The difference between the orders two and three can also be described with operator ranges. Let $A$ and $B$, and also $A'$ and $B'$, be injective operators on $\ell^2$ with dense range. The operators on $\ell^2\oplus\ell^2\oplus\ell^2$ with the rows $(0,A,0)$, $(0,0,B)$, $(0,0,0)$ and with the rows $(0,A',0)$, $(0,0,B')$, $(0,0,0)$ are similar if and only if there is an invertible operator $R$ with $R\ran A=\ran A'$ and $R\ran AB=\ran A'B'$. The operators $N_x$ in Theorem~\ref{thm:nil} have this form, and so this is a complete analytic equivalence relation on the set of the pairs $(A,B)$. For one operator range the condition $R\ran A=\ran A'$ defines a relation that is Borel reducible to $\EK$, by a theorem of K\"othe \cite{Koe36}; see Section~\ref{sec:sq}.

\subsection*{Direct sums}
An operator $T'$ is similar to a \emph{direct summand} of $T$ if $T\sim T'\oplus S$ for some operator $S$. For $n\ge1$ let $T^{(n)}$ be the orthogonal sum of $n$ copies of $T$, and for $n\ge0$ let $0_n$ be the zero operator on $\C^n$. In the book \cite{Kap54} on infinite abelian groups Kaplansky proposed three problems as a test for a structure theory. They can be formulated for all objects that have direct sums. For similarity of operators they are the following questions.
\begin{enumerate}[label=\textup{(\Roman*)}]
\item Are $T$ and $T'$ similar if each of them is similar to a direct summand of the other one?
\item Are $T$ and $T'$ similar if $T\oplus T\sim T'\oplus T'$?
\item Are $T$ and $T'$ similar if $S\oplus T\sim S\oplus T'$ for an operator $S$ on a finite-dimensional space?
\end{enumerate}
The first one is the Schroeder--Bernstein problem. In~(III) operators on finite-dimensional spaces take the place of finitely generated groups. For abelian groups the answer to~(I) is negative by Sasiada \cite{Sas61}, the answer to~(II) is negative by J\'onsson \cite{Jon57}, and the answer to~(III) is positive by Cohn \cite{Coh56} and Walker \cite{Wal56}. Corner \cite{Cor64} proved that for every $q\ge1$ there is a countable torsion-free abelian group $G$ such that the direct sums of $m$ and of $n$ copies of $G$ are isomorphic if and only if $m-n$ is divisible by $q$. Gowers \cite{Gow96} answered~(I) for Banach spaces in the negative, and Gowers and Maurey \cite{GM97} obtained Banach spaces with the property in Corner's theorem. For the history and for other classes of objects see \cite{AGS21}.

Kadison and Singer \cite{KS57} studied the problems for unitary equivalence of operators. In this case the answers to~(I) and~(II) are positive, and for~(I) one can use the argument in the proof of the Cantor--Bernstein theorem. For similarity this argument does not work, because it leads to an infinite direct sum decomposition whose projections need not be uniformly bounded. Davidson and Herrero \cite{DH90} studied the problems for quasisimilarity of bitriangular operators, and they remarked that the problems were open for similarity, as is reported in \cite{JMSZ26}. For other versions see \cite{Azo95,Ber87}.

Problem~(II) has a positive answer for several classes of operators, for instance if both operators are strongly irreducible and belong to the class of Cowen and Douglas \cite{Jia04}; see also \cite{MRTZ24}. The answer to~(II) in general is negative. This was proved recently by Jiang, Ma, Shi and Zhang \cite{JMSZ26} and by Aouichaoui \cite{Aou26}, in both cases with compact operators. These operators are orthogonal sums of finite matrices with pairwise disjoint spectra and possibly of a zero operator. If such an operator $T$ is similar to $T\oplus S$, then $S$ is a zero operator. Indeed, the nonzero eigenvalues of $T$ have finite multiplicities, and hence $S$ has no nonzero eigenvalues. So $T$ and $T\oplus S$ induce similar operators $T_1$ and $T_1\oplus S$ on the quotients by the closed spans of the root spaces for the nonzero eigenvalues. The operator $T_1$ has finite rank, and by comparing the ranks we get $S=0$. If $T\sim T\oplus0_k$ for some $k\ge1$, then the kernel of $T$ has infinite dimension, and so $T$ has a zero summand on a space of infinite dimension and $T\sim T\oplus0_l$ for all $l$. It follows that the answer to~(I) is positive for these operators. We show that the answer to~(I) is negative in general.

\begin{theorem}\label{thm:A}
Let $q\ge1$. There is a compact operator $A$ on $\ell^2$ with $A^3=0$ such that for all $m,n\ge0$ the operators $A\oplus0_m$ and $A\oplus0_n$ are similar if and only if $m-n$ is divisible by $q$.
\end{theorem}

So for $q=2$ the similarity class of $A$ changes if we add the zero operator on a space of dimension one, but it does not change if we add the zero operator on a space of dimension two. The operators $T=A$ and $T'=A\oplus0_1$ give a negative answer to~(I) and to~(II), because $T'\oplus0_1\sim T$ and $T'\oplus T'\sim T\oplus T$, but $T\not\sim T'$.

\begin{theorem}\label{thm:X}
Let $q\ge1$. There is a compact operator $X$ on $\ell^2$ with $X^3=0$ such that for all $m,n\ge1$ the operators $X^{(m)}$ and $X^{(n)}$ are similar if and only if $m-n$ is divisible by $q$.
\end{theorem}

This is the analogue of Corner's theorem. For $q=2$ the operator $X$ is similar to $X\oplus X\oplus X$ but not to $X\oplus X$. In terms of the commutant $\{X\}'$ the theorem implies that the class of the identity in the group $K_0(\{X\}')$ has the order $q$, because $X^{(n+s)}\sim X^{(s)}$ for some $s\ge1$ if and only if $n$ is divisible by $q$. For these groups and for direct sums of strongly irreducible operators see \cite{CFJ02,JGJ05}. The operators $A$ and $X$ are explicit orthogonal sums of finite matrices. Gowers and Maurey \cite{GM97} also obtained the analogue of Theorem~\ref{thm:A} for Banach spaces: there is a Banach space in which two closed subspaces of finite codimension are isomorphic if and only if the difference of their codimensions is divisible by~$q$. For $q\ge2$ the number three in Theorems~\ref{thm:A} and~\ref{thm:X} is optimal, by the following theorem.

\begin{theorem}\label{thm:two}
Let $T$ and $T'$ be operators with $T^2=0$ and $T'^2=0$. If each of them is similar to a direct summand of the other one, or if $T^{(n)}\sim T'^{(n)}$ for some $n\ge1$, then $T\sim T'$.
\end{theorem}

Problem~(III) has a positive answer for all operators. This follows from known cancellation theorems for modules \cite{Eva73}, applied to modules over the ring of all operators that commute with $S\oplus T\oplus T'$; we give a short direct proof in Section~\ref{sec:third}. So all three problems have the same answers for similarity of operators as for abelian groups. The next theorem shows that every abelian group that is not too large can be realized by similarity classes.

\begin{theorem}\label{thm:gamma}
Let $\Gamma$ be an abelian group, written additively, whose cardinality is at most $2^{\aleph_0}$. There are compact operators $X_\gamma$, $\gamma\in\Gamma$, on $\ell^2$ with $X_\gamma^3=0$ such that $X_\gamma\oplus X_\delta\sim X_{\gamma+\delta}$ for all $\gamma,\delta\in\Gamma$ and such that $X_\gamma\not\sim X_\delta$ for $\gamma\ne\delta$.
\end{theorem}

\begin{corollary}\label{cor:K}
There is a compact operator $T$ on $\ell^2$ with $T^3=0$ such that every abelian group whose cardinality is at most $2^{\aleph_0}$ is isomorphic to a subgroup of $K_0(\{T\}')$.
\end{corollary}

The condition on the cardinality is necessary in Theorem~\ref{thm:gamma}, because there are only $2^{\aleph_0}$ operators on $\ell^2$. The operators in this theorem are orthogonal sums of finite matrices too. The number three is optimal also here if $\Gamma\ne0$: if all $X_\gamma$ have square zero, then $X_\gamma\sim X_0$ for all $\gamma$ by Theorem~\ref{thm:two}, because $X_0\sim X_\gamma\oplus X_{-\gamma}$ and $X_\gamma\sim X_\gamma\oplus X_0$. For a cyclic group of order $q$ the theorem contains Theorem~\ref{thm:X}, for which we give a shorter proof.

The last theorem on direct sums is about arbitrary countable families of objects. A \emph{Banach category} is a category in which the morphisms from an object $E$ to an object $F$ form a complex Banach space, such that the composition is bilinear and $\|gf\|\le\|g\|\|f\|$. Examples are the complex Banach spaces with the bounded operators as morphisms, the operators on Hilbert spaces with the intertwining operators as morphisms, the finitely generated projective modules over a Banach algebra, and the complex vector bundles on a compact space. An object is \emph{nonzero} if its identity is not $0$. For objects $E_1,\dots,E_r$ and $F_1,\dots,F_s$ we write $E_1\oplus\dots\oplus E_r\cong F_1\oplus\dots\oplus F_s$ if there are matrices $(f_{ij})$ and $(g_{ji})$ of morphisms $f_{ij}:E_j\to F_i$ and $g_{ji}:F_i\to E_j$ that are inverse to each other. If the direct sums exist in the category, this means that they are isomorphic.

\begin{theorem}\label{thm:univ}
Let $\mathcal E$ be a countable set of nonzero objects of a Banach category. There are compact operators $X_E$, $E\in\mathcal E$, on $\ell^2$ with $X_E^3=0$ such that for all $r,s\ge1$ and all $E_1,\dots,E_r,F_1,\dots,F_s\in\mathcal E$
\[
X_{E_1}\oplus\dots\oplus X_{E_r}\sim X_{F_1}\oplus\dots\oplus X_{F_s}\iff E_1\oplus\dots\oplus E_r\cong F_1\oplus\dots\oplus F_s .
\]
\end{theorem}

In particular, $X_E$ and $X_F$ are similar if and only if $E$ and $F$ are isomorphic. If the isomorphism classes of the objects in $\mathcal E$ form a semigroup with the direct sum as addition, then this semigroup is isomorphic to a semigroup of similarity classes of compact operators with cube zero. This applies to every countable semigroup of isomorphism classes of nonzero complex Banach spaces and to every countable semigroup of similarity classes of arbitrary operators. By Corollary~\ref{cor:main} and Theorem~\ref{thm:borel} similarity is a much simpler relation for compact operators than for arbitrary operators, but for the direct sums of countably many similarity classes there is no such difference.

For example, by a theorem of Cuntz \cite{Cun81} the free modules with $m$ and with $n$ generators over the Cuntz algebra $\mathcal O_{q+1}$ are isomorphic if and only if $m-n$ is divisible by $q$; here $m,n\ge1$. With these modules, or with the Banach spaces of Gowers and Maurey, we get a second proof of Theorem~\ref{thm:X}, but it does not give explicit operators. Corner \cite{Cor63} proved that every countable reduced torsion-free ring is the endomorphism ring of an abelian group, and used this theorem for Kaplansky's problems; see \cite{CG85} for a general form of this method. Theorem~\ref{thm:univ} is an analogue for similarity of operators. Its proof also shows that every separable Banach algebra with unit has a dense subalgebra that is a retract of the commutant of an operator with cube zero; see Remark~\ref{rem:alg}. The next corollary uses results on $C^*$-algebras and on vector bundles.

\begin{corollary}\label{cor:cyc}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\mathcal S$ be a countable commutative semigroup that is \emph{separative}, which means that $x+x=x+y=y+y$ implies $x=y$. Then $\mathcal S$ is isomorphic to a semigroup of similarity classes of compact operators on $\ell^2$ with cube zero.
\item There are compact operators $T$ and $T'$ on $\ell^2$ with $T^3=0$ and $T'^3=0$ such that $T\oplus T\sim T\oplus T'\sim T'\oplus T'$ but $T\not\sim T'$.
\item Let $n,q\ge1$. There is a compact operator $X$ on $\ell^2$ with $X^3=0$ such that for all $m,m'\ge1$ with $m\ne m'$ the operators $X^{(m)}$ and $X^{(m')}$ are similar if and only if $m,m'\ge n$ and $m-m'$ is divisible by $q$.
\end{enumerate}
\end{corollary}

All cancellative commutative semigroups, in particular all abelian groups, and all semilattices are separative; for the role of this property in the theory of projective modules see \cite{AGOP98}. By~(b) the similarity classes of compact operators with cube zero do not form a separative semigroup, while the similarity classes of operators with square zero do so by Theorem~\ref{thm:two}. For countable abelian groups statement~(a) is contained in Theorem~\ref{thm:gamma}, and for $n=1$ statement~(c) is Theorem~\ref{thm:X}. By~(c) every finite semigroup with one generator occurs, and the commutant of $X$ is a ring of module type $(n,q)$ in the sense of Leavitt \cite{Lea62}. For countable Boolean algebras Ketonen \cite{Ket78} proved that all countable commutative semigroups occur, and representations of commutative semigroups by sums or products in other categories were studied by Trnkov\'a \cite{Trn75} and others. We do not know whether all countable commutative semigroups occur for similarity of operators; see Section~\ref{sec:quest}.

\subsection*{Quivers, subspaces and representations of groups}
A \emph{quiver} consists of a set of vertices and a set of arrows between vertices; loops and several arrows between two vertices are allowed. A \emph{representation} of a quiver on Hilbert spaces assigns a Hilbert space $H_v$ to every vertex $v$ and an operator $T_a:H_v\to H_w$ to every arrow $a$ from $v$ to $w$. Two representations are \emph{isomorphic} if there are invertible operators $R_v:H_v\to H_v'$ with $R_wT_a=T_a'R_v$ for every arrow $a$ from $v$ to $w$. For representations on finite-dimensional spaces the quivers fall into three classes, finite type, tame type and wild type; the quivers of finite type were found by Gabriel \cite{Gab72}. Representations on infinite-dimensional Hilbert spaces were studied by Enomoto and Watatani \cite{EW09}. If the quiver has arrows, then there are only two cases for the complexity of the isomorphism relation, and for representations by compact operators there is only one.

\begin{theorem}\label{thm:quiver}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\mathcal Q$ be a finite connected quiver with at least one arrow. If $\mathcal Q$ has exactly one arrow and no loop, then isomorphism of representations of $\mathcal Q$ on Hilbert spaces is Borel bireducible with the complete $K_\sigma$ equivalence relation, and it is a Borel relation. In all other cases it is a complete analytic equivalence relation.
\item Let $\mathcal Q$ be a quiver with finitely many vertices and with at least one and at most countably many arrows. Isomorphism of representations of $\mathcal Q$ by compact operators on Hilbert spaces is Borel bireducible with the complete $K_\sigma$ equivalence relation. In particular, it is a Borel relation.
\end{enumerate}
\end{theorem}

Already the connected quivers with three vertices and two arrows, which are of finite type, belong to the second case in~(a). On the other hand, by~(b) the classification of sequences of compact operators up to simultaneous similarity is not more complex than the classification of one compact operator.

\begin{corollary}\label{cor:sub}
The following are complete analytic equivalence relations.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Isomorphism of triples of closed subspaces of $\ell^2$, where $(L_1,L_2,L_3)$ and $(L_1',L_2',L_3')$ are isomorphic if there is an invertible operator $R$ on $\ell^2$ with $RL_j=L_j'$ for $j=1,2,3$.
\item Simultaneous similarity of pairs of idempotent operators on $\ell^2$.
\end{enumerate}
\end{corollary}

On a finite-dimensional space triples of subspaces are determined up to isomorphism by nine numbers; see Brenner \cite{Bre67}. The relative position of three and four subspaces of an infinite-dimensional Hilbert space was studied in \cite{EW06,EW19}.

A \emph{representation} $\pi$ of a locally compact group $G$ on a Hilbert space is a homomorphism into the group of invertible operators that is continuous for the strong operator topology; it need not be unitary. It is \emph{uniformly bounded} if the norms of all operators $\pi(g)$, $g\in G$, have a common bound. Two representations are \emph{equivalent} if they are intertwined by an invertible operator. Equivalence of unitary representations on $\ell^2$ is a Borel relation by \cite{HT12}.

\begin{theorem}\label{thm:groups}
Let $G$ be a second countable locally compact group.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $G$ has a continuous homomorphism $\varphi\ne0$ to $\R$, then equivalence of representations of $G$ on $\ell^2$ is a complete analytic equivalence relation.
\item If $G$ has a continuous homomorphism onto a discrete group that is acylindrically hyperbolic, then equivalence of uniformly bounded representations of $G$ on $\ell^2$ is a complete analytic equivalence relation.
\item If $G$ is amenable, then equivalence of uniformly bounded representations of $G$ on $\ell^2$ is Borel reducible to unitary equivalence of unitary representations. In particular, it is a Borel relation.
\item If $G$ is discrete and not amenable, then the complete $K_\sigma$ equivalence relation is Borel reducible to equivalence of uniformly bounded representations of $G$ on $\ell^2$. For every $\eta>0$ there is such a reduction whose values are representations $\pi$ with $\sup_g\|\pi(g)\|\le1+\eta$ that are extensions of a countable multiple of the left regular representation by the same multiple.
\end{enumerate}
\end{theorem}

Equivalence of representations on $\ell^2$ is the orbit equivalence relation of the group of all invertible operators, which is not separable in the norm topology. If $G$ is amenable, then by~(c) the unitary group of $\ell^2$, a Polish group for the strong operator topology, can take its place. If $G$ is countable and not amenable, then by~(d) no Polish group can, because $\EK$ is not Borel reducible to the orbit equivalence relation of a Borel action of a Polish group, as we have seen after Theorem~\ref{thm:borel}. So a countable group $G$ is amenable if and only if equivalence of its uniformly bounded representations on $\ell^2$ is Borel reducible to the orbit equivalence relation of a Borel action of a Polish group.

The class of acylindrically hyperbolic groups was introduced by Osin \cite{Osi16}. It contains, for instance, the nonabelian free groups, all hyperbolic groups that are not virtually cyclic, all but finitely many mapping class groups of punctured closed surfaces, and the groups of outer automorphisms of the nonabelian free groups of finite rank. Statement~(c) follows from the result on unitary representations and from the theorem of Day \cite{Day50} and Dixmier \cite{Dix50} that every uniformly bounded representation of an amenable group is equivalent to a unitary representation. For discrete groups the converse of this theorem was proved recently by OpenAI \cite{OAI26}: if every uniformly bounded representation of a discrete group on a Hilbert space is equivalent to a unitary representation, then the group is amenable. For the history of this problem of Dixmier see \cite{Pis96}. The proof of~(d) is based on the construction in \cite{OAI26}; see Section~\ref{sec:amen}. The conclusion of~(a) is also true for all groups that are not of type~I; this follows from results in \cite{TomC}, see Remark~\ref{rem:typeI}.

\subsection*{Relation to earlier work}
The results of this paper are new, as far as we know, and we do not know of earlier work on the complexity of similarity of operators. For unitary equivalence see Kechris and Sofronidis \cite{KS01} and \cite{HT12,DG14}. Smythe \cite{Smy17} studied equality of operators modulo operators of finite rank, modulo a Schatten class and modulo compact operators. These relations are Borel. By Corollary~\ref{cor:main}(a) each of them is Borel reducible to similarity, and similarity is Borel reducible to none of them, because a relation that is Borel reducible to a Borel relation is itself Borel. Ando and Matsuzawa studied unitary equivalence modulo compact operators \cite{AM15b} and the domains of unbounded self-adjoint operators \cite{AM15a}.

That similarity is not Borel reducible to the orbit equivalence relation of a Borel action of a Polish group can also be seen without Theorem~\ref{thm:nil}. By a theorem of Shields \cite{Shi74} two unilateral weighted shifts with positive weights are similar if and only if the quotients of the products of their first $n$ weights are bounded above and below. The relation $\EK$ is Borel reducible to similarity of such shifts; see Section~\ref{sec:cd}. As we have seen after Theorem~\ref{thm:borel}, $\EK$ is not Borel reducible to such an orbit equivalence relation.

The similarity criterion for operators with square zero in Section~\ref{sec:sq} is essentially due to K\"othe \cite{Koe36}; see Fillmore and Williams \cite{FW71}. With the same criterion Ando and Matsuzawa \cite{AM15a} proved that a relation between domains is Borel reducible to a $K_\sigma$ relation, and our proof of Theorem~\ref{thm:borel}(b) answers a question that they left open; see Remark~\ref{rem:dom}. Williams \cite{Wil76} found similarity invariants for a class of nilpotent operators. For unitary equivalence the step from order two to order three is elementary: operators with $T^2=0$ are described by the multiplicity theory of $|T|$, and the operators on $\ell^2\oplus\ell^2\oplus\ell^2$ with the rows $(0,1,A)$, $(0,0,1)$, $(0,0,0)$ are unitarily equivalent if and only if the operators $A$ are; for problems of this type see \cite{KS00}.

\subsection*{The idea of the proofs}
Let $E$ be an analytic equivalence relation on $2^\N$. It is given by a tree: $x\mathrel Ey$ holds if and only if the part of the tree that belongs to $x$ and $y$ has an infinite branch. The operators $R$ with $RT=T'R$ and $\|R\|\le1$ form a weakly compact set, and the solutions $R\ne0$ in this set are a countable union of weakly compact sets. Therefore the existence of a solution $R\ne0$ is a Borel condition on $(T,T')$, and all the complexity has to come from the condition that $R$ is invertible.

We consider multiplications by functions $f$ on an infinite-dimensional torus $\T^I$, where $I$ is a level of the tree. If $|f|\ge c>0$ and if $f$ is Lipschitz continuous along the rotations of $\T^I$, with respect to the Euclidean norm, then $f$ has a winding number $a_\rho\in\Z$ in every coordinate $\rho\in I$, and the vector $a=(a_\rho)$ has finite support and is bounded in terms of the Lipschitz constant and $c$. This is Lemma~\ref{lem:index}. The proof uses the Poincar\'e inequality with a constant that does not depend on the dimension. Weak compactness does not help here: the coordinate functions $\omega\mapsto\omega_\rho$, $\rho\in I$, are invertible solutions with uniform constants, but if $I$ is infinite, they converge weakly to $0$. Neighboring levels of the tree are linked by a homotopy that has to be Lipschitz continuous only along certain rotations. It forces the winding numbers to form an integer flow on the tree. A bounded real flow on a tree need not be a finite combination of infinite branches, but a bounded integer flow is one.

An estimate $\|UM-MU\|\le C\tau$ for a unitary operator $U$ and a multiplication operator $M$ says that $UM-MU=\tau Z$ with $\|Z\|\le C$, and this equation can be written as an intertwining relation for the operator with the rows $(M,Z)$ and $(0,M)$ on $H\oplus H$. In this way we obtain a sequence $A(x)$ of operators for every $x\in2^\N$ such that $A(x)$ and $A(y)$ are simultaneously similar if and only if $x\mathrel Ey$; see Proposition~\ref{prop:sys}. In Section~\ref{sec:three} a sequence of operators is coded into one nilpotent operator of order three. This operator contains two diagonal operators with rapidly decreasing entries. They force many entries of the matrix of an intertwining operator to be small. The remaining equations link neighboring diagonal entries, so that the diagonal entries converge, and the limit intertwines the two sequences. In Section~\ref{sec:shift} we use weighted shifts whose weights are exponentials of small multiples of the given operators, and Liouville's theorem.

For Theorem~\ref{thm:borel}(a),~(c) and Theorem~\ref{thm:quiver}(b) we give a criterion for the orbit equivalence relation of a group of invertible operators to be Borel reducible to $\EK$ (Lemma~\ref{lem:crit}). It uses the distances, measured by the norms of $R$ and $R^{-1}$, from a point to the sets of a countable basis. The main point is the following. Let $T$ and $T'$ be compact, and let $R_mTR_m^{-1}\to T'$ in norm, where $R_m$ and $R_m^{-1}$ are uniformly bounded. A weak limit $R$ of the operators $R_m$ satisfies $RT=T'R$, but it need not be invertible, and $T$ and $T'$ need not be similar. An example is the operator $T=\operatorname{diag}(1,\frac12,\frac13,\dots)$ with $T'=T\oplus0$ on $\ell^2\oplus\C$ and with unitary operators $R_m$ that move the $m$-th basis vector to the last coordinate and keep the order of the other basis vectors. We consider the compressions of the identity to operators from $\ker T$ to $(\ran T)^\perp$ and from $\ker T'$ to $(\ran T')^\perp$. If they are compact, then $R$ is a Fredholm operator, and it is invertible if the compressions and the projections onto the kernels for $R_mTR_m^{-1}$ converge to those for $T'$. If they are not compact, then $T$ and $T'$ are similar to $T\oplus0$ and $T'\oplus0$ on $\ell^2\oplus\ell^2$, and the summands $0$ make up for the difference between $R$ and an invertible operator.

The operator $A$ in Theorem~\ref{thm:A} is the orthogonal sum of blocks with the index $j\in\Z$. The $j$-th block contains three copies of $\C^q$ with $h_j\to f_j\to p_j\to0$, and for $j\ge0$ a fourth copy with $g_j\to p_j$. So the vectors $e_j=f_j-g_j$ with $j\ge0$ belong to the kernel of $A$. The norms of $h_j,f_j,p_j,g_j$ are chosen such that they change only by bounded factors if $j$ is replaced by $j+1$. Therefore the shift $j\mapsto j+1$ gives a similarity from $A\oplus0_q$ to $A$, where the space of $0_q$ is mapped onto the space of all vectors $e_0$. On the other hand, the norm of $g_j$ tends to $0$ for $j\to\infty$. So an intertwining operator acts in almost the same way on $e_j$ and on $f_j$ for large $j$, and it has to respect the four norms on the copies of $\C^q$. The norms of $h_j$ and $g_j$ become more and more anisotropic along two opposite flags in $\C^q$, and the norm of $p_j$ singles out one vector in general position. An operator on $\C^q$ that preserves two opposite flags and the line spanned by such a vector is a scalar. Therefore an intertwining operator has the form $\bs\otimes1$ on $\ell^2(\N)\otimes\C^q$, up to a compact operator. The dimension of a zero summand that can be absorbed is, up to the sign, the Fredholm index of such an operator, and it is divisible by $q$.

For Theorem~\ref{thm:gamma} we use blocks with the index $j\in\N$, which we divide into long strips. In the $k$-th strip the copies of $\C^q$ are replaced by copies of $\C^{q_k}$, and the norms are isotropic at both ends of the strip and more and more anisotropic towards the middle. So an intertwining operator has nearly the form $s\otimes1$ in the middle of the $k$-th strip if $k$ is large. It follows that the total dimension of the spaces of the vectors $f_j$ below the middle of the strip is determined modulo $q_k$ by the similarity class for all large $k$. At the first level of a strip the dimension is arbitrary, so that every residue class modulo $q_k$ occurs. This gives invariants in the group $\prod_k\Z/q_k$ modulo $\bigoplus_k\Z/q_k$, and for $q_k=k$ this group contains all abelian groups of cardinality at most $2^{\aleph_0}$.

For Theorem~\ref{thm:univ} we assign to every object $E\in\mathcal E$ a Hilbert space whose elements are morphisms with the target $E$. The morphisms from a given countable set act on these spaces from the left and from the right by composition. We regard the action from the right as a sequence of operators. Then every morphism $E\to F$ from the countable set gives an intertwining operator, and conversely an intertwining operator $W$ is the composition with the morphism $W(1_E)$; this is the argument of the Yoneda lemma. The sequences are coded as in Section~\ref{sec:three}, but with a compact weight. An invertible intertwining operator can be lifted to the compact operators if it and its inverse are compatible with the weights, and by an averaging argument there are weights that are compatible with countably many given operators. For Theorem~\ref{thm:groups}(b) we use two bounded cocycles $D_1$ and $D_2$ of a free group with values in the operators between two unitary representations, which are linearly independent modulo inner cocycles. An operator $T$ is coded by the cocycle $D_1\otimes1+D_2\otimes T$. This gives a representation of the free group, and we induce it to a group in which the free group is almost malnormal, up to a finite factor. For Theorem~\ref{thm:groups}(d) we use operators $T_j$ on the spaces $\ell^2(G;\C^{k_j})$ from \cite{OAI26}. The differences between $T_j$ and its conjugates by left translations are bounded, but the distance of $T_j$ from the operators that commute with the left translations tends to infinity. A sequence $s$ is coded by a rescaling of these operators with the factors $2^{-s_j}$. An intertwining operator can mix the blocks. The blocks before the $j$-th block are too small to contain a large part of it, since $k_i$ is much smaller than $k_j$ for $i<j$, and the later blocks are excluded by a compactness argument in the $j$-th block.

Sections~\ref{sec:torus}--\ref{sec:shift} contain the proofs of Theorems~\ref{thm:nil} and~\ref{thm:shift} and of Corollary~\ref{cor:main}, Sections~\ref{sec:sq} and~\ref{sec:compact} those of Theorems~\ref{thm:borel}, \ref{thm:two} and~\ref{thm:quiver}(b). Sections~\ref{sec:sb}--\ref{sec:univ} are about direct sums and contain the proofs of Theorems~\ref{thm:A}, \ref{thm:X}, \ref{thm:gamma} and~\ref{thm:univ} and of their corollaries; they can be read independently of the preceding sections, except that Section~\ref{sec:univ} uses the coding of Section~\ref{sec:three}. Theorem~\ref{thm:quiver}(a) and Corollary~\ref{cor:sub} are proved in Section~\ref{sec:quiver}, Theorem~\ref{thm:groups} is proved in Section~\ref{sec:groups}, and Section~\ref{sec:quest} contains questions.

\subsection*{Conventions}
We write $\cB(H)$ for the algebra of all operators on $H$ and $\cK(H)$ for the ideal of compact operators. A \emph{projection} is an orthogonal projection. The strong and the weak operator topology define the same Borel structure on $\cB(\ell^2)$, and every norm continuous map from a compact metrizable space to $\cB(\ell^2)$ is Borel. The space $\cK(\ell^2)$ is norm separable, and its inclusion into $\cB(\ell^2)$ is continuous for the strong operator topology. Hence $\cK(\ell^2)$ is a Borel subset of $\cB(\ell^2)$, and on it the norm topology defines the same Borel structure \cite{Kec95}. If $E'$ is an analytic equivalence relation and if every analytic equivalence relation on $2^\N$ is Borel reducible to $E'$, then $E'$ is a complete analytic equivalence relation: every standard Borel space is Borel isomorphic to a Borel subset $Z$ of $2^\N$, and if $E$ is an analytic equivalence relation on $Z$, then the union of $E$ with the equality relation is an analytic equivalence relation on $2^\N$. Similarity on $\cB(\ell^2)$ is analytic, because it is the projection of the Borel set of all $(T,T',R,R')$ with $RR'=R'R=1$ and $RT=T'R$; the same is true for the other relations in this paper. For a finite or infinite sequence $x$ we write $x|n$ for its first $n$ terms.

\section{Functions on the infinite torus}\label{sec:torus}

\subsection{Regular representatives}

\begin{lemma}\label{lem:reg}
Let $\cG$ be a real vector space of at most countable dimension that acts on a standard probability space $\Omega$ by measure preserving transformations $\Phi_g$, $g\in \cG$, such that $(g,\omega)\mapsto\Phi_g\omega$ is Borel measurable on $\cG'\times\Omega$ for every finite-dimensional subspace $\cG'$ of $\cG$. Let $F\in L^\infty(\Omega)$, and let $p$ be a seminorm on $\cG$ with $\|F\circ\Phi_g-F\|_\infty\le p(g)$ for all $g\in \cG$. Then there are a function $\tilde F$ that is equal to $F$ almost everywhere and a $\cG$-invariant set $\Omega'\subseteq\Omega$ of full measure such that $|\tilde F(\Phi_g\omega)-\tilde F(\omega)|\le p(g)$ for all $\omega\in\Omega'$ and $g\in \cG$.
\end{lemma}

\begin{proof}
Let $\cG_1\subseteq \cG_2\subseteq\cdots$ be finite-dimensional subspaces with union $\cG$, and let $F$ be a bounded Borel function. Fix $d$. For $n\ge1$ let $\varphi_n$ be a continuous probability density on $\cG_d$ whose support is a compact subset of $\{g:p(g)\le1/n\}$, and let $F_n(\omega)=\int_{\cG_d}F(\Phi_g\omega)\varphi_n(g)\,dg$. This function is continuous along the orbits of $\cG_d$, and $\|F_n-F\|_\infty\le1/n$. Therefore $|F_n-F_m|\le1/n+1/m$ outside of a null set. By Fubini's theorem there is a $\cG_d$-invariant set $Y_d$ of full measure such that for $\omega\in Y_d$ these inequalities hold at $\Phi_g\omega$ for almost all $g\in \cG_d$, and by continuity they hold for all $g\in \cG_d$. Hence $F^{(d)}=\lim_nF_n$ exists on $Y_d$, it is continuous along the orbits of $\cG_d$ in $Y_d$, and it is equal to $F$ almost everywhere.

Let $Y$ be the set of all $\omega\in\bigcap_dY_d$ with $F^{(d)}(\omega)=F(\omega)$ for all $d$, and let $\Omega_1$ be the set of all $\omega$ such that for all sufficiently large $d$ we have $\Phi_g\omega\in Y$ for almost all $g\in \cG_d$. Both sets have full measure, and $\Omega_1$ is $\cG$-invariant. Let $\omega\in\Omega_1$, and let $d\le d'$ be sufficiently large. Then $\omega\in Y_d\cap Y_{d'}$, since these sets are invariant under $\cG_d$. The functions $F^{(d)}$ and $F^{(d')}$ are continuous on the $\cG_d$-orbit of $\omega$, and they agree at $\Phi_g\omega$ for almost all $g\in \cG_d$. So $F^{(d)}(\omega)=F^{(d')}(\omega)$, and we can define $\tilde F(\omega)=F^{(d)}(\omega)$ for large $d$; outside of $\Omega_1$ let $\tilde F=F$. Then $\tilde F=F$ almost everywhere, and $\tilde F$ is continuous along the orbits of every $\cG_d$ in $\Omega_1$. Let $Z_d$ be the set of all $\omega\in\Omega_1$ with $|\tilde F(\Phi_{g+h}\omega)-\tilde F(\Phi_h\omega)|\le p(g)$ for all $g,h\in \cG_d$. By Fubini's theorem and continuity it has full measure. The sets $Z_d$ decrease and $Z_d$ is invariant under $\cG_d$, so $\Omega'=\bigcap_dZ_d$ is $\cG$-invariant.
\end{proof}

We say that a bounded measurable function $F$ is \emph{regular} for the action of $\cG$ and the seminorm $p$ if there is a $\cG$-invariant set $\Omega'$ of full measure with $|F(\Phi_g\omega)-F(\omega)|\le p(g)$ for all $\omega\in\Omega'$ and $g\in\cG$. So under the assumptions of Lemma~\ref{lem:reg} the function $F$ has a regular representative $\tilde F$.

\subsection{Rotations}
Let $\T=\{z\in\C:|z|=1\}$. For a countable set $I$ let $\T^I$ carry the normalized Haar measure. Let $\R^{(I)}$ and $\Z^{(I)}$ be the sets of all vectors with finite support in $\R^I$ and $\Z^I$, and let $|h|=(\sum_\rho h_\rho^2)^{1/2}$ for $h\in\R^{(I)}$. The elements of $I$ are denoted by Greek letters, and $\im$ is the imaginary unit. For $b\in\R^I$ let
\[
\alpha_b:\T^I\to\T^I,\qquad(\alpha_b\omega)_\rho=e^{\im b_\rho}\omega_\rho .
\]
The support of $b$ may be infinite. These maps preserve the measure, $\alpha_{b+b'}=\alpha_b\alpha_{b'}$, and $\alpha_{2\pi b}$ is the identity for $b\in\Z^I$. For $a\in\Z^{(I)}$ let $\chi_a(\omega)=\prod_\rho\omega_\rho^{a_\rho}$, so that
\[
\chi_a\circ \alpha_b=e^{\im \ip ab}\chi_a,\qquad\ip ab=\sum_\rho a_\rho b_\rho .
\]
The functions $\chi_a$ form an orthonormal basis of $L^2(\T^I)$. By comparing Fourier coefficients we see that
\begin{equation}\label{eq:erg}
\text{a function in $L^1(\T^I)$ that is invariant under $\alpha_h$ for all $h\in\R^{(I)}$ is constant.}
\end{equation}

\begin{lemma}\label{lem:index}
Let $f\in L^\infty(\T^I)$, let $c>0$ and $C\ge0$, and suppose that $|f|\ge c$ and that $\|f\circ \alpha_h-f\|_\infty\le C|h|$ for all $h\in\R^{(I)}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There are $a\in\Z^{(I)}$ with $|a|\le2C/c$ and a real function $\ell\in L^2(\T^I)$ with $f/|f|=\chi_ae^{\im \ell}$.
\item Let $b\in\Z^I$, and suppose that $\|f\circ \alpha_{tb}-f\|_\infty\le C'|t|$ for all $t\in\R$. Let $f$ be regular, as is possible by Lemma~\ref{lem:reg}, for the action $(h,t)\mapsto \alpha_{h+tb}$ of $\R^{(I)}\times\R$ and the seminorm $C|h|+C'|t|$. Then for almost every $\omega$ the closed curve $t\mapsto f(\alpha_{tb}\omega)$, $0\le t\le2\pi$, in $\C\setminus\{0\}$ has the winding number $\ip ab$.
\end{enumerate}
\end{lemma}

In particular, $a$ is determined by $f$, since $a_\rho$ is the winding number for the unit vector $b=e_\rho$, $\rho\in I$. We call $\ind(f)=a$ the \emph{index} of $f$. It does not depend on the choice of a regular representative, because two regular representatives agree on the whole orbit $\{\alpha_{te_\rho}\omega:t\in\R\}$ for almost every $\omega$.

\begin{remark}
It is essential that $|h|$ is the Euclidean norm. For the norm $\sum_\rho|h_\rho|$ all functions $\chi_a$ with $a_\rho\in\{0,1\}$ satisfy the estimate with $C=1$, and there is no bound for $|a|$.
\end{remark}

\begin{proof}[Proof of Lemma~\ref{lem:index}]
Let $\cG=\R^{(I)}$ in~(a) and $\cG=\R^{(I)}\times\R$ in~(b), acting by $\alpha_h$ and by $\alpha_{h+tb}$. By Lemma~\ref{lem:reg} we may assume that $f$ is regular for this action. For a finite-dimensional subspace $\cG'$ of $\cG$ the set of all $\omega$ with $|f|\ge c$ on the whole $\cG'$-orbit of $\omega$ has full measure, by Fubini's theorem and continuity. So there is a $\cG$-invariant set of full measure on which $|f|\ge c$ and on which the Lipschitz estimates for $f$ hold everywhere, and in the following $\omega$ is an element of this set. The functions $\ell$ and $N_t$ below are defined only up to null sets, and statements about them hold for fixed $h$ and $t$ and for almost all $\omega$. Let $u=f/|f|$, $C_1=2C/c$ and $C_1'=2C'/c$. Since $\bigl|z/|z|-z'/|z'|\bigr|\le2|z-z'|/|z|$, the function $u$ is regular for the seminorm $C_1|h|$ in~(a) and $C_1|h|+C_1'|t|$ in~(b).

(a) The function $h\mapsto u(\alpha_h\omega)$ on $\R^{(I)}$ is Lipschitz continuous with the constant $C_1$. Hence there is a unique function $\Theta(\cdot,\omega):\R^{(I)}\to\R$ that is continuous on finite-dimensional subspaces and satisfies $\Theta(0,\omega)=0$ and $u(\alpha_h\omega)=u(\omega)e^{\im \Theta(h,\omega)}$. It is Lipschitz continuous with the constant $C_1$. For an integer $m>C_1|h|$ we have $\Theta(h,\omega)=\sum_{j<m}\Arg\bigl(u(\alpha_{(j+1)h/m}\omega)\overline{u(\alpha_{jh/m}\omega)}\bigr)$ with the principal value $\Arg$ of the argument, so $\Theta$ is measurable in $(h,\omega)$ for $h$ in finite-dimensional subspaces. By uniqueness,
\begin{equation}\label{eq:coc}
\Theta(h+h',\omega)=\Theta(h,\alpha_{h'}\omega)+\Theta(h',\omega)\qquad(h,h'\in\R^{(I)}).
\end{equation}
Let $g\in2\pi\Z^{(I)}$. Then $\alpha_g$ is the identity, so $\Theta(g,\omega)\in2\pi\Z$. We apply \eqref{eq:coc} to $g+h=h+g$ and get $\Theta(g,\alpha_h\omega)+\Theta(h,\omega)=\Theta(h,\omega)+\Theta(g,\omega)$. Hence $\Theta(g,\cdot)$ is invariant under all $\alpha_h$, and by \eqref{eq:erg} it is constant. Let $a_\rho=\Theta(2\pi e_\rho)/2\pi\in\Z$ for $\rho\in I$. By \eqref{eq:coc} we have $\Theta(2\pi m)=2\pi\ip am$ for $m\in\Z^{(I)}$, and hence $|\ip am|\le C_1|m|$. If $m$ is the restriction of $a$ to a finite subset of $I$, this gives $|m|^2\le C_1|m|$. So $|a|\le C_1$, and since the numbers $a_\rho$ are integers, $a$ has finite support.

The function $\Theta_0(h,\omega)=\Theta(h,\omega)-\ip ah$ also satisfies \eqref{eq:coc}, and we have $\Theta_0(h+2\pi m,\omega)=\Theta_0(h,\omega)$ for $m\in\Z^{(I)}$. For a finite set $I'\subseteq I$ let $\ell_{I'}(\omega)$ be minus the mean value of $\Theta_0(h,\omega)$ over $h$ in the torus $(\R/2\pi\Z)^{I'}$. By \eqref{eq:coc},
\begin{equation}\label{eq:lK}
\ell_{I'}(\alpha_k\omega)=\ell_{I'}(\omega)+\Theta_0(k,\omega)\qquad(k\in\R^{I'}).
\end{equation}
Therefore the function $k\mapsto\ell_{I'}(\alpha_k\omega)$ on the torus $(\R/2\pi\Z)^{I'}$ has the mean value $0$, and it is Lipschitz continuous with the constant $C_1+|a|\le2C_1$. By the Poincar\'e inequality, in which the constant is $1$ for this torus in every dimension, the mean value of $|\ell_{I'}(\alpha_k\omega)|^2$ over $k$ is at most $4C_1^2$. Integration over $\omega$ gives $\|\ell_{I'}\|_2\le2C_1$ for all $I'$. Let $I_1'\subseteq I_2'\subseteq\cdots$ be finite sets with union $I$, and let $\ell$ be a weak limit point of the sequence $(\ell_{I_j'})$ in the real space $L^2(\T^I)$. By \eqref{eq:lK}, $\ell\circ \alpha_k=\ell+\Theta_0(k,\cdot)$ for all $k\in\R^{(I)}$. Hence the function $u\,\overline{\chi_a}\,e^{-\im \ell}$ is invariant under all $\alpha_k$, and by \eqref{eq:erg} it is constant. We add a real constant to $\ell$ and obtain~(a).

(b) Let $\hat\Theta(g,\omega)$, $g=(h,t)\in \cG$, be the lift for the action of $\cG=\R^{(I)}\times\R$: it is continuous on finite-dimensional subspaces, $\hat\Theta(0,\omega)=0$ and $u(\alpha_{h+tb}\omega)=u(\omega)e^{\im \hat\Theta(g,\omega)}$. As in~(a), it satisfies the identity \eqref{eq:coc} for the action of $\cG$, and $|\hat\Theta(g,\omega)|\le C_1|h|+C_1'|t|$. For $t=0$ it is the function $\Theta$ of~(a), and by the proof of~(a)
\begin{equation}\label{eq:theta}
\hat\Theta((h,0),\omega)=\ip ah+\ell(\alpha_h\omega)-\ell(\omega).
\end{equation}
Since $b\in\Z^I$, the map $\alpha_{2\pi b}$ is the identity, and as in~(a) we see that $\hat\Theta((0,2\pi),\omega)=2\pi q$ with an integer $q$ that does not depend on $\omega$. This number $q$ is the winding number of the curve. The integral $\int\hat\Theta(g,\omega)\,d\omega$ is additive in $g$ by \eqref{eq:coc} and the invariance of the measure, and it is continuous on finite-dimensional subspaces, so it is linear in $g$. Hence
\begin{equation}\label{eq:mean}
\int\hat\Theta((0,t),\omega)\,d\omega=qt\qquad(t\in\R).
\end{equation}
By~(a) we have $u(\alpha_{tb}\omega)\overline{u(\omega)}=\exp(\im[\ip abt+\ell(\alpha_{tb}\omega)-\ell(\omega)])$, and therefore
\[
\hat\Theta((0,t),\omega)=\ip abt+\ell(\alpha_{tb}\omega)-\ell(\omega)+2\pi N_t(\omega)\qquad\text{with }N_t(\omega)\in\Z .
\]
We apply \eqref{eq:coc} to $(h,0)+(0,t)=(0,t)+(h,0)$ and use \eqref{eq:theta}. This gives $N_t(\alpha_h\omega)=N_t(\omega)$ for all $h\in\R^{(I)}$, and by \eqref{eq:erg} the function $N_t$ is constant. The integral of $\ell\circ \alpha_{tb}-\ell$ is $0$. So \eqref{eq:mean} gives $qt=\ip abt+2\pi N_t$ for all $t\in\R$. Since $N_t$ is an integer for every $t$, it follows that $q=\ip ab$.
\end{proof}

\section{Integer flows on a tree}\label{sec:flows}

Let $E$ be an analytic equivalence relation on $2^\N$. A \emph{tree} is a set of finite sequences that contains all initial segments of its elements, and an \emph{infinite branch} of a tree is an infinite sequence whose finite initial segments all belong to the tree. Since $E$ is an analytic set, there is a tree $\Upsilon$ of finite sequences in $2\times2\times\N$ such that
\begin{equation}\label{eq:tree}
x\mathrel Ey\iff\text{there is }s\in\N^\N\text{ with }(x|n,y|n,s|n)\in\Upsilon\text{ for all }n ;
\end{equation}
see \cite{Kec95}. Here a finite sequence of triples is identified with a triple of finite sequences of the same length. Let $I_n$ be the set of all $\sigma=(v,v',s)\in\Upsilon$ of length $n$, where $v,v'\in2^n$ and $s\in\N^n$. Since $E$ is not empty, $I_0$ has one element. For $\sigma\in I_{n+1}$ let $\sigma^-\in I_n$ be the restriction of $\sigma$ to $n$. For $w\in2^n$ let $b^w\in\{-1,0,1\}^{I_n}$ be the vector with
\[
b^w_\sigma=[v=w]-[v'=w]\qquad(\sigma=(v,v',s)\in I_n),
\]
where $[\,\cdot\,]$ is $1$ if the statement is true, and $0$ otherwise. For $x\in2^\N$ let $\delta_x(w)=1$ if $w$ is an initial segment of $x$, and $\delta_x(w)=0$ otherwise.

\begin{lemma}\label{lem:flow}
Let $a^{(n)}\in\Z^{(I_n)}$, $n\ge0$, be vectors with $\sup_n|a^{(n)}|<\infty$ such that
\begin{equation}\label{eq:flow}
a^{(n)}_\rho=\sum_{\sigma^-=\rho}a^{(n+1)}_\sigma\quad(\rho\in I_n),\qquad\ip{a^{(n)}}{b^w}=\delta_y(w)-\delta_x(w)\quad(w\in2^n)
\end{equation}
for all $n$. Then $x\mathrel Ey$.
\end{lemma}

\begin{proof}
If $\rho\in I_n$ has no successor, then the first equation says that $a^{(n)}_\rho=0$. Since the entries are integers, $\sum_\rho|a^{(n)}_\rho|\le|a^{(n)}|^2$ is bounded. By the first equation this sum does not decrease with $n$. Hence it is constant for $n\ge n_0$, and then $|a^{(n)}_\rho|=\sum_{\sigma^-=\rho}|a^{(n+1)}_\sigma|$ for all $\rho\in I_n$. Hence the number of indices $\rho\in I_n$ with $a^{(n)}_\rho\ne0$ does not decrease for $n\ge n_0$. It is bounded, so it is constant for $n\ge n_1$, and then for every $\rho\in I_n$ with $a^{(n)}_\rho\ne0$ there is exactly one $\sigma\in I_{n+1}$ with $\sigma^-=\rho$ and $a^{(n+1)}_\sigma\ne0$, and $a^{(n+1)}_\sigma=a^{(n)}_\rho$. Therefore there are finitely many infinite branches $(x_j,y_j,s_j)$ of $\Upsilon$ and integers $c_j$ such that $a^{(n)}=\sum_jc_je_{(x_j|n,y_j|n,s_j|n)}$ for $n\ge n_1$. By the second equation,
\[
\delta_y(w)-\delta_x(w)=\sum_jc_j\bigl(\delta_{x_j}(w)-\delta_{y_j}(w)\bigr)
\]
for all $w$ of length $n\ge n_1$, and $x_j\mathrel Ey_j$ by~\eqref{eq:tree}. We choose $n$ so large that different points among $x,y,x_j,y_j$ have different restrictions to $n$. Then we take the sum of these equations over all $w\in2^n$ that are the restriction of a point among $x,y,x_j,y_j$ in the $E$-class of $y$. The right side gives $0$, because $x_j$ and $y_j$ belong to the same class. The left side gives $1$ if $x$ does not belong to the class of $y$. So $x\mathrel Ey$.
\end{proof}

\section{Sequences of operators}\label{sec:ops}

For a Hilbert space $H$ let $\cA(H)$ be the set of all sequences $A=(A_k)_{k\ge1}$ of operators on $H$ with $\|A_k\|\le2$ for all $k$, with the metric $\sup_k\|A_k-B_k\|$. We say that $A,B\in\cA(H)$ are \emph{similar} if there is an invertible operator $X$ on $H$ with $XA_k=B_kX$ for all $k$. In this section we construct for every $x\in2^\N$ a sequence $A(x)$ such that $A(x)$ and $A(y)$ are similar if and only if $x\mathrel Ey$.

We keep the notation of Section~\ref{sec:flows} and fix $\eta\in(0,1]$. Let $\Omega_n=\T^{I_n}$ and $H_n=L^2(\Omega_n)$. Let $\Gamma_n=\R/\Z\times\Omega_n\times\Omega_{n+1}$ with the product measure and with elements $(r,\omega,\omega')$, and let $K_n=L^2(\Gamma_n)$. For $r\in\R/\Z$ let $|r|\in[0,\frac12]$ be the distance to $0$. On $\Gamma_n$ we have the commuting measure preserving flows
\[
\Psi_t(r,\omega,\omega')=(r+t,\omega,\omega'),\qquad\Phi^\rho_t(r,\omega,\omega')=(r,\alpha_{te_\rho}\omega,\alpha_{td^\rho}\omega')\quad(\rho\in I_n),
\]
where $d^\rho\in\{0,1\}^{I_{n+1}}$ is the indicator function of $\{\sigma\in I_{n+1}:\sigma^-=\rho\}$. Thus $\Phi^\rho_t$ multiplies $\omega_\rho$ and all coordinates $\omega'_\sigma$ with $\sigma^-=\rho$ by $e^{\im t}$. For a measure preserving transformation $\Phi$ let $U_\Phi\xi=\xi\circ\Phi^{-1}$, and let $M_f$ be the multiplication by $f$, so that $U_\Phi M_fU_\Phi^{-1}=M_{f\circ\Phi^{-1}}$.

\subsection{Blocks}
The following operators turn an estimate $\|UM-MU\|\le C\tau$ into exact intertwining relations; the constant $C$ becomes a bound for the norm of the intertwining operator. Let $H$ be one of the spaces $H_n$, $K_n$, let $U$ be a unitary operator on $H$, and let $0<\tau\le1$. The \emph{block} of $(H,U,\tau)$ is the space $\hat H=H\oplus H$ with the operators
\[
\iota:H\to \hat H,\ \iota\xi=(\xi,0),\qquad\theta:\hat H\to H,\ \theta(\xi,\xi')=\xi',\qquad Q:H\to \hat H,\ Q\xi=(\eta U\xi,\tau\xi).
\]
If operators $M$ on $H$ and $X$ on $\hat H$ satisfy $X\iota=\iota M$, $\theta X=M\theta$ and $XQ=QM$, then
\begin{equation}\label{eq:block}
X=\begin{pmatrix}M&Z\\0&M\end{pmatrix},\qquad\tau Z=\eta(UM-MU).
\end{equation}
Conversely, if $\tau Z=\eta(UM-MU)$, then this operator $X$ satisfies the three equations.

We also need blocks for boundary values. Let $J:H\to K$ be an isometry from $H\in\{H_n,H_{n+1}\}$ to $K=K_n$, and let $0<\tau\le1$. The block of $(H,K,J,\tau)$ is $\hat H=K\oplus H$ with $\iota\kappa=(\kappa,0)$, $\theta(\kappa,\xi)=\xi$ and $Q\xi=(\eta J\xi,\tau\xi)$. If operators $M$ on $H$, $M'$ on $K$ and $X$ on $\hat H$ satisfy $X\iota=\iota M'$, $\theta X=M\theta$ and $XQ=QM$, then
\begin{equation}\label{eq:bblock}
X=\begin{pmatrix}M'&Z\\0&M\end{pmatrix},\qquad\tau Z=\eta(JM-M'J),
\end{equation}
and conversely.

Let $\cH$ be the orthogonal sum of all spaces $H_n$ and $K_n$, $n\ge0$, and of the following blocks.
\begin{enumerate}[label=\textup{(B\arabic*)}]
\item For all $n$ and all $h\in\Q^{(I_n)}$ with $0<|h|\le1$ the block of $(H_n,U_{\alpha_h},|h|)$.
\item For all $n$ and $j\ge1$ the block of $(K_n,U_{\Psi_t},t)$ with $t=2^{-j}$.
\item For all $n$, $\rho\in I_n$ and $j\ge0$ the block of $(K_n,U_{\Phi^\rho_t},t)$ with $t=2^{-j}$.
\item For all $n$ and $j\ge2$ the blocks of $(H_n,K_n,J,2^{-j})$ and $(H_{n+1},K_n,J',2^{-j})$, where
\[
J\xi(r,\omega,\omega')=2^{(j-1)/2}\one_{\{|r|<2^{-j}\}}\xi(\omega),\qquad J'\xi(r,\omega,\omega')=2^{(j-1)/2}\one_{\{|r-1/2|<2^{-j}\}}\xi(\omega').
\]
\end{enumerate}
For $x\in2^\N$ let $A(x)$ be the sequence that consists of the following operators on $\cH$; all of them are extended by $0$ to the other summands, and their order does not depend on~$x$.
\begin{enumerate}[label=\textup{(O\arabic*)}]
\item The projections onto the summands of $\cH$.
\item On $H_n$ the multiplications by $\omega_\sigma$, $\sigma\in I_n$, and on $K_n$ the multiplications by $e^{2\pi\im r}$, $\omega_\rho$ and $\omega'_\sigma$, for $\rho\in I_n$ and $\sigma\in I_{n+1}$.
\item The operators $\iota$, $\theta$ and $Q$ of all blocks.
\item On $H_n$, for all $w\in2^n$ and $j\ge n$, the operator $e^{\im \delta_x(w)t}U_{\alpha_{tb^w}}$ with $t=2^{-j}$.
\end{enumerate}
All these operators have norm at most $2$. Only the operators in~(O4) depend on $x$. If $x$ and $x'$ have the same restriction to $n$, then the corresponding operators of $A(x)$ and $A(x')$ differ by at most $2^{-n}$ in norm. Therefore $x\mapsto A(x)$ is a continuous map from $2^\N$ to $\cA(\cH)$.

\begin{proposition}\label{prop:sys}
Let $x,y\in2^\N$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $x\mathrel Ey$, then there are an invertible operator $X$ and a unitary operator $V$ on $\cH$ with $XA(x)_k=A(y)_kX$ for all $k$ and $\|X-V\|\le2\pi\eta$.
\item If the sequences $A(x)$ and $A(y)$ are similar, then $x\mathrel Ey$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of \textup{(a)}]
Since $E$ is symmetric, there is $s\in\N^\N$ such that $z=(y,x,s)$ is an infinite branch of $\Upsilon$. Let $z_n=z|n\in I_n$. For $\omega\in\Omega_n$ let $f_n(\omega)=\omega_{z_n}$, and on $\Gamma_n$ let
\[
F_n(r,\omega,\omega')=\omega_{z_n}\exp\bigl(2\im|r|\arg(\omega'_{z_{n+1}}/\omega_{z_n})\bigr),
\]
where $\arg$ has values in $[-\pi,\pi)$. These functions have absolute value $1$. Let $V$ be the operator that is $M_{f_n}$ on $H_n$, $M_{F_n}$ on $K_n$, and the diagonal operator $M\oplus M$ or $M'\oplus M$ on the blocks, where $M$ and $M'$ are the operators on the corresponding spaces. Let $X$ be the operator that agrees with $V$ on all $H_n$ and $K_n$ and that is given by \eqref{eq:block} and \eqref{eq:bblock} on the blocks. We show that $\|Z\|\le2\pi\eta$ for all blocks.

(B1) We have $|f_n\circ \alpha_{-h}-f_n|=|e^{-\im h_{z_n}}-1|\le|h|$.

(B2) The function $r\mapsto2|r|$ is Lipschitz continuous with the constant $2$, so $|F_n\circ\Psi_{-t}-F_n|\le2\pi t$.

(B3) For $\rho=z_n$ the transformation $\Phi^\rho_t$ multiplies $\omega_{z_n}$ and $\omega'_{z_{n+1}}$ by the same number $e^{\im t}$, so $F_n\circ\Phi^\rho_t=e^{\im t}F_n$. For $\rho\ne z_n$ we have $F_n\circ\Phi^\rho_t=F_n$, because $z_{n+1}^-=z_n$.

(B4) We have $|F_n(r,\omega,\omega')-f_n(\omega)|\le2\pi|r|$. Since $F_n(\frac12,\omega,\omega')=\omega'_{z_{n+1}}=f_{n+1}(\omega')$, we also have $|F_n(r,\omega,\omega')-f_{n+1}(\omega')|\le2\pi|r-\frac12|$. So the norms of $JM_{f_n}-M_{F_n}J$ and $J'M_{f_{n+1}}-M_{F_n}J'$ are at most $2\pi2^{-j}$.

Hence $X$ is a bounded operator with $\|X-V\|\le2\pi\eta$. It is invertible, because on every block it is triangular with unitary operators on the diagonal and $\|Z\|\le2\pi\eta$, so that the inverses are uniformly bounded. By construction it satisfies $XA(x)_k=A(y)_kX$ for the operators in (O1), (O2) and~(O3). For the operators in~(O4) let $w\in2^n$ and $U=U_{\alpha_{tb^w}}$. Since $z_n=(y|n,x|n,s|n)$, we have
\[
U^{-1}M_{f_n}U=M_{f_n\circ \alpha_{tb^w}}=e^{\im t(\delta_y(w)-\delta_x(w))}M_{f_n},
\]
and so $M_{f_n}e^{\im \delta_x(w)t}U=e^{\im \delta_y(w)t}UM_{f_n}$. Therefore $XA(x)_k=A(y)_kX$ for all $k$.
\end{proof}

\begin{proof}[Proof of \textup{(b)}]
Let $X$ be an operator with $XA(x)_k=A(y)_kX$ for all $k$, and let $C\ge1$ be a number with $\|X\|\le C$. In the first part of the proof we do not assume that $X$ is invertible; this part is used again in Section~\ref{sec:shift}. By~(O1), $X$ is the direct sum of operators on the summands of $\cH$. By~(O2) the operator on $H_n$ commutes with the multiplications by all $\omega_\sigma$. These are unitary operators that generate the maximal abelian algebra of all multiplications on $H_n$. Hence the operator on $H_n$ is $M_{f_n}$ with $f_n\in L^\infty(\Omega_n)$, and similarly the operator on $K_n$ is $M_{F_n}$ with $F_n\in L^\infty(\Gamma_n)$.

\emph{Lipschitz estimates.} Let $C_2=C/\eta$. By~\eqref{eq:block} and~(B1) we have $\|f_n\circ \alpha_{-h}-f_n\|_\infty\le C_2|h|$ for all $h\in\Q^{(I_n)}$ with $|h|\le1$. By approximation and subdivision this holds for all $h\in\R^{(I_n)}$. In the same way (B2), (B3) and the binary expansion of $t$ give $\|F_n\circ\Psi_t-F_n\|_\infty\le C_2|t|$ and $\|F_n\circ\Phi^\rho_t-F_n\|_\infty\le C_2|t|$ for all $t\in\R$ and $\rho\in I_n$.

\emph{Boundary values.} By Lemma~\ref{lem:reg} we can choose $F_n$ regular for the action of $\R\times\R^{(I_n)}$ by the flows $\Psi$ and $\Phi^\rho$, $\rho\in I_n$, and the seminorm $C_2(|t_0|+\sum_\rho|t_\rho|)$ for $(t_0,(t_\rho))\in\R\times\R^{(I_n)}$. The invariant set of full measure on which the estimates hold everywhere is invariant under $\Psi$, so it has the form $\R/\Z\times Y_n$ with a set $Y_n\subseteq\Omega_n\times\Omega_{n+1}$ of full measure. In particular, the estimates hold for $r=0$ and $r=\frac12$ and all $(\omega,\omega')\in Y_n$. By~\eqref{eq:bblock} and~(B4) we have $\|(F_n-f_n)J\xi\|\le C_22^{-j}\|\xi\|$ for $\xi\in H_n$. So for almost every $\omega$ the mean value of $|F_n(r,\omega,\omega')-f_n(\omega)|^2$ over $\omega'\in\Omega_{n+1}$ and $|r|<2^{-j}$ is at most $C_2^24^{-j}$. We let $j\to\infty$ and get
\begin{equation}\label{eq:bv}
F_n(0,\omega,\omega')=f_n(\omega),\qquad F_n(\tfrac12,\omega,\omega')=f_{n+1}(\omega')\qquad\text{for almost all }(\omega,\omega');
\end{equation}
the second equation follows in the same way.

\emph{The index.} From now on let $X$ be invertible, and let also $\|X^{-1}\|\le C$. Then $1/C\le|f_n|,|F_n|\le C$. By Lemma~\ref{lem:index}(a), $f_n$ has an index $a^{(n)}\in\Z^{(I_n)}$, and $|a^{(n)}|\le2CC_2$ for all $n$.

\emph{The first equation in \eqref{eq:flow}.} Let $\rho\in I_n$ and $d=d^\rho$. By \eqref{eq:bv} and the estimate for $\Phi^\rho_t$ at $r=\frac12$ we have $\|f_{n+1}\circ \alpha_{td}-f_{n+1}\|_\infty\le C_2|t|$ for all $t$. Therefore we can choose $f_{n+1}$ regular for the action $(h,t)\mapsto \alpha_{h+td}$ of $\R^{(I_{n+1})}\times\R$, and we choose $f_n$ regular for the action of $\R^{(I_n)}$. By Fubini's theorem and continuity, for almost all $(\omega,\omega')$ we have
\[
F_n(0,\alpha_{te_\rho}\omega,\alpha_{td}\omega')=f_n(\alpha_{te_\rho}\omega),\qquad F_n(\tfrac12,\alpha_{te_\rho}\omega,\alpha_{td}\omega')=f_{n+1}(\alpha_{td}\omega')\qquad\text{for all }t\in\R .
\]
Moreover, for almost all $(\omega,\omega')$ the function $(r,t)\mapsto F_n(r,\alpha_{te_\rho}\omega,\alpha_{td}\omega')$ is continuous on $\R/\Z\times\R/2\pi\Z$ with values in $\C\setminus\{0\}$. So the winding number of the closed curve $t\mapsto F_n(r,\alpha_{te_\rho}\omega,\alpha_{td}\omega')$, $0\le t\le2\pi$, does not depend on $r$. By Lemma~\ref{lem:index}(b) it is $a^{(n)}_\rho$ for $r=0$ and $\ip{a^{(n+1)}}d=\sum_{\sigma^-=\rho}a^{(n+1)}_\sigma$ for $r=\frac12$.

\emph{The second equation in \eqref{eq:flow}.} Let $w\in2^n$. By~(O4) we have $M_{f_n}e^{\im \delta_x(w)t}U=e^{\im \delta_y(w)t}UM_{f_n}$ with $U=U_{\alpha_{tb^w}}$ for $t=2^{-j}$, $j\ge n$, and hence $f_n\circ \alpha_{tb^w}=e^{\im t(\delta_y(w)-\delta_x(w))}f_n$ for these $t$, and then for all $t\in\R$. By Lemma~\ref{lem:index}(b), $\ip{a^{(n)}}{b^w}=\delta_y(w)-\delta_x(w)$.

By Lemma~\ref{lem:flow} we have $x\mathrel Ey$.
\end{proof}

\section{Nilpotent operators of order three}\label{sec:three}

Let $H\ne0$ be a Hilbert space. Let $\mathcal P$ be the set of the symbols $p_j,q_j,q_j'$, $j\ge1$; we say that $p_j$, $q_j$ and $q_j'$ have the \emph{level} $j$. Let $H^{\mathcal P}$ be the orthogonal sum of copies $H_z$ of $H$, $z\in\mathcal P$. For $\xi\in H$ let $\xi[z]$ be the corresponding element of $H_z$. For an operator $Y$ on $H^{\mathcal P}$ and $y,z\in\mathcal P$ let $Y_{yz}:H_z\to H_y$ be the entries of its operator matrix, which we regard as operators on $H$. Let $m_j=4^{j+3}$, and define $\mu,\nu:\mathcal P\to[0,\infty)$ by
\begin{align*}
\mu(p_j)&=m_j,&\mu(q_j)&=m_j-2j,&\mu(q_j')&=m_j-4j,\\
\nu(p_j)&=m_j,&\nu(q_j)&=m_{j+1}+4j,&\nu(q_j')&=m_{j+1}+2j.
\end{align*}
Let $D_\mu$ and $D_\nu$ be the operators on $H^{\mathcal P}$ that act on $H_z$ as the multiplications by $2^{-\mu(z)}$ and $2^{-\nu(z)}$. We fix a sequence $(k(j))_{j\ge1}$ in which every natural number occurs infinitely often. For $A\in\cA(H)$ let $\Delta_A$ be the operator on $H^{\mathcal P}$ that vanishes on all $H_{q_j}$ and $H_{q_j'}$ and satisfies
\[
\Delta_A(\xi[p_j])=2^{-j}(A_{k(j)}\xi)[q_j]+2^{-j}\xi[q_j']+2^{-(j-1)}\xi[q_{j-1}]+2^{-(j-1)}\xi[q_{j-1}'],
\]
where the last two terms are omitted for $j=1$. This is a bounded operator, $\|\Delta_A\|\le4$, it depends continuously on $A$, and $\Delta_A^2=0$. Let
\[
G_A=(1+\Delta_A)D_\nu,\qquad N_A=\begin{pmatrix}0&D_\mu&0\\0&0&G_A\\0&0&0\end{pmatrix}\quad\text{on }H^{\mathcal P}\oplus H^{\mathcal P}\oplus H^{\mathcal P} .
\]
Then $N_A^3=0$, and $\|N_A\|\le1$, because $\mu\ge0$ and $\nu\ge256$.

We explain the choice of $\mu$ and $\nu$. In the next lemma $R_1,R_2,R_3$ are the diagonal entries of an operator that intertwines $N_A$ and $N_B$. The entry $(R_2)_{yz}$ is small if $\mu(y)$ is much smaller than $\mu(z)$, and the corresponding entry of $(1-\Delta_B)R_2(1+\Delta_A)$ is small if $\nu(z)$ is much smaller than $\nu(y)$. For $y\in\{q_j,q_j'\}$ and $z\in\{p_j,p_{j+1}\}$ both conditions are satisfied. The main part of the difference of these two entries is $2^{-j}$ times the difference of two diagonal entries of $R_2$, where for $(y,z)=(q_j,p_j)$ the factors $A_{k(j)}$ and $B_{k(j)}$ occur. In this way the diagonal entries of $R_2$ are linked along the chain $p_1,q_1',p_2,q_2',\dots$, the entry at $q_j$ is linked to the entry at $p_{j+1}$, and the pairs $(q_j,p_j)$ give the relation between $A$ and $B$.

\begin{lemma}\label{lem:core}
Let $A,B\in\cA(H)$. If there are invertible operators $R_1,R_2,R_3$ on $H^{\mathcal P}$ with $R_1D_\mu=D_\mu R_2$ and $R_2G_A=G_BR_3$, then $A$ and $B$ are similar.
\end{lemma}

\begin{proof}
Let $C\ge1$ be a bound for the norms of $R_1,R_2,R_3$ and their inverses. Let $Y=R_2$ and $\tilde Y=(1-\Delta_B)Y(1+\Delta_A)$. Since $(1-\Delta_B)(1+\Delta_B)=1$, we have $\tilde YD_\nu=(1-\Delta_B)R_2G_A=(1-\Delta_B)G_BR_3=D_\nu R_3$. Therefore
\begin{equation}\label{eq:ab}
\|Y_{yz}\|\le C\min(1,2^{\mu(y)-\mu(z)}),\qquad\|\tilde Y_{yz}\|\le C2^{\nu(z)-\nu(y)}\qquad(y,z\in\mathcal P).
\end{equation}
We write $O(s)$ for operators on $H$ of norm at most $C's$, where $C'$ depends only on $C$. Note that $m_{j+1}-m_j=3\cdot4^{j+3}\ge10j+10$.

\emph{Step 1.} If $y$ has the level $j$ and $z$ has the level $j+1$, then $\mu(y)-\mu(z)\le m_j-m_{j+1}+4(j+1)\le-2j$, so $Y_{yz}=O(2^{-2j})$. By~\eqref{eq:ab} we also have
\[
Y_{q_jp_j},\ Y_{q_j'p_j},\ Y_{q_j'q_j}=O(2^{-2j}).
\]

\emph{Step 2.} Let $y\in\{q_j,q_j'\}$. The only entries $(\Delta_B)_{yw}\ne0$ are those with $w\in\{p_j,p_{j+1}\}$, and they are $O(2^{-j})$. Let $z=q_i$ or $z=q_i'$. Since $\Delta_A$ vanishes on $H_z$, we have $\tilde Y_{yz}=Y_{yz}-(\Delta_BY)_{yz}$, and hence $Y_{yz}=\tilde Y_{yz}+O(2^{-j})$. We use this in two cases. For $y=q_j$ and $z=q_j'$ we have $\nu(z)-\nu(y)=-2j$. For $z\in\{q_{j-1},q_{j-1}'\}$, $j\ge2$, we have $\nu(z)-\nu(y)\le m_j+4(j-1)-m_{j+1}-2j\le-2j$. So
\[
Y_{q_jq_j'}=O(2^{-j}),\qquad Y_{yz}=O(2^{-j})\quad\text{for }y\in\{q_j,q_j'\},\ z\in\{q_{j-1},q_{j-1}'\}.
\]

\emph{Step 3.} The range of $\Delta_B$ is orthogonal to all $H_{p_i}$. Hence $\tilde Y_{p_{j+1}p_j}=Y_{p_{j+1}p_j}+(Y\Delta_A)_{p_{j+1}p_j}$. The entries $(\Delta_A)_{wp_j}$ are $O(2^{-j})$, and at most four of them are not $0$. Since $\nu(p_j)-\nu(p_{j+1})\le-2j$, we get $Y_{p_{j+1}p_j}=O(2^{-j})$.

\emph{Step 4.} Let $y\in\{q_j,q_j'\}$ and $z\in\{p_j,p_{j+1}\}$. Then $\nu(z)-\nu(y)\le-2j$, so $\tilde Y_{yz}=O(2^{-2j})$, and $Y_{yz}=O(2^{-2j})$ by Step~1. The entry $(\Delta_BY\Delta_A)_{yz}$ is $O(2^{-2j})$. Therefore $(Y\Delta_A)_{yz}=(\Delta_BY)_{yz}+O(2^{-2j})$. By the definition of $\Delta_A$ and $\Delta_B$ and by the first three steps,
\begin{align*}
(Y\Delta_A)_{q_jp_j}&=2^{-j}Y_{q_jq_j}A_{k(j)}+O(2^{-2j}),&(\Delta_BY)_{q_jp_j}&=2^{-j}B_{k(j)}Y_{p_jp_j}+O(2^{-2j}),\\
(Y\Delta_A)_{q_jp_{j+1}}&=2^{-j}Y_{q_jq_j}+O(2^{-2j}),&(\Delta_BY)_{q_jp_{j+1}}&=2^{-j}Y_{p_{j+1}p_{j+1}}+O(2^{-2j}),\\
(Y\Delta_A)_{q_j'p_j}&=2^{-j}Y_{q_j'q_j'}+O(2^{-2j}),&(\Delta_BY)_{q_j'p_j}&=2^{-j}Y_{p_jp_j}+O(2^{-2j}),\\
(Y\Delta_A)_{q_j'p_{j+1}}&=2^{-j}Y_{q_j'q_j'}+O(2^{-2j}),&(\Delta_BY)_{q_j'p_{j+1}}&=2^{-j}Y_{p_{j+1}p_{j+1}}+O(2^{-2j}).
\end{align*}
It follows that
\[
Y_{q_jq_j}A_{k(j)}-B_{k(j)}Y_{p_jp_j},\quad Y_{q_jq_j}-Y_{p_{j+1}p_{j+1}},\quad Y_{q_j'q_j'}-Y_{p_jp_j},\quad Y_{q_j'q_j'}-Y_{p_{j+1}p_{j+1}}
\]
are $O(2^{-j})$. So $Y_{p_jp_j}$ converges in norm to an operator $X$ on $H$, and $Y_{q_jq_j}$ converges to $X$ too. Since every $k$ is equal to $k(j)$ for infinitely many $j$, we get $XA_k=B_kX$ for all $k$.

\emph{Step 5.} We show that $X$ is invertible. The operators $R_i^{-1}$ satisfy the assumptions of the lemma with $A$ and $B$ exchanged, so the entries $(Y^{-1})_{p_jp_j}$ also converge in norm, to an operator $X'$. We have $1=\sum_zY_{p_jz}(Y^{-1})_{zp_j}$. By~\eqref{eq:ab} for $Y$ and for $Y^{-1}$, the norm of the summand with $z\ne p_j$ is at most $C^22^{m_j-m_i+4i}$ if $z$ has a level $i>j$, at most $C^22^{m_i-m_j}$ if $z$ has a level $i<j$, and at most $C^22^{-2j}$ if $z\in\{q_j,q_j'\}$. The sum of these numbers tends to $0$ for $j\to\infty$. Therefore $XX'=1$, and $X'X=1$ follows in the same way.
\end{proof}

\begin{lemma}\label{lem:nil}
Let $A,B\in\cA(H)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $XA_k=B_kX$ for all $k$, then the orthogonal sum of copies of $X$ intertwines $N_A$ and $N_B$.
\item If $N_A$ and $N_B$ are similar, then $A$ and $B$ are similar.
\item $N_A$ is quasisimilar to the orthogonal sum of infinitely many Jordan blocks of size three.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The orthogonal sum $\hat X$ of copies of $X$ on $H^{\mathcal P}$ commutes with $D_\mu$ and $D_\nu$ and satisfies $\hat X\Delta_A=\Delta_B\hat X$.

(b) Let $R$ be an invertible operator with $RN_A=N_BR$. The operators $D_\mu$, $G_A$ and $G_B$ are injective, so the kernels of $N_A$ and $N_B$ are both $H^{\mathcal P}\oplus0\oplus0$, and the kernels of their squares are both $H^{\mathcal P}\oplus H^{\mathcal P}\oplus0$. Therefore $R$ and $R^{-1}$ are upper triangular, and the diagonal entries $R_1,R_2,R_3$ of $R$ are invertible. By comparing entries we get $R_1D_\mu=D_\mu R_2$ and $R_2G_A=G_BR_3$, and Lemma~\ref{lem:core} applies.

(c) Let $J$ be the operator on $H^{\mathcal P}\oplus H^{\mathcal P}\oplus H^{\mathcal P}$ that is defined like $N_A$ with $1$ in place of $D_\mu$ and $G_A$. It is an orthogonal sum of infinitely many Jordan blocks of size three. The diagonal operators $X_1=1\oplus D_\mu\oplus D_\mu G_A$ and $X_2=D_\mu G_A\oplus G_A\oplus1$ are injective and have dense range, and $X_1N_A=JX_1$ and $N_AX_2=X_2J$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nil}]
Choose $\eta\in(0,1]$ with $2\pi\eta\le\eps$, and let $A(x)\in\cA(\cH)$ be as in Proposition~\ref{prop:sys}. We identify the space $H^{\mathcal P}\oplus H^{\mathcal P}\oplus H^{\mathcal P}$ for $H=\cH$ with $\ell^2$, and we put $N_x=N_{A(x)}$. This depends continuously on $x$. If $x\mathrel Ey$, then the orthogonal sums of copies of the operators $X$ and $V$ in Proposition~\ref{prop:sys}(a) are as required. If $N_x$ and $N_y$ are similar, then $x\mathrel Ey$ by Lemma~\ref{lem:nil}(b) and Proposition~\ref{prop:sys}(b). The last statement is Lemma~\ref{lem:nil}(c).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:main}]
(a) follows from Theorem~\ref{thm:nil}. For~(b) let $P\subseteq2^\N$ be a complete analytic set, and let $x\mathrel Ey$ if $x=y$ or $x,y\in P$. This is an analytic equivalence relation, and $P$ is one of its classes. Let $x_0\in P$ and $N_0=N_{x_0}$. The similarity class of $N_0$ is an analytic set, and its inverse image under the norm continuous map $x\mapsto N_x$ is $P$. Therefore it is a complete analytic set, and it is not Borel for the norm topology either. (c) Every separable Banach space is isometric to a closed subspace of $C[0,1]$. The set of these subspaces is a standard Borel space with the Effros Borel structure, and isomorphism is an analytic equivalence relation on it. (d) We use the relation $E$ from~(b), and we choose $\eps$ with $(1+\eps)/(1-\eps)\le c$. If $\|R-V\|\le\eps$ for a unitary operator $V$, then $\|R\|\|R^{-1}\|\le c$. So the inverse image of the set in~(d) under $(x,y)\mapsto(N_x,N_y)$ is $E$, which is not Borel.
\end{proof}

\section{Operators close to the shift}\label{sec:shift}

\begin{lemma}\label{lem:seq}
Let $H$ be a Hilbert space, let $0<\delta\le1$, and let $S(h_0,h_1,\dots)=(0,h_0,h_1,\dots)$ on $\ell^2(\N_0,H)$. There is a norm continuous map $A\mapsto T_A$ from $\cA(H)$ to $\cB(\ell^2(\N_0,H))$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item We have $T_A(h_0,h_1,h_2,\dots)=(0,W_1(A)h_0,W_2(A)h_1,\dots)$ with invertible operators $W_n(A)$ on $H$ such that $\|W_n(A)-1\|\le e^{2\delta}-1$ and $\|W_n(A)^{-1}\|\le e^{2\delta}$. In particular, $\|T_A-S\|\le e^{2\delta}-1$.
\item If $XA_k=B_kX$ for all $k$, then $(X\oplus X\oplus\cdots)T_A=T_B(X\oplus X\oplus\cdots)$.
\item Let $RT_A=T_BR$, and let $(R_{ij})_{i,j\ge0}$ be the operator matrix of $R$. Then $R_{ij}=0$ for $i<j$, $R_{nn}W_n(A)=W_n(B)R_{n-1,n-1}$ for $n\ge1$, and $R_{00}A_k=B_kR_{00}$ for all $k$. If $R$ is invertible, then $R_{00}$ is invertible.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\Xi=\bigcup_{j\ge0}2^{-j}\Z[\im]$, a countable dense subgroup of $\C$. We fix a sequence $(k_n,\zeta_n')_{n\ge1}$ with $k_n\in\N$ and $\zeta_n'\in\{\pm2^{-j},\pm\im2^{-j}:j\ge0\}$ that consists of finite blocks. In every block $k_n$ is constant, and the partial sums of the numbers $\zeta_n'$ in the block run from $0$ to some element of $\Xi$ and back to $0$. Let $\zeta_n$ be the sum of the numbers $\zeta_m'$ of the current block with $m\le n$. We arrange that every pair in $\N\times\Xi$ occurs among the pairs $(k_n,\zeta_n)$. For $A\in\cA(H)$ let
\[
W_n(A)=\exp(\delta\zeta_n'A_{k_n}),\qquad P_n(A)=W_n(A)W_{n-1}(A)\cdots W_1(A)=\exp(\delta\zeta_nA_{k_n}),
\]
and define $T_A$ by the formula in~(a). Since $|\zeta_n'|\le1$ and $\|A_k\|\le2$, (a) holds, and $T_A$ depends continuously on $A$. If $XA_k=B_kX$ for all $k$, then $XW_n(A)=W_n(B)X$ for all $n$, and (b) follows.

(c) By the bound for $W_n(A)^{-1}$ the range of $T_A^j$ is the space of all $(h_i)$ with $h_i=0$ for $i<j$, and the same holds for $T_B^j$. Since $RT_A^j=T_B^jR$, the operator $R$ maps this space into itself, and so $R_{ij}=0$ for $i<j$. If $R$ is invertible, then the matrix of $R^{-1}$ has the same form, and hence $R_{00}$ is invertible. By comparing the entries with the indices $(n,n-1)$ in $RT_A=T_BR$ we get $R_{nn}W_n(A)=W_n(B)R_{n-1,n-1}$. It follows that $R_{nn}=P_n(B)R_{00}P_n(A)^{-1}$, and hence $\|\exp(\delta\zeta B_k)R_{00}\exp(-\delta\zeta A_k)\|\le\|R\|$ for all $k$ and all $\zeta\in\Xi$, and by continuity for all $\zeta\in\C$. The left side is the norm of an entire function of $\zeta$. By Liouville's theorem the function is constant, and its derivative at $0$ gives $B_kR_{00}=R_{00}A_k$. This is the argument of Rosenblum \cite{Ros58} for the theorem of Fuglede and Putnam.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:shift}]
Choose $\eta,\delta\in(0,1]$ with $2\pi\eta\le\eps$ and $e^{2\delta}-1\le\eps$, let $A(x)\in\cA(\cH)$ be as in Proposition~\ref{prop:sys}, and let $T_x=T_{A(x)}$ be the operator of Lemma~\ref{lem:seq} for the space $\cH$ of Section~\ref{sec:ops}. We identify $\ell^2(\N_0,\cH)$ with $\ell^2$. If $x\mathrel Ey$, then the orthogonal sums $X\oplus X\oplus\cdots$ and $V\oplus V\oplus\cdots$ with the operators of Proposition~\ref{prop:sys}(a) are as required. If $T_x$ and $T_y$ are similar, then $x\mathrel Ey$ by Lemma~\ref{lem:seq}(c) and Proposition~\ref{prop:sys}(b).

\emph{Strong irreducibility.} Let $X$ be an idempotent operator that commutes with all $A(x)_k$. By the first part of the proof of Proposition~\ref{prop:sys}(b), $X$ is given by functions $f_n$ and $F_n$ with $f_n^2=f_n$, $F_n^2=F_n$ and $\|f_n\circ\alpha_h-f_n\|_\infty\le C_2|h|$ for $h\in\R^{(I_n)}$. The function $f_n\circ\alpha_h-f_n$ has values in $\{-1,0,1\}$, so it is $0$ if $C_2|h|<1$. Hence $f_n$ is invariant under all $\alpha_h$, and by \eqref{eq:erg} it is constant. In the same way $F_n$ does not depend on $r$. By \eqref{eq:bv} all functions $f_n$ and $F_n$ are equal to one constant $c\in\{0,1\}$. By \eqref{eq:block} and \eqref{eq:bblock} we have $Z=0$ on all blocks. Therefore $X=c$.

Let $R$ be an idempotent operator that commutes with $T_x$. By Lemma~\ref{lem:seq}(c) its matrix is lower triangular, $R_{00}$ commutes with all $A(x)_k$, and $R_{00}^2=(R^2)_{00}=R_{00}$. Hence $R_{00}\in\{0,1\}$, and we may assume that $R_{00}=0$; otherwise we consider $1-R$. Then $R_{nn}=0$ for all $n$ by Lemma~\ref{lem:seq}(c). For $m\ge1$ the entries $(R^m)_{ij}$ of the power of a strictly lower triangular matrix vanish for $i-j<m$. Since $R=R^m$ for all $m$, we have $R=0$.

\emph{The adjoints.} Let $D=\{z:|z|<e^{-2\delta}\}$, and let $\Omega\subseteq D$ be a nonempty open set. Since $\|T_xh\|\ge e^{-2\delta}\|h\|$ for all $h$, the operators $T_x-\bar z$ with $z\in D$ are bounded below, so $T_x^*-z$ is surjective. Let $W_n=W_n(A(x))$, $P_n=W_n\cdots W_1$ and $P_0=1$. Since $T_x^*(h_0,h_1,\dots)=(W_1^*h_1,W_2^*h_2,\dots)$, the space $\ker(T_x^*-z)$ consists of the vectors $(z^n(P_n^*)^{-1}h_0)_{n\ge0}$ with $h_0\in\cH$; they belong to $\ell^2(\N_0,\cH)$, because $\|P_n^{-1}\|\le e^{2\delta n}$. In particular, this space is infinite-dimensional. Suppose that $(k_n)$ is orthogonal to $\ker(T_x^*-z)$ for all $z\in\Omega$. Then for every $h_0\in\cH$ the power series $\sum_nz^n\ip{(P_n^*)^{-1}h_0}{k_n}$ vanishes on $\Omega$, and hence on $D$. So $k_n=0$ for all $n$.
\end{proof}

\begin{remark}
Apart from the symmetry of $E$ in the proof of Proposition~\ref{prop:sys}(a), the proof of Lemma~\ref{lem:flow} is the only place where we have used that $E$ is an equivalence relation. For a nonempty analytic set $E\subseteq2^\N\times2^\N$ the constructions give operators $N_x$ and $T_x$ that are similar to $N_y$ and $T_y$ if and only if $x$ and $y$ are equivalent for the equivalence relation that is generated by $E$. In this generality the constants are not uniform. If $X$ intertwines $A(x)$ and $A(y)$, then the vectors $a^{(n)}$ in the proof of Proposition~\ref{prop:sys}(b) satisfy $|a^{(n)}|\le2\|X\|\|X^{-1}\|/\eta$ by Lemma~\ref{lem:index}(a), and by the proof of Lemma~\ref{lem:flow} the points $x$ and $y$ are connected by a chain of at most $|a^{(n)}|^2$ pairs in $E$ or its inverse if $n$ is large. Hence $X$ is not close to a unitary operator if only long chains connect $x$ and $y$.
\end{remark}

\section{Operators with square zero}\label{sec:sq}

\subsection{Two positive operators}
Let $P$ be an injective positive operator on a Hilbert space. For $n\in\Z$ let $d_n(P)\in\{0,1,\dots,\infty\}$ be the dimension of the spectral subspace of $P$ for the interval $(2^{-n-1},2^{-n}]$.

\begin{lemma}\label{lem:two}
Let $P$ and $P'$ be injective positive operators on $H$ and $H'$. There are invertible operators $V,W:H\to H'$ with $VP=P'W$ if and only if there is an integer $k\ge0$ such that for all integers $n\le l$
\begin{equation}\label{eq:hall}
\sum_{i=n}^{l}d_i(P)\le\sum_{i=n-k}^{l+k}d_i(P')\qquad\text{and}\qquad\sum_{i=n}^{l}d_i(P')\le\sum_{i=n-k}^{l+k}d_i(P).
\end{equation}
\end{lemma}

\begin{proof}
Let $VP=P'W$, and let $C\ge1$ be a bound for the norms of $V$, $W$ and their inverses. Choose $k$ with $C^22^{-k}<\frac12$. Let $L$ be the spectral subspace of $P$ for $(2^{-l-1},2^{-n}]$, and let $Q$ be the spectral projection of $P'$ for $(2^{-l-k-1},2^{-n+k}]$. We show that $QW$ is injective on $L$; this gives the first inequality, and the second one follows by symmetry. Suppose that $\xi\in L$, $\|\xi\|=1$ and $QW\xi=0$. Let $W\xi=\zeta_1+\zeta_2$, where $\zeta_1$ belongs to the spectral subspace of $P'$ for $(2^{-n+k},\infty)$ and $\zeta_2$ to that for $(0,2^{-l-k-1}]$. We have $2^{-n+k}\|\zeta_1\|\le\|P'W\xi\|=\|VP\xi\|\le C2^{-n}$, so $\|\zeta_1\|\le C2^{-k}$. Let $\xi_2=W^{-1}\zeta_2$. Then $\|\xi-\xi_2\|=\|W^{-1}\zeta_1\|\le C^22^{-k}\le\frac12$, and $\|P\xi_2\|=\|V^{-1}P'\zeta_2\|\le C2^{-l-k-1}\|\zeta_2\|\le C^22^{-l-k-1}$. Let $Q_L$ be the projection onto $L$. It commutes with $P$, and $\|Q_L\xi_2\|\ge\|\xi\|-\|Q_L(\xi-\xi_2)\|\ge\frac12$, so $\|P\xi_2\|\ge\|PQ_L\xi_2\|\ge\frac12\cdot2^{-l-1}$. This contradicts $C^22^{-k}<\frac12$.

Conversely, suppose that \eqref{eq:hall} holds. The operator $P$ is the product of a positive invertible operator that commutes with $P$ and of the operator that acts as $2^{-n}$ on the spectral subspace for $(2^{-n-1},2^{-n}]$, $n\in\Z$. Hence we may assume that $P$ and $P'$ are diagonal in orthonormal bases $(e_s)_{s\in\mathcal I}$ and $(e'_t)_{t\in\mathcal I'}$, with $Pe_s=2^{-n(s)}e_s$ and $P'e'_t=2^{-n'(t)}e'_t$. We look for a bijection $\vartheta:\mathcal I\to\mathcal I'$ with $|n'(\vartheta(s))-n(s)|\le k$ for all $s$. Then the operators $We_s=e'_{\vartheta(s)}$ and $Ve_s=2^{n(s)-n'(\vartheta(s))}e'_{\vartheta(s)}$ are invertible, and $VP=P'W$. By the proof of the Cantor--Bernstein theorem it is sufficient to find injective maps $\mathcal I\to\mathcal I'$ and $\mathcal I'\to\mathcal I$ with this property. For $s\in\mathcal I$ let $M(s)=\{t\in\mathcal I':|n'(t)-n(s)|\le k\}$. Let $\mathcal I_0$ be the set of all $s\in\mathcal I$ for which $M(s)$ is finite, and let $\mathcal J$ be a finite subset of $\mathcal I_0$. The set $\bigcup_{s\in\mathcal J}M(s)$ consists of all $t$ for which $n'(t)$ belongs to $\{n(s)+r:s\in\mathcal J,|r|\le k\}$. This set of integers is the disjoint union of finitely many maximal intervals $[n_u-k,l_u+k]$ with $n_u,l_u\in\{n(s):s\in\mathcal J\}$, and the first inequality in \eqref{eq:hall} for $n=n_u$ and $l=l_u$ gives $|\bigcup_{s\in\mathcal J}M(s)|\ge|\mathcal J|$. By the marriage theorem for infinite families of finite sets \cite{Hal48} there is an injective map $\vartheta_0:\mathcal I_0\to\mathcal I'$ with $\vartheta_0(s)\in M(s)$. If $s\notin\mathcal I_0$, then there is an integer $n$ with $|n-n(s)|\le k$ and $d_n(P')=\infty$, and no $t$ with $n'(t)=n$ belongs to the range of $\vartheta_0$, because $t\in M(s_0)$ implies that $M(s_0)$ is infinite. Since $\mathcal I$ is countable, we can extend $\vartheta_0$ to an injective map on $\mathcal I$ with the required property. The map $\mathcal I'\to\mathcal I$ is found by exchanging $P$ and $P'$.
\end{proof}

This lemma is essentially K\"othe's theorem on operator ranges \cite{Koe36}; see \cite{FW71}.

\begin{lemma}\label{lem:arrow}
Let $T:H_1\to H_2$ and $T':H_1'\to H_2'$ be operators. Let $P$ be the restriction of $|T|$ to $(\ker T)^\perp$, and define $P'$ from $T'$. There are invertible operators $R_1:H_1\to H_1'$ and $R_2:H_2\to H_2'$ with $R_2T=T'R_1$ if and only if
\[
\dim\ker T=\dim\ker T',\qquad\dim(\ran T)^\perp=\dim(\ran T')^\perp,
\]
and \eqref{eq:hall} holds for $P$ and $P'$ with some $k\ge0$.
\end{lemma}

\begin{proof}
There is a unitary operator $U:(\ker T)^\perp\to\overline{\ran T}$ with $T\xi=UP\xi$ for $\xi\in(\ker T)^\perp$, and there is a corresponding operator $U'$ for $T'$. Let $R_2T=T'R_1$. Then $R_1$ maps $\ker T$ onto $\ker T'$ and $R_2$ maps $\overline{\ran T}$ onto $\overline{\ran T'}$. This gives the equations for the dimensions. The compression $W$ of $R_1$ to an operator from $(\ker T)^\perp$ to $(\ker T')^\perp$ is invertible. For $\xi\in(\ker T)^\perp$ we have $R_2UP\xi=R_2T\xi=T'R_1\xi=T'W\xi=U'P'W\xi$. Hence $VP=P'W$ with the invertible operator $V=U'^*R_2U$, and Lemma~\ref{lem:two} applies. Conversely, let $V$ and $W$ be invertible with $VP=P'W$. We extend $W$ by a unitary operator $\ker T\to\ker T'$ to an invertible operator $R_1$, and $U'VU^*$ by a unitary operator $(\ran T)^\perp\to(\ran T')^\perp$ to an invertible operator $R_2$. Then $R_2T=T'R_1$.
\end{proof}

\subsection{Proof of Theorem \ref{thm:borel}(b)}
The operators $T$ on $\ell^2$ with $T^2=0$ form a Borel set. For such an operator let $T_\circ:(\ker T)^\perp\to\ker T$ be the restriction of $T$. Two such operators $T$ and $T'$ are similar if and only if there are invertible operators $W:(\ker T)^\perp\to(\ker T')^\perp$ and $V:\ker T\to\ker T'$ with $VT_\circ=T'_\circ W$. Indeed, if $RT=T'R$ with an invertible operator $R$, then $R$ maps $\ker T$ onto $\ker T'$, and we can take the restriction $V$ of $R$ to $\ker T$ and the compression $W$ of $R$; conversely, $R=W\oplus V$ satisfies $RT=T'R$. Let $\cX_0$ be the space of all families $s=(s_*,(s_n)_{n\in\Z})$ of elements of $\{0,1,2,\dots,\infty\}$ with the product topology, where $\{0,1,2,\dots,\infty\}$ is regarded as the one-point compactification of the discrete space $\{0,1,2,\dots\}$. To an operator $T$ with $T^2=0$ we assign the family $s(T)\in\cX_0$ with $s_*=\dim(\ker T\ominus\overline{\ran T})$ and with the numbers $s_n=d_n(P)$ for the restriction $P$ of $|T|$ to $(\ker T)^\perp$. These numbers are dimensions of the ranges of projections that depend on $T$ in a Borel way, so $T\mapsto s(T)$ is a Borel map. By Lemma~\ref{lem:arrow}, $T$ and $T'$ are similar if and only if $s=s(T)$ and $s'=s(T')$ satisfy
\begin{equation}\label{eq:ks}
s_*=s_*'\quad\text{and there is $k\ge0$ with}\quad\sum_{i=n}^ls_i\le\sum_{i=n-k}^{l+k}s_i',\ \ \sum_{i=n}^ls_i'\le\sum_{i=n-k}^{l+k}s_i\quad\text{for all $n\le l$.}
\end{equation}
For fixed $k$, $n$ and $l$ the first inequality defines a closed set. To see this, suppose that $(s^{(m)},s'^{(m)})$ satisfy the inequality and converge to $(s,s')$. We may assume that the right side is finite for $s'$. Then $s'^{(m)}_i=s'_i$ for $n-k\le i\le l+k$ and all large $m$. Therefore the integers $s^{(m)}_i$, $n\le i\le l$, are bounded, and $s^{(m)}_i=s_i$ for all large $m$. Hence $(s,s')$ satisfies the inequality. It follows that \eqref{eq:ks} defines a $K_\sigma$ equivalence relation on the compact space $\cX_0$. By Rosendal's theorem \cite{Ros05} similarity of operators with square zero is Borel reducible to $\EK$.

We show that $\EK$ is Borel reducible to similarity of operators with square zero. For $x\in\prod_{j\ge1}\{0,1,\dots,j\}$ let $P_x$ be the diagonal operator on $\ell^2$ with the entries $2^{-(j^2+x_j)}$, $j\ge1$, and let $M_x=\begin{pmatrix}0&P_x\\0&0\end{pmatrix}$ on $\ell^2\oplus\ell^2$. If $\sup_j|x_j-y_j|<\infty$, then $VP_x=P_y$ with an invertible diagonal operator $V$, and $M_x$ and $M_y$ are similar. The map $x\mapsto M_x$ is norm continuous. Conversely, let $M_x$ and $M_y$ be similar. By Lemma~\ref{lem:arrow} there is $k\ge0$ such that \eqref{eq:hall} holds for $P_x$ and $P_y$. The first inequality with $n=l=j^2+x_j$ shows that for every $j\ge1$ there is $i\ge1$ with $|i^2+y_i-j^2-x_j|\le k$. Let $j>k$. If $i>j$, then $i^2+y_i\ge(j+1)^2>j^2+x_j+j$. If $i<j$, then $i^2+y_i\le(j-1)^2+j-1=j^2-j\le j^2+x_j-j$. Both cases are impossible. So $i=j$ and $|x_j-y_j|\le k$ for all $j>k$. \qed

The operators $M_x$ are compact. Therefore this argument also shows that $\EK$ is Borel reducible to similarity of compact operators.

\begin{remark}\label{rem:dom}
Ando and Matsuzawa \cite{AM15a} considered two relations between self-adjoint operators $A$ and $B$ on $\ell^2$ that need not be bounded: the equation $\dom(A)=\dom(B)$, and the condition that $U\dom(A)=\dom(B)$ for some unitary operator $U$. They proved that the first relation is Borel bireducible with the relation $\sup_j|x_j-y_j|<\infty$ on $\R^\N$, which is Borel bireducible with $\EK$ by \cite{Ros05}, and that the second relation is Borel reducible to a $K_\sigma$ equivalence relation. They left open whether the first relation is Borel reducible to the second one. This is the case. We have $\dom(P_x^{-1})=\ran P_x$, and if $U\ran P_x=\ran P_y$ for a unitary operator $U$, then $W=P_y^{-1}UP_x$ is an invertible operator by the closed graph theorem. Since $UP_x=P_yW$, we get $x\mathrel{\EK}y$ as above. Conversely, $x\mathrel{\EK}y$ implies $\ran P_x=\ran P_y$. Hence $\EK$ is Borel reducible to the second relation, and both relations are Borel bireducible with $\EK$.
\end{remark}

\subsection{Direct sums}
We prove Theorem~\ref{thm:two}. For an operator $T$ with $T^2=0$ on a separable Hilbert space of any dimension let $s_*(T)$ and $s_n(T)$, $n\in\Z$, be defined as in the last proof. This proof shows that two such operators $T$ and $T'$ are similar if and only if the families of these numbers satisfy~\eqref{eq:ks}.

\begin{proof}[Proof of Theorem~\ref{thm:two}]
The numbers $s_*$ and $s_n$ are additive for orthogonal sums. Let $T\sim T'\oplus S$ and $T'\sim T\oplus S'$. Then $S^2=0$, and the criterion for $T$ and $T'\oplus S$ gives $s_*(T')\le s_*(T)$ and the second family of inequalities in~\eqref{eq:ks} for some $k$. In the same way we get $s_*(T)\le s_*(T')$ and the first family of inequalities for some $k$. We take the larger one of these two numbers $k$ and get $T\sim T'$. If $T^{(n)}\sim T'^{(n)}$, then the criterion for these operators gives the criterion for $T$ and $T'$, because all numbers are multiplied by $n$.
\end{proof}

\section{Compact operators and Cowen--Douglas operators}\label{sec:compact}

\subsection{A criterion}
Let $\cR$ be a group of invertible operators on a Hilbert space. For $C\ge1$ let $\cR_C$ be the set of all $R\in\cR$ with $\|R\|\le C$ and $\|R^{-1}\|\le C$. If $R\in\cR_C$ and $R'\in\cR_{C'}$, then $R^{-1}\in\cR_C$ and $RR'\in\cR_{CC'}$. We say that operators $R_m$ converge to $R$ \emph{strongly\/$^*$} if $R_m\to R$ and $R_m^*\to R^*$ in the strong operator topology. With this convergence $\cR_C$ is a separable metrizable space. If $R_m,R\in\cR_C$ and $R_m\to R$ strongly$^*$, then $R_m^{-1}\to R^{-1}$ strongly$^*$, because $R_m^{-1}-R^{-1}=R_m^{-1}(R-R_m)R^{-1}$.

\begin{lemma}\label{lem:crit}
Let $\cR$ act on a standard Borel space $\cX$ such that $x\mapsto Rx$ is a Borel map for every $R\in\cR$. Suppose that there is a Borel map $\varphi$ from $\cX$ to a separable metrizable space with the following two properties for every $C\ge1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $x\in\cX$, $R_m,R\in\cR_C$ and $R_m\to R$ strongly$^*$, then $\varphi(R_mx)\to\varphi(Rx)$.
\item If $x,y\in\cX$, $R_m\in\cR_C$ and $\varphi(R_mx)\to\varphi(y)$, then $y\in\cR x$.
\end{enumerate}
Then the orbit equivalence relation of $\cR$ on $\cX$ is Borel reducible to $\EK$. In particular, it is a Borel relation.
\end{lemma}

\begin{proof}
Let $(U_i)_{i\ge1}$ be a countable basis of the topology of the metrizable space. For $x\in\cX$ let $c_i(x)\in[0,\infty]$ be the infimum of all numbers $\log C$ such that $C\ge1$ and $\varphi(Rx)\in U_i$ for some $R\in\cR_C$; the infimum of the empty set is $\infty$. Let $\cD_C$ be a countable set that is dense in $\cR_C$ for the strong$^*$ convergence. By~(i), if $\varphi(Rx)\in U_i$ for some $R\in\cR_C$, then this is also true for some $R\in\cD_C$. Hence the function $c_i$ is Borel; here it is enough to consider rational numbers $C$. For $k\ge1$ let $p_{i,k}(x)$ be the largest integer that is at most $\min(k,c_i(x))$. We show that
\begin{equation}\label{eq:pik}
y\in\cR x\iff\sup_{i,k}|p_{i,k}(x)-p_{i,k}(y)|<\infty .
\end{equation}
This proves the lemma: we can arrange the pairs $(i,k)$ in a sequence such that the $j$-th pair satisfies $k\le j$, and then the numbers $p_{i,k}(x)$ form an element of $\prod_{j\ge1}\{0,1,\dots,j\}$.

Let $y=R_0x$ with $R_0\in\cR_{C_0}$. If $\varphi(Ry)\in U_i$ with $R\in\cR_C$, then $\varphi(RR_0x)\in U_i$ and $RR_0\in\cR_{CC_0}$. Hence $c_i(x)\le c_i(y)+\log C_0$, and by symmetry $c_i(y)\le c_i(x)+\log C_0$. Therefore the numbers $|p_{i,k}(x)-p_{i,k}(y)|$ are at most $\log C_0+1$. Conversely, let $c$ be an integer with $|p_{i,k}(x)-p_{i,k}(y)|\le c$ for all $i$ and $k$. If $\varphi(y)\in U_i$, then $c_i(y)=0$, hence $p_{i,k}(x)\le c$ for all $k$, and so $c_i(x)<c+1$. We apply this to sets $U_i$ that form a decreasing basis of neighborhoods of $\varphi(y)$. We obtain operators $R_m\in\cR_C$ with $C=e^{c+1}$ and $\varphi(R_mx)\to\varphi(y)$. By~(ii) we have $y\in\cR x$.
\end{proof}

\subsection{Compact operators}\label{sec:comp}
We prove Theorem~\ref{thm:quiver}(b). For the quiver with one vertex and one arrow this is Theorem~\ref{thm:borel}(a). A reader who is only interested in this case may ignore all indices $v$ and $a$ in the following text.

Let $\mathcal Q$ be a quiver with a finite set $\mathcal V$ of vertices and with at most countably many arrows. We fix a Hilbert space $H_v$ for every $v\in\mathcal V$, and we denote by $H$ the orthogonal sum of these spaces. An operator on $H$ is \emph{graded} if it maps every $H_v$ into itself; its restriction to $H_v$ is denoted by the index $v$. For an arrow $a$ from $v$ to $w$ we extend operators $T_a:H_v\to H_w$ by $0$ to operators on $H$. In this way the representations of $\mathcal Q$ by compact operators on the spaces $H_v$ are families $T=(T_a)$ of compact operators on $H$. Let $\cX$ be the set of these families; it is a closed subspace of a countable product of copies of the separable Banach space $\cK(H)$. Let $\cR$ be the group of all graded invertible operators on $H$. It acts on $\cX$ by $R\cdot T=(RT_aR^{-1})$, and the orbits are the isomorphism classes.

For $T\in\cX$ let $N_T$ be the intersection of the kernels of all $T_a$, and let $F_T$ be the closed linear span of the ranges of all $T_a$. Let $P_T$ be the projection onto $N_T$, let $Q_T$ be the projection onto $F_T^\perp$, and let
\[
A_T=Q_TP_T .
\]
These operators are graded, $T_aP_T=0$ and $Q_TT_a=0$. Let $\mathcal V_T$ be the set of all $v\in\mathcal V$ for which $(A_T)_v$ is not compact. For $R\in\cR$ we have $N_{R\cdot T}=RN_T$ and $F_{R\cdot T}=RF_T$. The operator $R^{-1}P_{R\cdot T}$ has its range in $N_T$, and $Q_{R\cdot T}R$ vanishes on $F_T$. Therefore
\begin{equation}\label{eq:at}
A_{R\cdot T}=Q_{R\cdot T}\,R\,R^{-1}P_{R\cdot T}=(Q_{R\cdot T}R)\,A_T\,(R^{-1}P_{R\cdot T}).
\end{equation}
In particular, $\mathcal V_{R\cdot T}=\mathcal V_T$. If $\xi\in N_T$ and $\|R^{-1}\|\le C$, then $\|A_{R\cdot T}R\xi\|$ is the distance of $R\xi$ to $RF_T$, and $\|A_T\xi\|$ is the distance of $\xi$ to $F_T$. Hence
\begin{equation}\label{eq:dist}
\|A_{R\cdot T}R\xi\|\ge C^{-1}\|A_T\xi\|\qquad(\xi\in N_T).
\end{equation}

For $T\in\cX$ and a set $\mathcal W\subseteq\mathcal V$ let $T^{\mathcal W}$ be the orthogonal sum of $T$ and of the representation of $\mathcal Q$ that consists of the space $\ell^2$ at every vertex in $\mathcal W$, the space $0$ at the other vertices, and the operators $0$.

\begin{lemma}\label{lem:absorb}
If $T\in\cX$ and $\mathcal W=\mathcal V_T$, then $T$ is isomorphic to $T^{\mathcal W}$.
\end{lemma}

\begin{proof}
Let $v\in\mathcal W$. Since $(A_T)_v$ is not compact, the spectral theorem for $(A_T^*A_T)_v$ gives a number $c>0$ and an infinite-dimensional closed subspace $L$ of $N_T\cap H_v$ with $\|Q_T\xi\|\ge c\|\xi\|$ for all $\xi\in L$. Therefore $Q_TL$ is a closed subspace of $H_v$. Let $G$ be the orthogonal complement of $Q_TL$ in $H$. It contains $F_T$. For $\xi\in L$ we have $\xi-Q_T\xi\in F_T\subseteq G$, and $Q_T$ is injective on $L$. It follows that $H$ is the direct sum of $L$ and $G$. The operators $T_a$ vanish on $L$ and map $H$ into $F_T\subseteq G$. Therefore $T$ is isomorphic to the orthogonal sum of its restriction to $G$ and of the zero representation on the space $L$ at the vertex $v$. Since $L$ is isomorphic to $L\oplus\ell^2$, we see that $T$ is isomorphic to $T^{\{v\}}$. We apply this to all $v\in\mathcal W$ one after the other.
\end{proof}

\begin{lemma}\label{lem:limit}
Let $T,T'\in\cX$ with $\mathcal V_T=\mathcal V_{T'}$, let $R_m\in\cR_C$ for some $C\ge1$, and let $T^{[m]}=R_m\cdot T$. Suppose that $T^{[m]}_a\to T'_a$ in norm for every arrow $a$, and that $(A_{T^{[m]}})_v\to(A_{T'})_v$ in norm and $(P_{T^{[m]}})_v\to(P_{T'})_v$ strongly for all $v\in\mathcal V\setminus\mathcal V_T$. Then $T$ and $T'$ are isomorphic.
\end{lemma}

\begin{proof}
We may assume that $R_m\to R$ and $R_m^{-1}\to S$ in the weak operator topology. The operators $R$ and $S$ are graded.

\emph{Step 1.} We show that for all arrows $a$
\begin{equation}\label{eq:rs}
RT_a=T'_aR,\qquad ST'_a=T_aS,\qquad RT_aS=T'_a,\qquad ST'_aR=T_a .
\end{equation}
The first two equations are the limits of $R_mT_a=T^{[m]}_aR_m$ and $R_m^{-1}T^{[m]}_a=T_aR_m^{-1}$, since $T^{[m]}_a\to T'_a$ in norm. For $\xi\in H$ we have $T_aR_m^{-1}\xi\to T_aS\xi$ in norm, because $T_a$ is compact. Hence $R_mT_aR_m^{-1}\xi\to RT_aS\xi$ weakly, and this is the third equation. The fourth equation follows in the same way, since $R_m^{-1}T'_aR_m\to T_a$ in norm and $T'_a$ is compact.

Let $\Delta=SR-1$ and $\Delta'=RS-1$. By~\eqref{eq:rs} we have $T_aSR=ST'_aR=T_a$ and $SRT_a=ST'_aR=T_a$, so that $T_a\Delta=0$ and $\Delta T_a=0$ for all $a$. This means that $\Delta=P_T\Delta Q_T$. Similarly, $\Delta'=P_{T'}\Delta'Q_{T'}$.

\emph{Step 2.} Let $v\in\mathcal V\setminus\mathcal V_T$. We show that $R_v$ is invertible. The operator $\Delta_v^2$ is compact, because $\Delta^2=P_T\Delta A_T\Delta Q_T$. For $0\le t\le1$ we have $(1+t\Delta_v)(1-t\Delta_v)=1-t^2\Delta_v^2$, and therefore $1+t\Delta_v$ is a Fredholm operator. Its index does not depend on $t$. Hence $S_vR_v=1+\Delta_v$ is a Fredholm operator of index $0$. The same is true for $R_vS_v=1+\Delta'_v$, because $(A_{T'})_v$ is compact too. It follows that $R_v$ and $S_v$ are Fredholm operators and that the sum of their indices is $0$. It suffices to show that $R_v$ and $S_v$ are injective, because then both indices are at most $0$, and hence $0$.

Let $\xi\in H_v$ and $R\xi=0$. Then $\xi=-\Delta\xi$ belongs to $N_T$, and $R_m\xi$ converges weakly to $0$. Since $(A_{T'})_v$ is compact and $(A_{T^{[m]}})_v\to(A_{T'})_v$ in norm, it follows that $A_{T^{[m]}}R_m\xi\to0$ in norm. By~\eqref{eq:dist}, $Q_T\xi=A_T\xi=0$. So $\xi=-\Delta Q_T\xi=0$.

Let $\eta\in H_v$ and $S\eta=0$. Then $\eta=-\Delta'\eta$ belongs to $N_{T'}$, and the vectors $\eta_m=P_{T^{[m]}}\eta$ converge to $\eta$ in norm. The vectors $R_m^{-1}\eta_m$ belong to $N_T$, and they converge weakly to $S\eta=0$. Since $(A_T)_v$ is compact, $A_TR_m^{-1}\eta_m\to0$ in norm. We apply \eqref{eq:dist} to $R_m^{-1}$ and $T^{[m]}$ and get $A_{T^{[m]}}\eta_m\to0$. Hence $Q_{T'}\eta=A_{T'}\eta=0$, and $\eta=-\Delta'Q_{T'}\eta=0$.

\emph{Step 3.} If $\mathcal V_T$ is empty, then $R$ is an isomorphism from $T$ to $T'$, and we are done. In general let $\tilde S$ be the graded operator with $\tilde S_v=S_v$ for $v\in\mathcal V_T$ and $\tilde S_v=R_v^{-1}$ for $v\notin\mathcal V_T$. We have
\begin{equation}\label{eq:stil}
\tilde ST'_a=T_a\tilde S,\qquad R\tilde ST'_a=T'_a
\end{equation}
for all arrows $a$. Indeed, let $a$ be an arrow from $v$ to $w$. The first equation is equivalent to one of the equations in \eqref{eq:rs}: to the first one if $v,w\notin\mathcal V_T$, to the second one if $v,w\in\mathcal V_T$, to the third one if $v\in\mathcal V_T$ and $w\notin\mathcal V_T$, and to the fourth one if $v\notin\mathcal V_T$ and $w\in\mathcal V_T$. The second equation in~\eqref{eq:stil} is clear for $w\notin\mathcal V_T$, and for $w\in\mathcal V_T$ it says that $\Delta'T'_a=0$.

Let $Z$ be the orthogonal sum of the spaces $H_v$ with $v\in\mathcal V_T$, and let $P_Z$ be the projection of $H$ onto $Z$. We consider the operators
\[
\Lambda:H\to H\oplus Z,\ \Lambda\xi=(R\xi,P_ZQ_T\xi),\qquad\Lambda':H\oplus Z\to H,\ \Lambda'(\xi,\zeta)=\tilde S\xi-\Delta\zeta .
\]
Then $\Lambda'\Lambda=\tilde SR-\Delta P_ZQ_T=1$: on $H_v$ with $v\notin\mathcal V_T$ we have $\tilde SR=1$ and $P_Z=0$, and on $H_v$ with $v\in\mathcal V_T$ we have $\tilde SR=1+\Delta$ and $\Delta P_ZQ_T=\Delta$. By~\eqref{eq:rs}, \eqref{eq:stil}, $Q_TT_a=0$ and $T_a\Delta=0$ we have
\[
\Lambda T_a=(T'_a\oplus0)\Lambda,\qquad\Lambda'(T'_a\oplus0)=T_a\Lambda' .
\]
Hence $H\oplus Z$ is the direct sum of the range of $\Lambda$ and the kernel of $\Lambda'$, both spaces are invariant under the operators $T'_a\oplus0$, and $\Lambda$ is an isomorphism from $T$ to the restriction of $(T'_a\oplus0)$ to the range of $\Lambda$. On the kernel of $\Lambda'$ the operators $T'_a\oplus0$ vanish: if $\tilde S\xi=\Delta\zeta$, then by~\eqref{eq:stil} $T'_a\xi=R\tilde ST'_a\xi=RT_a\tilde S\xi=RT_a\Delta\zeta=0$. Moreover, the kernel of $\Lambda'$ is the orthogonal sum of its intersections with the spaces $H_v\oplus H_v$, $v\in\mathcal V_T$, because $\tilde S_v$ is injective for $v\notin\mathcal V_T$. It follows that the orthogonal sum of $T'$ and of a zero representation on some spaces at the vertices in $\mathcal V_T$ is isomorphic to the orthogonal sum of $T$ and of another such zero representation. We add the zero representation on $\ell^2$ at every vertex in $\mathcal V_T$ on both sides. Since $L\oplus\ell^2$ is isomorphic to $\ell^2$ for every separable Hilbert space $L$, it follows that $T'^{\mathcal W}$ and $T^{\mathcal W}$ are isomorphic for $\mathcal W=\mathcal V_T$. By Lemma~\ref{lem:absorb}, $T$ and $T'$ are isomorphic.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:quiver}(b)}]
For $T\in\cX$ let $\varphi(T)$ be the family that consists of the set $\mathcal V_T$, the operators $T_a$ for all arrows $a$, and the operators $(A_T)_v$ and $(P_T)_v$ for all $v\notin\mathcal V_T$; for $v\in\mathcal V_T$ we use the operator $0$ instead. We regard $\varphi$ as a map to the product of the finite discrete space of all subsets of $\mathcal V$, of copies of $\cK(H)$ and $\cK(H_v)$ with the norm, and of the unit balls of $\cB(H_v)$ with the strong operator topology. This is a separable metrizable space. The projection onto the kernel of a positive operator $B$ is the strong limit of $\exp(-tB)$ for $t\to\infty$. We choose positive numbers $c_a$, depending on $\|T_a\|$ in a Borel way, for which the sums $\sum_ac_aT_a^*T_a$ and $\sum_ac_aT_aT_a^*$ converge in norm. Since $P_T$ and $Q_T$ are the projections onto the kernels of these two operators, they depend on $T$ in a Borel way. The set $\cK(H_v)$ is a Borel subset of $\cB(H_v)$, and so $\mathcal V_T$ also depends on $T$ in a Borel way. Hence $\varphi$ is a Borel map.

We show that $\varphi$ has the properties in Lemma~\ref{lem:crit}. Property~(ii) is Lemma~\ref{lem:limit}, because $\mathcal V_{R_m\cdot T}=\mathcal V_T$. For~(i) let $T\in\cX$, $R_m,R\in\cR_C$ and $R_m\to R$ strongly$^*$. Since $T_a$ is compact, $R_mT_aR_m^{-1}\to RT_aR^{-1}$ in norm. The operators $P_TR^*RP_T+1-P_T$ with $R\in\cR_C$ are bounded below by $C^{-2}$, and
\begin{equation}\label{eq:prt}
P_{R\cdot T}=RP_T\bigl(P_TR^*RP_T+1-P_T\bigr)^{-1}P_TR^* .
\end{equation}
Therefore $P_{R_m\cdot T}\to P_{R\cdot T}$ strongly. There is a similar formula for the projection $1-Q_{R\cdot T}$ onto $RF_T$, and so $Q_{R_m\cdot T}\to Q_{R\cdot T}$ strongly. By~\eqref{eq:at} we have $A_{R_m\cdot T}=(Q_{R_m\cdot T}R_m)A_T(R_m^{-1}P_{R_m\cdot T})$. The first factor and the adjoint of the last factor converge strongly, and $(A_T)_v$ is compact for $v\notin\mathcal V_T$. Hence $(A_{R_m\cdot T})_v\to(A_{R\cdot T})_v$ in norm for these $v$.

By Lemma~\ref{lem:crit} isomorphism on $\cX$ is Borel reducible to $\EK$. The dimensions of the spaces $H_v$ are invariants, and there are only countably many possibilities for them. A countable disjoint union of copies of $\EK$ is again a $K_\sigma$ equivalence relation, and therefore it is Borel reducible to $\EK$ by Rosendal's theorem. So isomorphism of representations of $\mathcal Q$ by compact operators is Borel reducible to $\EK$. Conversely, let $a$ be an arrow. If $a$ is a loop at the vertex $v$, we take the space $\ell^2\oplus\ell^2$ at $v$ and the operator $M_x$ from Section~\ref{sec:sq} for $a$. If $a$ is an arrow from $v$ to $w\ne v$, we take the space $\ell^2$ at $v$ and $w$ and the operator $P_x$ for $a$. All other spaces and operators are $0$. By Section~\ref{sec:sq} two of these representations are isomorphic if and only if $x\mathrel{\EK}y$.
\end{proof}

\begin{remark}
Let $B$ and $B'$ be densely defined closed operators on $\ell^2$ with compact resolvent, for instance, on a closed manifold, elliptic differential operators of positive order whose spectrum is not the whole plane. They are similar, that is, $R\dom(B)=\dom(B')$ and $RB=B'R$ for an invertible operator $R$, if and only if they have the same spectrum and $(B-\lambda)^{-1}$ and $(B'-\lambda)^{-1}$ are similar for some $\lambda$ outside of the spectrum. If we take for $\lambda$ the first element outside of the spectrum in an enumeration of a countable dense subset of $\C$, we see that similarity is a Borel relation also on the set of these operators, if they are described by their graphs.
\end{remark}

\subsection{Cowen--Douglas operators}\label{sec:cd}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:borel}(c)}]
First let $1\le n\le\infty$, and let $\Omega_0$ be a countable dense subset of $\Omega$. For $T\in\cB_n(\Omega)$ and $z\in\Omega$ let $Q_z(T)$ be the projection onto $\ker(T-z)$. Since $T-z$ is surjective, the operator $(T-z)(T-z)^*$ is invertible, and
\[
Q_z(T)=1-(T-z)^*\bigl((T-z)(T-z)^*\bigr)^{-1}(T-z).
\]
Hence $Q_z(T)$ is a norm continuous function of $z$, and the spaces $\ker(T-z)$ with $z\in\Omega_0$ span a dense subspace. The set $\cB_n(\Omega)$ is a Borel set. Indeed, $\Omega$ is the union of countably many closed discs, and the operators $T-z$ are surjective for all $z$ in such a disc if and only if there is $c>0$ with $\|(T-z)^*\xi\|\ge c\|\xi\|$ for these $z$ and all $\xi$; it is enough to consider countably many $z$ and $\xi$. The other two conditions have to be checked only for $z\in\Omega_0$, because the dimension of $\ker(T-z)$ is locally constant.

Now let $n<\infty$, and let $(\xi_k)$ be a dense sequence in $\ell^2$. We apply Lemma~\ref{lem:crit} to the group $\cR$ of all invertible operators on $\ell^2$, which acts on $\cB_n(\Omega)$ by conjugation, and to
\[
\varphi(T)=\bigl((T\xi_k)_{k\ge1},(Q_z(T))_{z\in\Omega_0}\bigr),
\]
where we use the norms on $\ell^2$ and $\cK(\ell^2)$. This map is Borel, because $Q_z(T)$ is the strong limit of $\exp(-t(T-z)^*(T-z))$ for $t\to\infty$. Property~(i) holds: if $R_m\to R$ strongly$^*$ in $\cR_C$, then $R_mTR_m^{-1}\to RTR^{-1}$ strongly, and by the formula \eqref{eq:prt}, with the projection onto $\ker(T-z)$ in place of $P_T$, the projections onto $R_m\ker(T-z)$ converge in norm to the projection onto $R\ker(T-z)$, because $\ker(T-z)$ has finite dimension. For~(ii) let $T,T'\in\cB_n(\Omega)$ and $R_m\in\cR_C$ such that $\varphi(T_m)\to\varphi(T')$ for $T_m=R_mTR_m^{-1}$. Since the operators $T_m$ are uniformly bounded, $T_m\to T'$ strongly. We may assume that $R_m\to R$ and $R_m^{-1}\to S$ in the weak operator topology. Let $z\in\Omega_0$ and $\xi\in\ker(T-z)$. Then $R_m\xi\in\ker(T_m-z)$, and so
\[
R_m\xi=Q_z(T_m)R_m\xi=Q_z(T')R_m\xi+o(1)\longrightarrow Q_z(T')R\xi\qquad\text{in norm,}
\]
because $Q_z(T')$ has finite rank. Hence $R_m\xi\to R\xi$ in norm. These vectors $\xi$ span a dense subspace, and therefore $R_m\to R$ strongly. Now let $\eta\in\ker(T'-z)$. The vectors $\eta_m=Q_z(T_m)\eta$ converge to $\eta$ in norm, and $R_m^{-1}\eta_m$ belongs to the finite-dimensional space $\ker(T-z)$. Therefore $R_m^{-1}\eta_m$ converges to $S\eta$ in norm, and the same is true for $R_m^{-1}\eta$. It follows that $R_m^{-1}\to S$ strongly. Therefore $RS=SR=1$, and the limit of $R_mT=T_mR_m$ is $RT=T'R$. Hence $T$ and $T'$ are similar, and by Lemma~\ref{lem:crit} similarity on $\cB_n(\Omega)$ is Borel reducible to $\EK$.

For the converse we use weighted shifts. For $x\in\prod_{j\ge1}\{0,1,\dots,j\}$ let $w(x)=(w_i(x))_{i\ge1}$ be the sequence of numbers $1$ and $2$ that consists of the following blocks of length $2j$, $j=1,2,\dots$: first $x_j$ times the number $2$, then $j-x_j$ times $1$, then $j-x_j$ times $2$, and then $x_j$ times $1$. Let $\beta_i(x)=w_1(x)\cdots w_i(x)$ and $\beta_0(x)=1$. The logarithms with base $2$ of $\beta_i(x)$ and $\beta_i(y)$ agree at the end of every block, and inside of the $j$-th block their difference has absolute value at most $|x_j-y_j|$, with equality in the middle of the block. Therefore the quotients $\beta_i(x)/\beta_i(y)$ and their inverses are bounded if and only if $x\mathrel{\EK}y$. On $\ell^2(\N_0,\C^n)$, which we identify with $\ell^2$, let
\[
B_x(h_0,h_1,\dots)=(w_1(x)h_1,w_2(x)h_2,\dots).
\]
The map $x\mapsto B_x$ is continuous for the strong operator topology. Let $z\in\C$ and $|z|<1$. Since $\|B_x^*h\|\ge\|h\|$ for all $h$, the operator $B_x-z$ is surjective, and its kernel consists of the vectors $(z^i\beta_i(x)^{-1}h_0)_{i\ge0}$ with $h_0\in\C^n$. As in the proof of Theorem~\ref{thm:shift} we see that these spaces, for $z$ in a nonempty open subset of the disc, span a dense subspace. Since $\Omega$ is bounded, there are $r>0$ and $b\in\C$ such that $r^{-1}(\Omega-b)$ is contained in the open unit disc, and then $rB_x+b\in\cB_n(\Omega)$ for all $x$. It remains to show that $B_x$ and $B_y$ are similar if and only if $x\mathrel{\EK}y$. If $x\mathrel{\EK}y$, then the invertible operator $(h_i)\mapsto(\beta_i(x)\beta_i(y)^{-1}h_i)$ intertwines $B_x$ and $B_y$. Conversely, let $RB_x=B_yR$ with an invertible operator $R$. For every $i$ the operator $R$ maps $\ker B_x^{i+1}$ onto $\ker B_y^{i+1}$, and both spaces are the space of all $h$ with $h_j=0$ for $j>i$. Hence the matrix of $R$ is upper triangular, and its diagonal entries $R_{ii}$ are invertible. By comparing the entries with the indices $(0,i)$ in $RB_x^i=B_y^iR$ we get $\beta_i(x)R_{00}=\beta_i(y)R_{ii}$. Hence $\beta_i(x)/\beta_i(y)\le\|R\|\|R_{00}^{-1}\|$ for all $i$, and by symmetry $x\mathrel{\EK}y$.
\end{proof}

If $\Omega$ is not bounded, then $\cB_n(\Omega)$ is empty, because all elements of $\Omega$ are eigenvalues.

\section{The Schroeder--Bernstein problem}\label{sec:sb}

In this section we prove Theorems~\ref{thm:A} and~\ref{thm:X}, and we consider Problem~(III). The notation is independent of the preceding sections.

\subsection{The operators}\label{sec:op}

Let $q\ge1$, and let $u_0,\dots,u_{q-1}$ be the standard basis of $\C^q$. Let $\Pi$ be the orthogonal projection of $\C^q$ onto the line spanned by $u_0+\dots+u_{q-1}$. For $j\in\Z$ let $\lambda_j=1+|j|$, and let $\Lambda_j$ be the operator on $\C^q$ with $\Lambda_ju_a=\lambda_j^au_a$. We define positive invertible operators on $\C^q$ by
\[
B_j=2^{|j|}\Lambda_j,\qquad B'_j=2^{-|j|}\bigl(1-\Pi+\lambda_j^{-1}\Pi\bigr)\quad(j\in\Z),\qquad D_j=2^{-j/2}\Lambda_j^{-1}\quad(j\ge0).
\]
Let $\mu=(\mu_j)_{j\in\Z}$ be a sequence of positive integers, and let $\bE_j=\C^{\mu_j}\otimes\C^q$. We write $B_j$, $B'_j$, $D_j$ and $\Pi$ also for the operators $1\otimes B_j$, $1\otimes B'_j$, $1\otimes D_j$ and $1\otimes \Pi$ on $\bE_j$. Let $H$ be the orthogonal sum of copies $H_j$, $F_j$, $P_j$ of $\bE_j$ for $j\in\Z$ and of copies $G_j$ of $\bE_j$ for $j\ge0$. For $\xi\in\bE_j$ let
\[
h_j(\xi)\in H_j,\qquad f_j(\xi)\in F_j,\qquad p_j(\xi)\in P_j,\qquad g_j(\xi)\in G_j
\]
be the vectors that correspond to $B_j\xi$, $\xi$, $B'_j\xi$ and $D_j\xi$. So $\|h_j(\xi)\|=\|B_j\xi\|$ and so on, and every element of $H_j$ is equal to $h_j(\xi)$ for exactly one $\xi$. We define a linear operator $A=A_\mu$ on $H$ by
\begin{equation}\label{eq:A}
Ah_j(\xi)=f_j(\xi),\qquad Af_j(\xi)=p_j(\xi),\qquad Ap_j(\xi)=0,\qquad Ag_j(\xi)=p_j(\xi).
\end{equation}
Then $A^3=0$. The norms of the restrictions of $A$ to $H_j$, $F_j$ and $G_j$ are at most
\[
\|B_j^{-1}\|=2^{-|j|},\qquad\|B'_j\|\le2^{-|j|},\qquad\|B'_jD_j^{-1}\|\le2^{-j/2}\lambda_j^{q-1}.
\]
These numbers tend to $0$ for $|j|\to\infty$. Since $A$ is an orthogonal sum of operators on the finite-dimensional spaces $H_j\oplus F_j\oplus P_j\oplus G_j$, it is a compact operator.

Let $F$ and $P$ be the closed linear spans of all $F_j$ and of all $P_j$, and for $j\ge0$ let
\[
e_j(\xi)=f_j(\xi)-g_j(\xi)\qquad(\xi\in\bE_j).
\]
By~\eqref{eq:A} the closure of the range of $A$ is $F\oplus P$, the closure of the range of $A^2$ is $P$, and the kernel of $A$ is the closed linear span $N$ of $P$ and of all vectors $e_j(\xi)$ with $j\ge0$. Let
\[
\bF=\bigoplus_{j\in\Z}\bE_j,\qquad\bF_+=\bigoplus_{j\ge0}\bE_j .
\]
We identify $(F\oplus P)/P$ with $\bF$ and $N/P$ with $\bF_+$, such that the classes of $f_j(\xi)$ and of $e_j(\xi)$ correspond to $\xi\in\bE_j$. The norm of the class of $\sum_je_j(\xi_j)$ in $N/P$ is $(\sum_j\|\xi_j\|^2+\|D_j\xi_j\|^2)^{1/2}$, and $\|D_j\|\le1$. So the norms of $N/P$ and of $\bF_+$ are equivalent.

\subsection{An index that is divisible by \texorpdfstring{$q$}{q}}\label{sec:index}

\begin{proposition}\label{prop:index}
Let $m,n\ge0$ and $A=A_\mu$. If $A\oplus0_m$ and $A\oplus0_n$ are similar, then $m-n$ is divisible by $q$.
\end{proposition}

Let $U:H\oplus\C^m\to H\oplus\C^n$ be an invertible operator with $U(A\oplus0_m)=(A\oplus0_n)U$, and let $Rx$ be the first component of $U(x,0)$ for $x\in H$. This defines an operator $R$ on $H$ with $RA=AR$. It maps the spaces $F\oplus P$, $P$ and $N$ into themselves. Let
\[
\br=(r_{ij})_{i,j\in\Z}:\bF\to\bF,\qquad\br'=(r'_{ij})_{i,j\ge0}:\bF_+\to\bF_+
\]
be the operators that $R$ induces on $(F\oplus P)/P$ and on $N/P$, with entries $r_{ij},r'_{ij}\in\cB(\bE_j,\bE_i)$. The operator $U$ maps the kernel $N\oplus\C^m$ of $A\oplus0_m$ onto the kernel $N\oplus\C^n$ of $A\oplus0_n$, and it maps $P\oplus0$ onto $P\oplus0$, because this is the closure of the range of the square of both operators. So $U$ induces an invertible operator from $N/P\oplus\C^m$ to $N/P\oplus\C^n$, and $\br'$ is its compression to $N/P$. The embedding of $N/P$ into $N/P\oplus\C^m$ has the index $-m$, and the projection of $N/P\oplus\C^n$ onto $N/P$ has the index $n$. Therefore $\br'$ is a Fredholm operator, and
\begin{equation}\label{eq:ind}
\ind\br'=n-m .
\end{equation}
Let $\br_+=(r_{ij})_{i,j\ge0}$ be the compression of $\br$ to $\bF_+$.

\begin{lemma}\label{lem:est}
The operator $\br_+-\br'$ is compact, and there is a constant $C$ such that for all $i,j\ge0$
\begin{equation}\label{eq:est}
\|B_ir_{ij}B_j^{-1}\|\le C,\qquad\|B'_ir_{ij}B'^{-1}_j\|\le C,\qquad\|D_ir_{ij}D_j^{-1}\|\le C .
\end{equation}
\end{lemma}

\begin{proof}
Let $c=\|R\|$. Let $\xi\in\bE_j$. The component of $Rh_j(\xi)$ in the closed linear span of all $H_i$ has the form $\sum_ih_i(t_{ij}\xi)$ with $t_{ij}\in\cB(\bE_j,\bE_i)$. The operator $A$ maps the other summands of $H$ into $P$. So $Rf_j(\xi)=ARh_j(\xi)$ is equal to $\sum_if_i(t_{ij}\xi)$ modulo $P$, and hence $t_{ij}=r_{ij}$. Since the component of $Rh_j(\xi)$ in $H_i$ is $h_i(r_{ij}\xi)$, we have $\|B_ir_{ij}\xi\|\le c\|B_j\xi\|$. This is the first estimate. The vector $Rf_j(\xi)$ belongs to the closure of the range of $A$, so it is equal to $\sum_if_i(r_{ij}\xi)$ plus an element of $P$. We apply $A$ and get $Rp_j(\xi)=\sum_ip_i(r_{ij}\xi)$, and the second estimate follows.

Now let $j\ge0$. Modulo $P$ we have
\[
Rg_j(\xi)=Rf_j(\xi)-Re_j(\xi)=\sum_{i\in\Z}f_i(r_{ij}\xi)-\sum_{i\ge0}f_i(r'_{ij}\xi)+\sum_{i\ge0}g_i(r'_{ij}\xi).
\]
Hence the component of $Rg_j(\xi)$ in $G_i$ is $g_i(r'_{ij}\xi)$, and the component in $F_i$ is $f_i((r_{ij}-r'_{ij})\xi)$ for $i\ge0$. The first statement gives $\|D_ir'_{ij}D_j^{-1}\|\le c$. By the second statement there is an operator $L$ on $\bF_+$ with $\|L\|\le c$ and $r_{ij}-r'_{ij}=L_{ij}D_j$ for all $i,j\ge0$. Since $\|D_j\|\to0$ for $j\to\infty$ and since the spaces $\bE_j$ have finite dimension, $\br_+-\br'$ is compact. Finally, $\|D_i(r_{ij}-r'_{ij})D_j^{-1}\|=\|D_iL_{ij}\|\le c$, and we get the third estimate with $C=2c$.
\end{proof}

We write $r_{ij}=(r_{ij}^{ab})_{0\le a,b<q}$ with $r_{ij}^{ab}\in\cB(\C^{\mu_j},\C^{\mu_i})$, so that $r_{ij}(\zeta\otimes u_b)=\sum_ar_{ij}^{ab}\zeta\otimes u_a$. The first and the third estimate in~\eqref{eq:est} say that for $i,j\ge0$
\begin{equation}\label{eq:sbab}
2^{i-j}\lambda_i^a\lambda_j^{-b}\|r_{ij}^{ab}\|\le C,\qquad2^{(j-i)/2}\lambda_i^{-a}\lambda_j^b\|r_{ij}^{ab}\|\le C .
\end{equation}

\begin{lemma}\label{lem:decay}
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a constant $C'$ with $\|r_{ij}\|\le C'2^{-|i-j|/4}$ for all $i,j\ge0$.
\item Let $s_{ij}=\frac1q\sum_ar_{ij}^{aa}$. For every $k\ge0$ the norm of $r_{ij}-s_{ij}\otimes1$ tends to $0$ for $i,j\to\infty$ with $|i-j|\le k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If we multiply the two inequalities in~\eqref{eq:sbab}, then the powers of $\lambda_i$ and $\lambda_j$ cancel, and we get $2^{(i-j)/2}\|r_{ij}^{ab}\|^2\le C^2$. This proves the claim for $i\ge j$. Let $i<j$. Since $(1-\Pi)B'_i=2^{-i}(1-\Pi)$ and $\|B'_j\|\le2^{-j}$, the second estimate in~\eqref{eq:est} gives
\[
\|(1-\Pi)r_{ij}\|=2^i\|(1-\Pi)B'_ir_{ij}\|\le2^iC\|B'_j\|\le C2^{-(j-i)} .
\]
The kernel of $1-\Pi$ consists of the vectors in $\C^{\mu_i}\otimes\C^q$ with equal components. Therefore $\|r_{ij}^{ab}-r_{ij}^{0b}\|\le2C2^{-(j-i)}$ for all $a$ and $b$. By the second inequality in~\eqref{eq:sbab} for $a=0$ we have $\|r_{ij}^{0b}\|\le C2^{-(j-i)/2}$. Hence $\|r_{ij}^{ab}\|\le3C2^{-(j-i)/2}$.

(b) Let $|i-j|\le k$. Then $\lambda_j\le(1+k)\lambda_i$ and $\lambda_i\le(1+k)\lambda_j$. For $a>b$ the first inequality in~\eqref{eq:sbab} shows that $r_{ij}^{ab}\to0$, and for $a<b$ the second inequality shows this. By the second estimate in~\eqref{eq:est},
\[
2^{j-i}\lambda_j\|(1-\Pi)r_{ij}\Pi\|=\|(1-\Pi)B'_ir_{ij}B'^{-1}_j\Pi\|\le C ,
\]
and hence $(1-\Pi)r_{ij}\Pi\to0$. Together with the first two statements this shows that $r_{ij}^{aa}-r_{ij}^{bb}\to0$ for all $a$ and $b$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:index}]
Let $\bs=(s_{ij})_{i,j\ge0}$. This is a bounded operator on $\bigoplus_{j\ge0}\C^{\mu_j}$, because it is the arithmetic mean of $q$ compressions of $\br_+$. The operator $\br_+-\bs\otimes1$ has the entries $r_{ij}-s_{ij}\otimes1$. By Lemma~\ref{lem:decay}(a) and the Schur test it is the limit in norm, for $k\to\infty$, of the operators that we get if we replace all entries with $|i-j|>k$ by $0$. These operators are compact by Lemma~\ref{lem:decay}(b), because the spaces $\bE_j$ have finite dimension. So $\br_+-\bs\otimes1$ is compact, and by Lemma~\ref{lem:est} $\br'-\bs\otimes1$ is compact. Hence $\bs\otimes1$ is a Fredholm operator with the same index as $\br'$. It is the orthogonal sum of $q$ copies of $\bs$. Therefore $\bs$ is a Fredholm operator, and by~\eqref{eq:ind} we have $n-m=q\ind\bs$.
\end{proof}

\subsection{Similarities}\label{sec:sim}

For a sequence $\mu=(\mu_j)_{j\in\Z}$ of positive integers let $\cJ(\mu)$ be the set of all pairs $(j,s)$ with $j\in\Z$ and $1\le s\le\mu_j$. We call $j$ the \emph{level} of $(j,s)$, and we denote by $\cJ_+(\mu)$ the set of all elements with level $j\ge0$.

\begin{lemma}\label{lem:theta}
Let $\mu$ and $\nu$ be sequences of positive integers, and let $\theta:\cJ(\mu)\to\cJ(\nu)$ be a bijection such that the levels of $x$ and $\theta(x)$ differ by at most $1$ for all $x$. Suppose that $\theta(\cJ_+(\mu))\subseteq\cJ_+(\nu)$ and that the complement of $\theta(\cJ_+(\mu))$ in $\cJ_+(\nu)$ has a finite number $d$ of elements. Then $A_\mu\oplus0_{dq}\sim A_\nu$.
\end{lemma}

\begin{proof}
Let $v_1,v_2,\dots$ be the standard basis of $\C^{\mu_j}$ or $\C^{\nu_j}$. For $x=(j,s)$ and $\eta\in\C^q$ we write $h_x(\eta)=h_j(v_s\otimes\eta)$, and similarly for $f$, $p$, $g$ and $e$. We define a linear map $U$ by
\[
Uh_x(\eta)=h_{\theta(x)}(\eta),\quad Uf_x(\eta)=f_{\theta(x)}(\eta),\quad Up_x(\eta)=p_{\theta(x)}(\eta),\quad Ug_x(\eta)=g_{\theta(x)}(\eta),
\]
where $x\in\cJ(\mu)$, and $x\in\cJ_+(\mu)$ for $g_x$. If $i$ and $j$ differ by at most $1$, then $\lambda_i/\lambda_j\in[\frac12,2]$, and the norms of $B_iB_j^{-1}$, $B'_iB'^{-1}_j$ and $D_iD_j^{-1}$ (for $i,j\ge0$) are at most $2^{q+1}$. Hence $U$ is an isomorphism from the space of $A_\mu$ onto the orthogonal sum of all spaces of $A_\nu$ except for the spaces $g_y(\C^q)$ with $y\in\cJ_+(\nu)\setminus\theta(\cJ_+(\mu))$. We extend $U$ to the orthogonal sum with $\C^{dq}$: the $d$ copies of $\C^q$ correspond to the elements $y$ of $\cJ_+(\nu)\setminus\theta(\cJ_+(\mu))$, and an element $\eta$ of the copy with the index $y$ is mapped to $e_y(\eta)=f_y(\eta)-g_y(\eta)$. Since $f_y(\eta)$ belongs to the range of $U$, the extended operator is invertible. By~\eqref{eq:A} it intertwines $A_\mu\oplus0_{dq}$ and $A_\nu$, because $A_\nu e_y(\eta)=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let $A=A_\mu$ with $\mu_j=1$ for all $j$. The bijection $(j,1)\mapsto(j+1,1)$ satisfies the assumptions of Lemma~\ref{lem:theta} with $d=1$. So $A\oplus0_q\sim A$, and $A\oplus0_m\sim A\oplus0_n$ if $m-n$ is divisible by $q$. The converse is Proposition~\ref{prop:index}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:X}]
Let $Y=A_\mu$ with $\mu_j=2^{|j|}$. We show that
\begin{equation}\label{eq:Y}
Y\oplus0_q\sim Y,\qquad Y\oplus Y\sim Y .
\end{equation}
For the first statement we use the bijection that maps $(j,1)$ to $(j+1,1)$ for all $j\in\Z$ and that fixes all other elements of $\cJ(\mu)$. It satisfies the assumptions of Lemma~\ref{lem:theta} with $d=1$. For the second statement note that $Y\oplus Y$ is unitarily equivalent to $A_{2\mu}$. We construct a bijection $\theta:\cJ(2\mu)\to\cJ(\mu)$. For $j\ge0$ there are $2^{j+1}$ elements of level $j$ in $\cJ(2\mu)$, and $\theta$ maps them onto the elements of level $j+1$ in $\cJ(\mu)$. For $j=-n<0$ there are $2^{n+1}$ elements of level $j$ in $\cJ(2\mu)$. The map $\theta$ sends one of them to the level $j+1$, one of them to the level $j$, and the remaining $2^{n+1}-2$ to the level $j-1$. So the number of elements that are sent to the level $-n$ of $\cJ(\mu)$ is $1+1+(2^n-2)=2^n$ for $n\ge1$, and it is $1$ for the level $0$. Therefore $\theta$ can be chosen as a bijection. It satisfies the assumptions of Lemma~\ref{lem:theta} with $d=1$, because exactly the element of level $0$ in $\cJ_+(\mu)$ does not belong to $\theta(\cJ_+(2\mu))$. So $Y\oplus Y\oplus0_q\sim Y$, and by the first statement in~\eqref{eq:Y} $Y\oplus Y\sim Y\oplus(Y\oplus0_q)\sim Y$.

Let $X=Y\oplus0_1$. This is a compact operator with $X^3=0$, and $X^{(n)}\sim Y^{(n)}\oplus0_n\sim Y\oplus0_n$ for all $n\ge1$ by~\eqref{eq:Y}. If $m-n$ is divisible by $q$, then $Y\oplus0_m\sim Y\oplus0_n$ by~\eqref{eq:Y}, and hence $X^{(m)}\sim X^{(n)}$. The converse follows from Proposition~\ref{prop:index}.
\end{proof}

\begin{remark}
For the operator $A$ in Theorem~\ref{thm:A} and for $A\oplus0_n$ the operators that are considered in Section~\ref{sec:comp}, the compressions of the identity from the kernel to the orthogonal complement of the range, are compact, because $\|D_j\|\to0$ for $j\to\infty$. So also in this case a compact operator can be similar to its orthogonal sum with a zero operator.
\end{remark}

\begin{remark}
The norm of the $j$-th block of $A$ is at most a constant times $2^{-|j|/2}(1+|j|)^{q-1}$. So the operator $A$ in the proof of Theorem~\ref{thm:A} belongs to all Schatten classes. The proofs remain the same, with other constants, if $2^{|j|}$, $2^{-|j|}$ and $2^{-j/2}$ in the definition of $B_j$, $B'_j$ and $D_j$ are replaced by $M^{|j|}$, $M^{-|j|}$ and $M^{-j/2}$ for some $M\ge2$. If $p>0$ and $M>4^{1/p}$, then the operator $X$ belongs to the Schatten class with the exponent $p$. It cannot belong to all Schatten classes, because $X\sim X^{(q+1)}$ implies that its singular numbers decrease at most like a power of $n$.
\end{remark}

\subsection{The third problem}\label{sec:third}

\begin{proposition}
Let $S$ be an operator on a finite-dimensional space. If $S\oplus T\sim S\oplus T'$, then $T\sim T'$.
\end{proposition}

\begin{proof}
By the Jordan form and by induction we may assume that $S$ is a Jordan block on $\C^n$. Then the commutant of $S$ consists of the polynomials in $S$. It is a commutative algebra in which every element is invertible or nilpotent. Let $U=\begin{pmatrix}a&b\\c&d\end{pmatrix}$ be an invertible operator with $U(S\oplus T)=(S\oplus T')U$, and let $a'$, $b'$ be the entries in the first row of $U^{-1}$. Then $a$ and $a'$ commute with $S$, and $Sb'=b'T'$, $T'c=cS$, so that $b'c$ commutes with $S$ too, and $a'a+b'c=1$. If $a$ is nilpotent, then $a'a$ is nilpotent too, hence $b'c=1-a'a$ is invertible, and $a+b'c$ is invertible. In this case we replace $U$ by $\begin{pmatrix}1&b'\\0&1\end{pmatrix}U$; this operator also intertwines $S\oplus T$ and $S\oplus T'$. So we may assume that $a$ is invertible. Then $d-ca^{-1}b$ is an invertible operator, and it intertwines $T$ and $T'$.
\end{proof}

\section{Abelian groups}\label{sec:gamma}

In this section we prove Theorem~\ref{thm:gamma} and Corollary~\ref{cor:K}. We use the notation of Section~\ref{sec:sb}, but not that of the earlier sections. Let $(q_k)_{k\ge1}$ be a sequence of positive integers, and let $\mathcal G$ be the quotient of the group $\prod_k\Z/q_k$ by its subgroup $\bigoplus_k\Z/q_k$.

\begin{lemma}\label{lem:G}
If $q_k=k$ for all $k$, then every abelian group whose cardinality is at most $2^{\aleph_0}$ is isomorphic to a subgroup of $\mathcal G$.
\end{lemma}

\begin{proof}
Such a group is a subgroup of a divisible group of cardinality at most $2^{\aleph_0}$, and a divisible group is a direct sum of copies of $\mathbb Q$ and of subgroups of $\mathbb Q/\Z$. So it is sufficient to find a subgroup of $\mathcal G$ that is isomorphic to a direct sum of $2^{\aleph_0}$ copies of $\mathbb Q\oplus\mathbb Q/\Z$. For a set $M$ of positive integers let $\mathcal G_M$ be the group of the classes in $\mathcal G$ of all elements $(a_k)$ with $a_k=0$ for $k\notin M$. There is a family of $2^{\aleph_0}$ infinite subsets of $\{n!:n\ge1\}$ such that any two of them have a finite intersection. If $M_1,\dots,M_r$ are different sets of this family, then the sum of the subgroups $\mathcal G_{M_1},\dots,\mathcal G_{M_r}$ is direct, because outside of a finite set every $k$ belongs to at most one of the sets $M_i$.

It remains to show that $\mathcal G_M$ contains subgroups that are isomorphic to $\mathbb Q/\Z$ and to $\mathbb Q$ for every infinite set $M\subseteq\{n!:n\ge1\}$; their sum is direct, because the first one is a torsion group and the second one is torsion-free. For $x\in\mathbb Q$ we have $xk\in\Z$ for all but finitely many $k\in M$. We assign to $x$ the class of the element with the components $xk$ modulo $k$ for these $k$ and $0$ for the other ones. This is a homomorphism from $\mathbb Q$ to $\mathcal G_M$ with the kernel $\Z$. For the second subgroup we use the components $x\lfloor n/2\rfloor!$ modulo $k$ for $k=n!\in M$ if this is an integer, and $0$ otherwise. This is a homomorphism from $\mathbb Q$ to $\mathcal G_M$ too. It is injective, because $0<|x|\lfloor n/2\rfloor!<n!$ for $x\ne0$ and all large $n$.
\end{proof}

\subsection{The operators}
Let $j_1<j_2<\cdots$ be positive integers. We call the set of all integers $j$ with $j_k\le j<j_{k+1}$ the $k$-th \emph{strip}. We suppose that every strip has at least three elements; further conditions on the numbers $j_k$ follow later. In the $k$-th strip let
\[
\lambda_j=1+\min(j-j_k,\,j_{k+1}-1-j).
\]
So $\lambda_j=1$ for the first and the last element of the strip, $\lambda_j$ is large in the middle of a long strip, $\lambda_j\le j$, and $\lambda_i\le(1+|i-j|)\lambda_j$ if $i$ and $j$ belong to the same strip. Let $q=q_k$, let $u_0,\dots,u_{q-1}$ be the standard basis of $\C^q$, let $\Pi$ be the orthogonal projection of $\C^q$ onto the line spanned by $u_0+\dots+u_{q-1}$, and let $\Lambda_ju_a=\lambda_j^{a/q}u_a$. As in Section~\ref{sec:op} we define
\[
B_j=2^j\Lambda_j,\qquad B'_j=2^{-j}\bigl(1-\Pi+\lambda_j^{-1}\Pi\bigr),\qquad D_j=2^{-j/2}\Lambda_j^{-1}.
\]
An \emph{admissible} sequence $\bE=(\bE_j)_{j\ge j_1}$ consists of finite-dimensional Hilbert spaces $\bE_j$ such that $\bE_j=\C^{\mu_j}\otimes\C^{q_k}$ with some $\mu_j\ge0$ if $j_k<j<j_{k+1}$, while the spaces $\bE_{j_k}$ are arbitrary. For $j_k<j<j_{k+1}$ we write $B_j$, $B'_j$, $D_j$ and $\Lambda_j$ also for the operators $1\otimes B_j$, $1\otimes B'_j$, $1\otimes D_j$ and $1\otimes\Lambda_j$ on $\bE_j$. On $\bE_{j_k}$ these letters denote the scalars $2^{j}$, $2^{-j}$, $2^{-j/2}$ and $1$ with $j=j_k$. We define the operator $A_\bE$ by~\eqref{eq:A} on the orthogonal sum of copies $H_j,F_j,P_j,G_j$ of $\bE_j$, now for all $j\ge j_1$; so also the spaces $G_j$ are present for all levels $j$. As in Section~\ref{sec:op} we see that $A_\bE^3=0$ and that $A_\bE$ is compact, because the norms of the restrictions of $A_\bE$ to $H_j$, $F_j$ and $G_j$ are at most $2^{-j}$, $2^{-j}$ and $2^{-j/2}j$. For admissible sequences $\bE$ and $\bE'$ the operator $A_\bE\oplus A_{\bE'}$ is equal to $A_{\bE\oplus\bE'}$ with $(\bE\oplus\bE')_j=\bE_j\oplus\bE'_j$.

\subsection{Intertwining operators}
Let $\bE$ and $\bE'$ be admissible, and let $U$ be an operator with $UA_\bE=A_{\bE'}U$ and $\|U\|\le c$. As in Section~\ref{sec:index}, $U$ induces an operator $\br=(r_{ij})$ from $\bF=\bigoplus_j\bE_j$ to $\bF'=\bigoplus_j\bE'_j$ with $\|\br\|\le c$, where we identify the quotient of the closures of the ranges of $A_\bE$ and of $A_\bE^2$ with $\bF$. The operator $U$ also maps the kernel of $A_\bE$ into the kernel of $A_{\bE'}$. Now the vectors $e_j(\xi)=f_j(\xi)-g_j(\xi)$ exist for all levels $j\ge j_1$, and so $U$ induces an operator $\br'=(r'_{ij})$ from $\bF$ to $\bF'$ on the quotients of the kernels by the closures of the ranges of $A_\bE^2$ and $A_{\bE'}^2$. The proof of Lemma~\ref{lem:est}, in which all sums now run over $i\ge j_1$, shows that $r_{ij}-r'_{ij}=L_{ij}D_j$ for an operator $L=(L_{ij})$ with $\|L\|\le c$, and it gives
\begin{equation}\label{eq:est2}
\|B_ir_{ij}B_j^{-1}\|\le2c,\qquad\|B'_ir_{ij}B'^{-1}_j\|\le2c,\qquad\|D_ir_{ij}D_j^{-1}\|\le2c\qquad\text{for all }i,j\ge j_1 .
\end{equation}
If $U$ is invertible, then $\br$ is invertible, and $\br^{-1}$ is induced by $U^{-1}$. Let $n_k=j_k+\lfloor(j_{k+1}-j_k)/2\rfloor$ be the middle of the $k$-th strip.

\begin{lemma}\label{lem:strip}
\begin{enumerate}[label=\textup{(\alph*)}]
\item We have $\|r_{ij}\|\le2c\,2^{-(i-j)/4}$ for $i\ge j$.
\item If $i$ belongs to the $k$-th strip, then $\|r_{ij}\|\le6c\sqrt{q_k}\,2^{-(j-i)/2}$ for $i<j$.
\item Let $w\ge1$ and $\delta>0$. There is a number $l_0$, which depends only on $c$, $w$, $\delta$ and $q_k$, such that the following is true if $j_{k+1}-j_k\ge l_0$. For all $i,j$ with $|i-n_k|\le2w$ and $|j-n_k|\le2w$ there is an operator $s_{ij}$ with $\|r_{ij}-s_{ij}\otimes1\|\le\delta$, for all $\bE$, $\bE'$ and $U$ as above and for all choices of the other numbers $j_l$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function $z\mapsto\Lambda_i^zr_{ij}\Lambda_j^{-z}$ is analytic and bounded for $|\operatorname{Re}z|\le1$, and the operators $\Lambda_i^{z}$ are unitary if $z$ is purely imaginary. So for $\operatorname{Re}z=1$ and $\operatorname{Re}z=-1$ its norm is at most
\[
\|\Lambda_ir_{ij}\Lambda_j^{-1}\|\le2c\,2^{-(i-j)}\qquad\text{and}\qquad\|\Lambda_i^{-1}r_{ij}\Lambda_j\|\le2c\,2^{(i-j)/2}
\]
by~\eqref{eq:est2}. By the three lines theorem $\|r_{ij}\|^2\le(2c)^22^{-(i-j)/2}$.

(b) If $i=j_k$, then $B'_i=2^{-i}$, and the second estimate in~\eqref{eq:est2} gives $\|r_{ij}\|\le2c\,2^i\|B'_j\|\le2c\,2^{i-j}$. Let $i>j_k$. As in the proof of Lemma~\ref{lem:decay}(a) we get $\|(1-\Pi)r_{ij}\|\le2c\,2^{i-j}$, and the third estimate in~\eqref{eq:est2} shows that the component of $r_{ij}\xi$ at $u_0$ has norm at most $2c\,2^{i/2}\|D_j\|\|\xi\|\le2c\,2^{-(j-i)/2}\|\xi\|$. All components of $\Pi r_{ij}\xi$ are equal, and the component at $u_0$ is the difference of the components at $u_0$ of $r_{ij}\xi$ and of $(1-\Pi)r_{ij}\xi$. Therefore $\|\Pi r_{ij}\|\le4c\sqrt{q_k}\,2^{-(j-i)/2}$, and the claim follows.

(c) If the strip is long, then all these $i$ and $j$ are elements of the strip different from $j_k$, and $\lambda_i$ and $\lambda_j$ are large. Let $r_{ij}=(r_{ij}^{ab})_{0\le a,b<q}$ with $q=q_k$. As in the proof of Lemma~\ref{lem:decay}(b) the estimates in~\eqref{eq:est2} show that $\|r_{ij}^{ab}\|$ for $a\ne b$ is at most a constant times $\lambda_i^{-1/q}$ and that $\|(1-\Pi)r_{ij}\Pi\|$ is at most a constant times $\lambda_j^{-1}$, where the constants depend only on $c$ and $w$. So for $s_{ij}=\frac1q\sum_ar_{ij}^{aa}$ the norm of $r_{ij}-s_{ij}\otimes1$ has a bound that depends only on $c$, $w$, $q$, $\lambda_i$ and $\lambda_j$ and that tends to $0$ for $\lambda_i,\lambda_j\to\infty$ if $c$, $w$ and $q$ are fixed.
\end{proof}

\subsection{Dimensions modulo \texorpdfstring{$q_k$}{qk}}
For an admissible sequence $\bE$ let $S_k(\bE)=\sum_{j<n_k}\dim\bE_j$.

\begin{lemma}\label{lem:div}
Let $k\ge1$, and let $j_1,\dots,j_k$ be given. If $j_{k+1}$ is sufficiently large, then the following is true for all $j_{k+2},j_{k+3},\dots$ and for all admissible sequences $\bE$ and $\bE'$. If $U$ is an invertible operator with $UA_\bE=A_{\bE'}U$ and with $\|U\|\le k$ and $\|U^{-1}\|\le k$, then $S_k(\bE)-S_k(\bE')$ is divisible by $q_k$.
\end{lemma}

\begin{proof}
Let $c=k$, $q=q_k$ and $n=n_k$. Let $\br:\bF\to\bF'$ be induced by $U$, and let $Q'$ be the projection of $\bF'$ onto the orthogonal sum of the spaces $\bE'_j$ with $j<n$. Then $e=\br^{-1}Q'\br$ is an idempotent operator on $\bF$ of rank $S_k(\bE')$. For $w\ge1$ let $Q_-$, $Q_0$ and $Q_+$ be the projections of $\bF$ onto the orthogonal sums of the spaces $\bE_j$ with $j<n-w$, with $n-w\le j<n+w$, and with $j\ge n+w$. We consider the operators
\[
Q_+\br^{-1}Q',\qquad Q'\br Q_+,\qquad(1-Q')\br Q_-,\qquad Q_-\br^{-1}(1-Q').
\]
For all their entries the row index $i$ and the column index $j$ differ by at least $w$, and if $i<j$, then $i<n$. So by Lemma~\ref{lem:strip}(a),~(b) and by the Schur test their norms are at most a number $\eta(w)$ that depends only on $c$, $w$ and $\max(q_1,\dots,q_k)$ and that tends to $0$ for $w\to\infty$. Hence $Q_+e$, $eQ_+$, $(1-e)Q_-$ and $Q_-(1-e)$ have norm at most $c\,\eta(w)$, and the equation
\[
e-(Q_-+Q_0eQ_0)=Q_+e+(1-Q_+)eQ_+-Q_-(1-e)(Q_-+Q_0)-Q_0(1-e)Q_-
\]
shows that $\|e-(Q_-+Q_0eQ_0)\|\le4c\,\eta(w)$.
In $Q_0eQ_0=Q_0\br^{-1}Q'\br Q_0$ the levels $j<n-2w$ of $Q'$ contribute at most $c\,\eta(w)$, again by Lemma~\ref{lem:strip}(a). For the other levels we use Lemma~\ref{lem:strip}(c) for $\br$ and for $\br^{-1}$. So there is an operator $b$ on $\bigoplus_{n-w\le j<n+w}\C^{\mu_j}$ with
\[
\|Q_0eQ_0-b\otimes1\|\le c\,\eta(w)+\delta,
\]
where $\delta\to0$, uniformly for all $\bE$, $\bE'$ and $U$, if $w$ is fixed and $j_{k+1}\to\infty$. We choose first $w$ and then $j_{k+1}$ sufficiently large. Then $Q_-+b\otimes1$ is as close to the idempotent $e$ as we like. So $b^2-b$ is small, and $\|b\|$ is bounded in terms of $c$. Hence $b_1=\frac12+(b-\frac12)(1+4(b^2-b))^{-1/2}$ is an idempotent operator close to $b$, and $\tilde e=Q_-+b_1\otimes1$ is an idempotent operator with $\|\tilde e-e\|<1$. Two such idempotent operators have the same rank, because $\tilde e$ is injective on the range of $e$ and $e$ is injective on the range of $\tilde e$. Therefore
\[
S_k(\bE')=\operatorname{rank}\tilde e=\sum_{j<n-w}\dim\bE_j+q\operatorname{rank}b_1,\qquad S_k(\bE)=\sum_{j<n-w}\dim\bE_j+q\sum_{n-w\le j<n}\mu_j .
\]
This proves the claim.
\end{proof}

\subsection{The family}
We choose $j_1<j_2<\cdots$ one after the other such that $4^{j_k}\ge100q_k$ for all $k$ and such that the statement of Lemma~\ref{lem:div} holds for all $k$. For $a=(a_k)\in\prod_k\Z/q_k$ let $\bE^a$ be an admissible sequence with
\[
\dim\bE_j^a=q_k\lceil4^j/q_k\rceil\quad(j_k<j<j_{k+1}),\qquad4^{j_k}\le\dim\bE_{j_k}^a<4^{j_k}+q_k ,
\]
where the dimensions of the spaces $\bE_{j_k}^a$ are chosen one after the other such that $S_k(\bE^a)$ belongs to the class $a_k$ modulo $q_k$. This is possible, because $j_k<n_k$ and because the levels $j$ with $j_k<j<n_k$ contribute multiples of $q_k$. Let $T_a=A_{\bE^a}$.

\begin{lemma}\label{lem:T}
Let $a,b,d\in\prod_k\Z/q_k$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $T_a\sim T_b$, then $a_k=b_k$ for all but finitely many $k$.
\item If $a_k+b_k=d_k$ for all but finitely many $k$, then $T_a\oplus T_b\sim T_d$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $U$ is an invertible operator with $UT_a=T_bU$, then we have $a_k=b_k$ for all $k\ge\max(\|U\|,\|U^{-1}\|)$ by Lemma~\ref{lem:div}.

(ii) Let $\sigma_j=\dim(\bE_j^a\oplus\bE_j^b)$, $\delta_j=\dim\bE_j^d$ and $x_j=\sum_{i<j}(\sigma_i-\delta_i)$. By the choice of the dimensions $\sigma_j\in[2,2.02)\cdot4^j$ and $\delta_j\in[1,1.01)\cdot4^j$. So $0\le\sigma_j-\delta_j\le1.02\cdot4^j$ and $0\le x_j\le0.34\cdot4^j$, and hence $x_j\le\delta_j$ and $x_{j+1}\le\sigma_j$. We have $\sigma_j-x_{j+1}=\delta_j-x_j$. Therefore there is a unitary operator $r$ from $\bigoplus_j(\bE_j^a\oplus\bE_j^b)$ to $\bigoplus_j\bE_j^d$ that maps for every $j$ a subspace of $\bE_j^a\oplus\bE_j^b$ of dimension $x_{j+1}$ into $\bE_{j+1}^d$ and its orthogonal complement into $\bE_j^d$. Let $k$ be such that $a_k+b_k=d_k$. Then $x_{n_k}=S_k(\bE^a)+S_k(\bE^b)-S_k(\bE^d)$ is divisible by $q_k$, and hence $x_j$ is divisible by $q_k$ for $j_k<j\le j_{k+1}$. So for $j_k<j<j_{k+1}$ we can choose both the subspace of $\bE_j^a\oplus\bE_j^b$ and the image in $\bE_j^d$ of the subspace from the level $j-1$ of the form $V\otimes\C^{q_k}$. Then the restrictions of $r$ that map from one of these levels to one of these levels can be chosen of the form (isometry)$\,\otimes1$.

We define $U$ by $Uh_j(\xi)=h(r\xi)$, $Uf_j(\xi)=f(r\xi)$, $Up_j(\xi)=p(r\xi)$ and $Ug_j(\xi)=g(r\xi)$, where $h(\xi')=\sum_jh_j(\xi'_j)$ for a vector $\xi'$ with the components $\xi'_j$, and similarly for $f$, $p$ and $g$. By~\eqref{eq:A} we have $U(T_a\oplus T_b)=T_dU$. If $|i-j|\le1$ and if $i$ and $j$ belong to the same strip, then $B_iB_j^{-1}$, $B'_iB'^{-1}_j$, $D_iD_j^{-1}$ have norm at most $4$. This gives a uniform bound for the parts of $U$ and $U^{-1}$ that act between two levels of the form $j_k<j<j_{k+1}$ of a strip with $a_k+b_k=d_k$, because there $r$ and $r^{-1}$ have the form (isometry)$\,\otimes1$. At the first and at the last level of a strip the operators $B_j$, $B'_j$, $D_j$ are scalars, and at the second level they are equal to scalars up to factors between $\frac12$ and $2$, because $\lambda_j\le2$ for $j=j_k+1$. So we have a uniform bound also for the parts of $U$ and $U^{-1}$ that act on the level $j_k$, between the levels $j_k$ and $j_k+1$, and between the levels $j_{k+1}-1$ and $j_{k+1}$, where $r$ can be an arbitrary isometry. The other strips contain only finitely many levels. Hence $U$ is bounded and invertible.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:gamma}}]
Let $q_k=k$ for all $k$. By Lemma~\ref{lem:T}(ii) with $b=0$ we have $T_a\oplus T_0\sim T_{a'}$ if $a_k=a'_k$ for all but finitely many $k$, and in particular $T_a\oplus T_0\sim T_a$. So the similarity class of $T_a$ depends only on the class $g$ of $a$ in $\mathcal G$, and we write $T_g$ for $T_a$. By Lemma~\ref{lem:T} we have $T_g\oplus T_h\sim T_{g+h}$ for all $g,h\in\mathcal G$ and $T_g\not\sim T_h$ for $g\ne h$. Now the theorem follows from Lemma~\ref{lem:G}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:K}]
Let $T=T_0$ with $q_k=k$ for all $k$. Then $T\oplus T\sim T$ and $T_g\oplus T_{-g}\sim T$ for all $g\in\mathcal G$. So there is an idempotent operator $e_g\in\{T\}'$ such that the restriction of $T$ to the range of $e_g$ is similar to $T_g$. Two idempotent matrices over $\{T\}'$ are equivalent if and only if the restrictions of direct sums of copies of $T$ to their ranges are similar. Hence $[e_g]+[e_h]=[e_{g+h}]$ in $K_0(\{T\}')$. If $[e_g]=[e_h]$, then $T_g\oplus T^{(n)}\sim T_h\oplus T^{(n)}$ for some $n\ge1$. Since $T_g\oplus T\sim T_g$, this implies $T_g\sim T_h$ and $g=h$. So $g\mapsto[e_g]$ is an injective homomorphism from $\mathcal G$ to $K_0(\{T\}')$, and Lemma~\ref{lem:G} applies.
\end{proof}

\section{Banach categories}\label{sec:univ}

In this section we prove Theorem~\ref{thm:univ} and Corollary~\ref{cor:cyc}. First we assign to every object of a countable set a Hilbert space and a sequence of operators on it. Then we combine the coding of Section~\ref{sec:three} with a compact weight and get compact operators. We say that $A\in\cA(H)$ and $B\in\cA(H')$ are \emph{similar}, also for different Hilbert spaces $H$ and $H'$, if there is an invertible operator $W:H\to H'$ with $WA_k=B_kW$ for all $k$.

\subsection{Hilbert spaces of morphisms}
We write $\operatorname{Hom}(E,F)$ for the Banach space of all morphisms from $E$ to $F$ in a Banach category, and $1_E$ for the identity of $E$.

\begin{proposition}\label{prop:hom}
Let $\mathcal E$ be a countable set of nonzero objects of a Banach category, and let $\mathcal M$ be a countable set of morphisms between objects in $\mathcal E$. There are separable Hilbert spaces $H_E\ne0$ and sequences $A^E\in\cA(H_E)$, $E\in\mathcal E$, with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The space $H_E$ is the orthogonal sum of Hilbert spaces $H(G,E)$, $G\in\mathcal E$, where $H(G,E)$ is a linear subspace of $\operatorname{Hom}(G,E)$ and the inclusion is continuous. We have $1_E\in H(E,E)$.
\item If $f:E\to F$ belongs to $\mathcal M$, then the compositions $fa$ with $a\in H(G,E)$, $G\in\mathcal E$, define an operator $\hat f:H_E\to H_F$, and $\hat fA^E_k=A^F_k\hat f$ for all $k$.
\item If an operator $W:H_E\to H_F$ satisfies $WA^E_k=A^F_kW$ for all $k$, then there is a morphism $t\in H(E,F)$ with $W(a)=ta$ for all $a\in H(G,E)$ and all $G\in\mathcal E$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\mathcal M=\{f_1,f_2,\dots\}$ and $r_n=2^n(1+\|f_n\|)$. A \emph{path} from $G$ to $E$ is a finite sequence $w=(f_{n_1},\dots,f_{n_l})$ of elements of $\mathcal M$ for which the composition $\varphi(w)=f_{n_1}f_{n_2}\cdots f_{n_l}:G\to E$ is defined; if $G=E$, then we also admit the path with $l=0$ and $\varphi(w)=1_E$. Let $r(w)=r_{n_1}\cdots r_{n_l}$. For $l\ge1$ we have $\|\varphi(w)\|\le2^{-n_1-\dots-n_l}r(w)$, and hence
\[
\sum_w\|\varphi(w)\|^2r(w)^{-2}\le\|1_E\|^2+\sum_{l\ge1}\Bigl(\sum_{n\ge1}4^{-n}\Bigr)^l<\infty .
\]
Let $\ell^2(G,E)$ be the Hilbert space of all families $c=(c_w)$ of complex numbers, indexed by the paths from $G$ to $E$, with the norm $(\sum_w|c_w|^2r(w)^2)^{1/2}$. By the Cauchy--Schwarz inequality $\varphi(c)=\sum_wc_w\varphi(w)$ defines a bounded operator $\varphi:\ell^2(G,E)\to\operatorname{Hom}(G,E)$. Let $H(G,E)$ be the range of $\varphi$ with the norm of the quotient of $\ell^2(G,E)$ by the kernel of $\varphi$. This is a Hilbert space, the inclusion into $\operatorname{Hom}(G,E)$ is continuous, and the linear span of all $\varphi(w)$ is dense in $H(G,E)$. If we put $f_n:E\to F$ in front of the paths from $G$ to $E$, then we get different paths from $G$ to $F$, and the weights $r(w)$ are multiplied by $r_n$. Therefore $a\mapsto f_na$ is an operator from $H(G,E)$ to $H(G,F)$ with norm at most $r_n$. In the same way we see that $a\mapsto af_n$ is an operator from $H(G,E)$ to $H(G',E)$ with norm at most $r_n$ if $f_n:G'\to G$.

Let $H_E$ be the orthogonal sum of the spaces $H(G,E)$, $G\in\mathcal E$. It is not $0$, because $1_E\in H(E,E)$. Let $A^E$ be the sequence that consists of the projections of $H_E$ onto the summands $H(G,E)$, $G\in\mathcal E$, and of the following operators for all $n$: if $f_n:G'\to G$, then the operator maps $a\in H(G,E)$ to $r_n^{-1}af_n\in H(G',E)$, and it vanishes on the other summands. The order of these operators does not depend on $E$, and if there are only finitely many of them, we repeat them. Their norms are at most $1$. Now (a) and~(b) are clear, because composition is associative.

(c) Since $W$ commutes with the projections, it maps every $H(G,E)$ into $H(G,F)$. We have $W(af)=W(a)f$ for $a\in H(G,E)$ and all $f\in\mathcal M$ with target $G$. Let $t=W(1_E)\in H(E,F)$. By induction on the length we get $W(\varphi(w))=t\varphi(w)$ for all paths $w$ from $G$ to $E$. Both sides are continuous if we regard them as maps from $H(G,E)$ to $\operatorname{Hom}(G,F)$, and so $W(a)=ta$ for all $a\in H(G,E)$.
\end{proof}

\begin{remark}\label{rem:alg}
We apply the proposition to a category with one object $E$, whose morphisms are the elements of a separable Banach algebra $D\ne0$ with unit, and to a countable set $\mathcal M$ that generates a dense subalgebra of $D$. Let $H=H(E,E)\subseteq D$. The operators on $H$ that commute with the sequence $A^E$ are the multiplications $a\mapsto ta$ with elements $t$ of the algebra $D_0=\{t\in D:tH\subseteq H\}$; these multiplications are bounded on $H$ by the closed graph theorem. The algebra $D_0$ contains $1$ and $\mathcal M$ and is dense in $D$. Let $T=N_{A^E}$ be the operator of Section~\ref{sec:three} with $T^3=0$. By Lemma~\ref{lem:nil}(a) there is a homomorphism from $D_0$ to the commutant $\{T\}'$. In the proof of Lemma~\ref{lem:core} the operator $X$ is also defined if $R$ is not invertible, and Step~5 shows that $R\mapsto X$ is multiplicative. This gives a homomorphism from $\{T\}'$ to $D_0$ that is a left inverse of the first one. So every separable Banach algebra with unit has a dense subalgebra that is a retract of the commutant of an operator with cube zero.
\end{remark}

\subsection{Weights}
Let $\kappa$ and $\kappa'$ be injective positive operators on Hilbert spaces $H$ and $H'$. For an operator $v:H\to H'$ we say that $\kappa'v\kappa^{-1}$ is bounded if there is an operator $w:H\to H'$ with $\kappa'v=w\kappa$, and that $\kappa'^{-1}v\kappa$ is bounded if there is an operator $w:H\to H'$ with $v\kappa=\kappa'w$. In both cases $w$ is unique, and we denote it by $\kappa'v\kappa^{-1}$ and $\kappa'^{-1}v\kappa$. By taking adjoints we see that $\kappa'v\kappa^{-1}$ is bounded if and only if $\kappa^{-1}v^*\kappa'$ is bounded.

\begin{lemma}\label{lem:weight}
Let $(H_i)_{i\in I}$ be a countable family of separable Hilbert spaces, and let $\mathcal V$ be a countable set of operators $v:H_i\to H_j$, $i,j\in I$, that contains the adjoints of its elements. There are injective positive compact operators $\kappa_i$ on $H_i$ with $\|\kappa_i\|\le1$ such that $\kappa_jv\kappa_i^{-1}$ and $\kappa_j^{-1}v\kappa_i$ are bounded for all $v:H_i\to H_j$ in $\mathcal V$.
\end{lemma}

\begin{proof}
Let $\tilde H$ be the orthogonal sum of all $H_i$. We regard the elements of $\mathcal V$ as operators on $\tilde H$ that vanish on all other summands. Let $\rho^0$ be an injective positive compact operator on $\tilde H$ that is an orthogonal sum of operators on the spaces $H_i$. We choose numbers $a(v)>0$ with $\sum_{v\in\mathcal V}a(v)\|v\|^2<1$ and define
\[
\rho=\sum_{n\ge0}\ \sum_{v_1,\dots,v_n\in\mathcal V}a(v_1)\cdots a(v_n)\,v_1\cdots v_n\rho^0v_n^*\cdots v_1^* .
\]
The sum converges in norm. So $\rho$ is a compact operator, $\rho\ge\rho^0$, and $\rho=\bigoplus_i\rho_i$ for operators $\rho_i$ on $H_i$. By the definition of $\rho$ we have $v\rho v^*\le a(v)^{-1}\rho$, and hence $v\rho_iv^*\le a(v)^{-1}\rho_j$, for all $v:H_i\to H_j$ in $\mathcal V$. Let $\kappa_i=(\rho_i/c)^{1/2}$ with $c=\max(1,\|\rho\|)$. By Douglas' lemma \cite{Dou66} the operator $\kappa_j^{-1}v\kappa_i$ is bounded. We apply this to $v^*$ too and see that $\kappa_jv\kappa_i^{-1}$ is bounded.
\end{proof}

\subsection{The coding with a weight}
We use the notation of Section~\ref{sec:three}: the symbols $p_j,q_j,q_j'$ and their levels, the numbers $m_j=4^{j+3}$, the functions $\mu$ and $\nu$, the sequence $(k(j))$, the space $H^{\mathcal P}$ and its elements $\xi[z]$, the diagonal operators $D_\mu$ and $D_\nu$, and the operator $\Delta_A$ on $H^{\mathcal P}$ for a sequence $A\in\cA(H)$. Let $\kappa$ be an injective positive compact operator on $H$ with $\|\kappa\|\le1$, and let $\sigma=\kappa^{1/2}$. We denote by $\hat\kappa$ and $\hat\sigma$ the orthogonal sums of copies of $\kappa$ and of $\sigma$ on $H^{\mathcal P}$. They commute with $D_\mu$ and $D_\nu$, and the operators $D_\mu\hat\kappa$ and $D_\nu\hat\sigma$ are compact and injective. We define
\[
N_{A,\kappa}=\begin{pmatrix}0&D_\mu\hat\kappa&0\\0&0&(1+\Delta_A)D_\nu\hat\sigma\\0&0&0\end{pmatrix}\quad\text{on }H^{\mathcal P}\oplus H^{\mathcal P}\oplus H^{\mathcal P} .
\]
This is a compact operator with $N_{A,\kappa}^3=0$. If $B\in\cA(H')$ and $\kappa'$ are a sequence and a weight on another Hilbert space $H'$, then $N_{A,\kappa}\oplus N_{B,\kappa'}$ is unitarily equivalent to $N_{A\oplus B,\kappa\oplus\kappa'}$, where $A\oplus B$ consists of the operators $A_k\oplus B_k$.

\begin{lemma}\label{lem:code}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $W:H\to H'$ be an invertible operator with $WA_k=B_kW$ for all $k$, and suppose that $\kappa'W\kappa^{-1}$, $\kappa'^{-1}W\kappa$, $\kappa W^{-1}\kappa'^{-1}$ and $\kappa^{-1}W^{-1}\kappa'$ are bounded. Then $N_{A,\kappa}\sim N_{B,\kappa'}$.
\item If $N_{A,\kappa}\sim N_{B,\kappa'}$, then $A$ and $B$ are similar.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of \textup{(i)}]
Let $\sigma'=\kappa'^{1/2}$ and $S=\kappa'^{-1}W\kappa$. Then $\|W\kappa\xi\|\le\|W\|\|\kappa\xi\|$ for $\xi\in H$ and $\|(W\kappa)^*\eta\|=\|S^*\kappa'\eta\|\le\|S\|\|\kappa'\eta\|$ for $\eta\in H'$. So the Heinz inequality \cite{Hei51} gives $|\ip{W\kappa\xi}{\eta}|\le(\|W\|\|S\|)^{1/2}\|\sigma\xi\|\|\sigma'\eta\|$, and hence $\sigma'^{-1}W\sigma$ is bounded. In the same way we see that $\sigma^{-1}W^{-1}\sigma'$ is bounded. Therefore the orthogonal sums of copies of $\kappa'W\kappa^{-1}$, of $W$ and of $\sigma'^{-1}W\sigma$ are invertible operators $R_1$, $R_2$ and $R_3$ from $H^{\mathcal P}$ to $H'^{\mathcal P}$. We have $R_1D_\mu\hat\kappa=D_\mu\hat\kappa'R_2$, $R_2D_\nu\hat\sigma=D_\nu\hat\sigma'R_3$ and $R_2\Delta_A=\Delta_BR_2$, and hence $R_1\oplus R_2\oplus R_3$ intertwines $N_{A,\kappa}$ and $N_{B,\kappa'}$.
\end{proof}

\begin{proof}[Proof of \textup{(ii)}]
Let $R$ be an invertible operator with $RN_{A,\kappa}=N_{B,\kappa'}R$. As in the proof of Lemma~\ref{lem:nil}(b) we see that the diagonal entries $R_1,R_2,R_3$ of $R$ are invertible and that $R_1D_\mu\hat\kappa=D_\mu\hat\kappa'R_2$ and $R_2(1+\Delta_A)D_\nu\hat\sigma=(1+\Delta_B)D_\nu\hat\sigma'R_3$. Let $C\ge1$ be a bound for the norms of $R_1$, $R_2$, $R_3$ and their inverses. Let $Y=R_2$ and $\tilde Y=(1-\Delta_B)Y(1+\Delta_A)$. Since $(1-\Delta_B)(1+\Delta_B)=1$, we have $\tilde YD_\nu\hat\sigma=D_\nu\hat\sigma'R_3$. For the entries this means that
\begin{equation}\label{eq:VV}
\kappa'Y_{yz}=2^{\mu(y)-\mu(z)}(R_1)_{yz}\,\kappa,\qquad\tilde Y_{yz}\,\sigma=2^{\nu(z)-\nu(y)}\sigma'(R_3)_{yz}\qquad(y,z\in\mathcal P).
\end{equation}
The operator $Y^{-1}$ satisfies the corresponding equations with $A,\kappa$ and $B,\kappa'$ exchanged. As in Section~\ref{sec:three} we write $O(s)$ for operators of norm at most $C's$, where $C'$ depends only on $C$. The proof follows the proof of Lemma~\ref{lem:core}, but now the estimates for $Y$ hold only after multiplication by $\kappa'$ from the left, and those for $\tilde Y$ only after multiplication by $\sigma$ from the right.

\emph{Step 1.} By the first equation in~\eqref{eq:VV}, $\kappa'Y_{yz}=O(2^{-2j})$ if $y$ has the level $j$ and $z$ has the level $j+1$, and also for $(y,z)=(q_j,p_j),(q_j',p_j),(q_j',q_j)$.

\emph{Step 2.} Let $y\in\{q_j,q_j'\}$ and $z\in\{q_{j-1},q_{j-1}'\}$ with $j\ge2$, or $(y,z)=(q_j,q_j')$. Then $\nu(z)-\nu(y)\le-2j$. Since $\Delta_A$ vanishes on $H_z$, we have $Y_{yz}=\tilde Y_{yz}+(\Delta_BY)_{yz}$, and the entries of $\Delta_B$ in the row $y$ are $O(2^{-j})$. Hence $Y_{yz}\sigma=O(2^{-j})$. The range of $\Delta_B$ is orthogonal to all $H'_{p_i}$. Therefore $Y_{p_{j+1}p_j}=\tilde Y_{p_{j+1}p_j}-(Y\Delta_A)_{p_{j+1}p_j}$, and we also get $Y_{p_{j+1}p_j}\sigma=O(2^{-j})$.

\emph{Step 3.} Let $y\in\{q_j,q_j'\}$ and $z\in\{p_j,p_{j+1}\}$. Then $\nu(z)-\nu(y)\le-2j$, so $\tilde Y_{yz}\sigma=O(2^{-2j})$, and $\kappa'Y_{yz}=O(2^{-2j})$ by Step~1. The entry $(\Delta_BY\Delta_A)_{yz}$ is $O(2^{-2j})$. Since $\tilde Y=Y+Y\Delta_A-\Delta_BY-\Delta_BY\Delta_A$, it follows that
\begin{equation}\label{eq:ksig}
\kappa'\bigl((Y\Delta_A)_{yz}-(\Delta_BY)_{yz}\bigr)\sigma=O(2^{-2j}).
\end{equation}
We write $S_1\approx S_2$ if $\kappa'(S_1-S_2)\sigma=O(2^{-2j})$. By the definition of $\Delta_A$ and $\Delta_B$ and by the first two steps we have
\begin{align*}
(Y\Delta_A)_{q_jp_j}&\approx2^{-j}Y_{q_jq_j}A_{k(j)},&(\Delta_BY)_{q_jp_j}&\approx2^{-j}B_{k(j)}Y_{p_jp_j},\\
(Y\Delta_A)_{q_jp_{j+1}}&\approx2^{-j}Y_{q_jq_j},&(\Delta_BY)_{q_jp_{j+1}}&=2^{-j}\bigl(B_{k(j)}Y_{p_jp_{j+1}}+Y_{p_{j+1}p_{j+1}}\bigr),\\
(Y\Delta_A)_{q_j'p_j}&\approx2^{-j}Y_{q_j'q_j'},&(\Delta_BY)_{q_j'p_j}&\approx2^{-j}Y_{p_jp_j},\\
(Y\Delta_A)_{q_j'p_{j+1}}&\approx2^{-j}Y_{q_j'q_j'},&(\Delta_BY)_{q_j'p_{j+1}}&\approx2^{-j}Y_{p_{j+1}p_{j+1}}.
\end{align*}
Indeed, the omitted terms in $Y\Delta_A$ contain an entry $Y_{yz'}$, where $z'$ has the level $j+1$, or $(y,z')=(q_j',q_j)$, and for these we use Step~1; or $z'\in\{q_{j-1},q_{j-1}'\}$, or $(y,z')=(q_j,q_j')$, and for these we use Step~2. In the first case there may be an operator $A_{k(j)}$ or $A_{k(j+1)}$ between $Y_{yz'}$ and $\sigma$, but not in the second case. The omitted terms in $\Delta_BY$ are $2^{-j}Y_{p_{j+1}p_j}$ for $z=p_j$, where we use Step~2, and $2^{-j}Y_{p_jp_{j+1}}$ for $(y,z)=(q_j',p_{j+1})$, where we use Step~1. With~\eqref{eq:ksig} we get
\begin{gather*}
\kappa'(Y_{q_j'q_j'}-Y_{p_jp_j})\sigma=O(2^{-j}),\qquad\kappa'(Y_{q_j'q_j'}-Y_{p_{j+1}p_{j+1}})\sigma=O(2^{-j}),\\
\kappa'(Y_{q_jq_j}A_{k(j)}-B_{k(j)}Y_{p_jp_j})\sigma=O(2^{-j}),\\
\kappa'(Y_{q_jq_j}-Y_{p_{j+1}p_{j+1}}-B_{k(j)}Y_{p_jp_{j+1}})\sigma=O(2^{-j}).
\end{gather*}

\emph{Step 4.} By the first line the sequence $\kappa'Y_{p_jp_j}\sigma$ converges in norm. Since $\kappa'$ and $\sigma$ have dense range and since $\|Y_{p_jp_j}\|\le C$, the operators $Y_{p_jp_j}$ converge in the weak operator topology to an operator $W:H\to H'$. We fix $k$, and we let $j$ run through the infinitely many numbers with $k(j)=k$. By Step~1 we have $\kappa'Y_{p_jp_{j+1}}\to0$ in norm. Hence $Y_{p_jp_{j+1}}\to0$ and $B_kY_{p_jp_{j+1}}\to0$ in the weak operator topology, and the last line gives $Y_{q_jq_j}\to W$ in the weak operator topology for these $j$. Now the second line gives $WA_k=B_kW$.

\emph{Step 5.} The convergence $Y_{p_jp_j}\to W$ holds in the strong operator topology. Indeed, $\tilde Y_{p_jp_j}-Y_{p_jp_j}=(Y\Delta_A)_{p_jp_j}=O(2^{-j})$. So by~\eqref{eq:VV} the vectors $Y_{p_jp_j}\sigma\xi$ and $\sigma'(R_3)_{p_jp_j}\xi$ differ by $O(2^{-j})\|\xi\|$ for $\xi\in H$. Since $\sigma'$ is compact, the vectors $Y_{p_jp_j}\sigma\xi$, $j\ge1$, form a relatively compact set, and hence they converge to $W\sigma\xi$ in norm. Since $\sigma$ has dense range, the claim follows. In the same way the operators $(Y^{-1})_{p_jp_j}$ converge strongly to an operator $W':H'\to H$.

\emph{Step 6.} We show that $WW'=1$; the equation $W'W=1$ follows by exchanging the two operators. Let $\eta\in H'$, and for given $j$ let $\xi_z=(Y^{-1})_{zp_j}\sigma'\eta$ for $z\in\mathcal P$. Then $\sigma'\eta=\sum_zY_{p_jz}\xi_z$ and $\|\xi_z\|\le C\|\eta\|$. It suffices to show that
\begin{equation}\label{eq:off}
\sum_{z\ne p_j}\|\kappa'Y_{p_jz}\xi_z\|\to0\qquad(j\to\infty),
\end{equation}
because then $\kappa'(1-Y_{p_jp_j}(Y^{-1})_{p_jp_j})\sigma'\eta\to0$, and Step~5 gives $\kappa'(1-WW')\sigma'\eta=0$.

If $z$ has a level $i>j$, then $\|\kappa'Y_{p_jz}\|\le C2^{m_j-m_i+4i}$ by~\eqref{eq:VV}, and the sum of these numbers tends to $0$. If $z$ is one of the symbols $q_j$, $q_j'$, $q_{j-1}$, $q_{j-1}'$, then $\nu(p_j)-\nu(z)\le-2(j-1)$. So the second equation in~\eqref{eq:VV} for $Y^{-1}$ and the estimate $O(2^{-j})$ for the entries in the rows $z$ of $\Delta_A$ and in the column $p_j$ of $\Delta_B$ show that $\xi_z\to0$.

There remain the symbols $z=p_i$ with $i\le j-1$ and $z\in\{q_i,q_i'\}$ with $i\le j-2$. For all of them $\mu(p_j)-\mu(z)\le m_j$ and $\nu(p_j)-\nu(z)\ge\frac34m_j-4j$, because $\nu(z)\le m_{j-1}+4j$. Let $Q$ be the spectral projection of $\kappa$ for the interval $[2^{-5m_j/4},1]$. Then $\|\kappa(1-Q)\|\le2^{-5m_j/4}$ and $Q=\sigma Q'$ with $\|Q'\|\le2^{5m_j/8}$. By~\eqref{eq:VV} we get $\kappa'Y_{p_jz}(1-Q)=O(2^{-m_j/4})$ and $\tilde Y_{p_jz}Q=O(2^{-m_j/8+4j})$. Let $z\in\{q_i,q_i'\}$ with $i\le j-2$. Then $\tilde Y_{p_jz}=Y_{p_jz}$, and so
\[
\kappa'Y_{p_jz}=O(2^{-m_j/8+4j}).
\]
Let $z=p_i$ with $i\le j-1$. Then $Y_{p_jz}=\tilde Y_{p_jz}-(Y\Delta_A)_{p_jz}$, and the column $p_i$ of $\Delta_A$ has nonzero entries only in the rows $q_i$, $q_i'$, $q_{i-1}$ and $q_{i-1}'$. For $i\le j-2$ the operator $\kappa'(Y\Delta_A)_{p_jz}$ is $O(2^{-m_j/8+4j})$ by the last estimate, and for $i=j-1$ the operator $(Y\Delta_A)_{p_jz}$ is $O(2^{-j})$. So $\kappa'Y_{p_jz}$ is $O(2^{-m_j/8+4j})$ for $i\le j-2$ and $O(2^{-j})$ for $i=j-1$. Since there are at most $3j$ symbols $z$ of this kind, \eqref{eq:off} follows.
\end{proof}

\subsection{Proofs of the theorem and of the corollary}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:univ}}]
Let $\mathcal M$ be a countable set of morphisms between objects in $\mathcal E$ with the following property: if $E_1,\dots,E_r,F_1,\dots,F_s\in\mathcal E$ and $E_1\oplus\dots\oplus E_r\cong F_1\oplus\dots\oplus F_s$, then there are matrices $(f_{ij})$ and $(g_{ji})$ that are inverse to each other and have entries $f_{ij}:E_j\to F_i$ and $g_{ji}:F_i\to E_j$ in $\mathcal M$. Let $H_E$, $A^E$ and $\hat f$ be as in Proposition~\ref{prop:hom}. We apply Lemma~\ref{lem:weight} to the spaces $H_E$ and to the operators $\hat f$ and $\hat f^*$ with $f\in\mathcal M$, and we get weights $\kappa_E$ on $H_E$. Let $X_E=N_{A^E,\kappa_E}$. We identify the space of this operator with $\ell^2$.

Let $E_1,\dots,E_r,F_1,\dots,F_s\in\mathcal E$. The operator $X_{E_1}\oplus\dots\oplus X_{E_r}$ is unitarily equivalent to $N_{A,\kappa}$ for $A=A^{E_1}\oplus\dots\oplus A^{E_r}$ and $\kappa=\kappa_{E_1}\oplus\dots\oplus\kappa_{E_r}$, and $X_{F_1}\oplus\dots\oplus X_{F_s}$ is unitarily equivalent to $N_{B,\kappa'}$ for the corresponding $B$ and $\kappa'$.

Suppose that $E_1\oplus\dots\oplus E_r\cong F_1\oplus\dots\oplus F_s$, and let $(f_{ij})$ and $(g_{ji})$ be matrices as above. Let $W$ be the operator with the operator matrix $(\hat f_{ij})$. It satisfies $WA_k=B_kW$ for all $k$, and it is invertible, and its inverse has the operator matrix $(\hat g_{ji})$, because $\hat g\hat f$ is the composition with $gf$ for $f,g\in\mathcal M$. By the choice of the weights the four operators in Lemma~\ref{lem:code}(i) are bounded. Hence $N_{A,\kappa}\sim N_{B,\kappa'}$.

Conversely, suppose that $N_{A,\kappa}\sim N_{B,\kappa'}$. By Lemma~\ref{lem:code}(ii) there is an invertible operator $W$ with $WA_k=B_kW$ for all $k$. By Proposition~\ref{prop:hom}(c) the entries $W_{ij}:H_{E_j}\to H_{F_i}$ of its operator matrix are the compositions with morphisms $t_{ij}:E_j\to F_i$, and the entries of the operator matrix of $W^{-1}$ are the compositions with morphisms $t_{ji}':F_i\to E_j$. We apply the equations $W^{-1}W=1$ and $WW^{-1}=1$ to the elements $1_{E_j}$ and $1_{F_i}$ and see that the matrices $(t_{ij})$ and $(t_{ji}')$ are inverse to each other. So $E_1\oplus\dots\oplus E_r\cong F_1\oplus\dots\oplus F_s$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cyc}]
(a) By a theorem of Hewitt and Zuckerman \cite{HZ56}, see also \cite{CP61}, a separative commutative semigroup can be embedded in a semilattice of abelian groups. So there are a semilattice $\Lambda$, abelian groups $G_\lambda$, $\lambda\in\Lambda$, and homomorphisms $\varphi_{\mu\lambda}:G_\mu\to G_\lambda$ for $\mu\ge\lambda$ with $\varphi_{\mu\mu}=1$ and $\varphi_{\mu\lambda}\varphi_{\nu\mu}=\varphi_{\nu\lambda}$ such that $\mathcal S$ is isomorphic to a subsemigroup of the disjoint union $\mathcal C$ of these groups, in which $x+y=\varphi_{\mu\lambda}(x)+\varphi_{\nu\lambda}(y)$ with $\lambda=\mu\wedge\nu$ for $x\in G_\mu$ and $y\in G_\nu$. Since $\mathcal S$ is countable, we may assume that $\Lambda$ and all $G_\lambda$ are countable; otherwise we replace $\mathcal C$ by the subsemigroup that is generated by the elements of $\mathcal S$ and their inverses in the groups $G_\lambda$. We add to $G_\lambda$ an element $\infty$ with $x+\infty=\infty+\infty=\infty$. For $x\in G_\mu$ let $h_\lambda(x)=\varphi_{\mu\lambda}(x)$ if $\mu\ge\lambda$ and $h_\lambda(x)=\infty$ otherwise. This is a homomorphism $h_\lambda:\mathcal C\to G_\lambda\cup\{\infty\}$, because $\mu\wedge\nu\ge\lambda$ if and only if $\mu\ge\lambda$ and $\nu\ge\lambda$. If $x\in G_\mu$ and $y\in G_\nu$ are different, then $h_\lambda(x)\ne h_\lambda(y)$ for some $\lambda$: we take $\lambda=\mu$ if $\mu=\nu$ or if $\nu\not\ge\mu$, and $\lambda=\nu$ if $\mu\not\ge\nu$.

For every $\lambda\in\Lambda$ there is a separable, unital, simple and purely infinite $C^*$-algebra $D_\lambda$ with $K_0(D_\lambda)\cong G_\lambda$; see \cite{Ror02}. By a theorem of Cuntz \cite{Cun81} every element of $K_0(D_\lambda)$ is the class of a nonzero projection in a matrix algebra over $D_\lambda$, and nonzero projections with the same class are equivalent. We consider the Banach category of Hilbert modules over $D_\lambda$ with the bounded adjointable operators; see \cite{Lan95}. For $x\in G_\lambda$ let $E_{\lambda,x}$ be the module $p(D_\lambda^n)$ for a nonzero projection $p\in M_n(D_\lambda)$ with the class $x$, and let $E_{\lambda,\infty}$ be the standard module $D_\lambda^\infty$, the direct sum of a sequence of copies of $D_\lambda$. We have $E_{\lambda,x}\oplus E_{\lambda,\infty}\cong E_{\lambda,\infty}$ by Kasparov's stabilization theorem \cite{Lan95}, and $E_{\lambda,x}\not\cong E_{\lambda,\infty}$, because the identity of $E_{\lambda,x}$ is a compact operator in the sense of Hilbert modules and the identity of $E_{\lambda,\infty}$ is not. Therefore $E_{\lambda,x}\oplus E_{\lambda,y}\cong E_{\lambda,x+y}$ for all $x,y\in G_\lambda\cup\{\infty\}$, and $E_{\lambda,x}\cong E_{\lambda,y}$ only if $x=y$.

The families $(E_\lambda)_{\lambda\in\Lambda}$ of Hilbert modules over the algebras $D_\lambda$ form a Banach category, if the morphisms are the bounded families of adjointable operators with the supremum of the norms. Isomorphisms between Hilbert modules can be chosen unitary. So the objects $E_x=(E_{\lambda,h_\lambda(x)})_{\lambda\in\Lambda}$, $x\in\mathcal S$, satisfy $E_x\oplus E_y\cong E_{x+y}$, and $E_x\cong E_y$ only if $x=y$. Now (a) follows from Theorem~\ref{thm:univ}.

(b) The complex vector bundles on the sphere $S^5$ with the continuous bundle maps form a Banach category, if we choose Hermitian metrics and use the supremum of the norms of the maps between the fibers. The isomorphism classes of bundles of rank $r$ correspond to the elements of the homotopy group $\pi_4(U(r))$; see \cite{Hus94}. This group has two elements for $r=2$, because $U(2)$ is homeomorphic to $S^1\times S^3$, and it is trivial for $r=4$ by Bott periodicity. Let $E$ be a nontrivial and $F$ a trivial bundle of rank two. Then the bundles $E\oplus E$, $E\oplus F$ and $F\oplus F$ are isomorphic, but $E$ and $F$ are not isomorphic. We apply Theorem~\ref{thm:univ} to the set $\{E,F\}$, and we take $T=X_E$ and $T'=X_F$.

(c) For $n=1$ this is Theorem~\ref{thm:X}. Let $n\ge2$. By a theorem of R\o rdam \cite{Ror97} there is a $C^*$-algebra $D$ such that the algebra $M_m(D)$ of $m\times m$ matrices over $D$ is stable for $m=n$, but not for $1\le m<n$. Let $D^m$ be the direct sum of $m$ copies of the Hilbert $D$-module $D$, and let $D^\infty$ be the standard module as in~(a). The algebra $M_m(D)$ is the algebra of the compact operators on $D^m$ in the sense of Hilbert modules. If it is stable, then its multiplier algebra, which is the algebra of all adjointable operators on $D^m$, contains isometries $s_1,s_2,\dots$ such that $\sum_is_is_i^*=1$ in the strict topology, and $\xi\mapsto(s_i^*\xi)_i$ is an isomorphism from $D^m$ onto the direct sum of a sequence of copies of $D^m$, which is isomorphic to $D^\infty$. Conversely, if $D^m\cong D^\infty$, then $M_m(D)$ is stable. For $m>n$ we have $D^m\cong D^{m-n}\oplus D^\infty\cong D^\infty$. So $D^m\cong D^\infty$ if and only if $m\ge n$. Suppose that $D^m\cong D^{m'}$ with $m<m'$ and $m<n$. We add copies of $D$ and get $D^m\cong D^{m+j(m'-m)}$ for all $j\ge1$, and hence $D^m\cong D^\infty$, a contradiction. This shows that for $m\ne m'$ we have $D^m\cong D^{m'}$ if and only if $m,m'\ge n$.

Let $X_0$ be the operator of Theorem~\ref{thm:X} for the number $q$. We consider the product of the category of Hilbert $D$-modules and of the category of operators on Hilbert spaces, whose objects are the pairs of an object of the first and of an object of the second category; for the pairs of morphisms we use the maximum of the two norms. Let $E=(D,X_0)$. For $m\ne m'$ the direct sums of $m$ and of $m'$ copies of $E$ are isomorphic if and only if $D^m\cong D^{m'}$ and $X_0^{(m)}\sim X_0^{(m')}$, that is, if and only if $m,m'\ge n$ and $m-m'$ is divisible by $q$. So we can take the operator $X=X_E$ that we get from Theorem~\ref{thm:univ} for the set $\{E\}$.
\end{proof}

\section{Quivers, subspaces and idempotents}\label{sec:quiver}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:quiver}(a)}]
We consider representations with spaces $H_v\in\{\C^0,\C^1,\dots,\ell^2\}$. For every choice of the dimensions they form a finite product of spaces $\cB(H_v,H_w)$. Therefore they form a standard Borel space, and isomorphism is an analytic equivalence relation. If $\mathcal Q$ has exactly one arrow and no loop, then it has two vertices, and by Lemma~\ref{lem:arrow} and the argument in the proof of Theorem~\ref{thm:borel}(b) isomorphism is Borel bireducible with $\EK$.

In all other cases we find a set of representations on which isomorphism is a complete analytic equivalence relation. We put $H_v=0$ for all vertices and $T_a=0$ for all arrows that are not mentioned.

If there is a loop $a$ at a vertex $v$, let $H_v=\ell^2$, and let $T_a$ be an arbitrary operator on $\ell^2$. Then isomorphism is similarity of the operators $T_a$. Now suppose that there are no loops. Since $\mathcal Q$ is connected and has at least two arrows, there are two different arrows $a$ and $b$ that have a common vertex.

If $a$ and $b$ connect the same two vertices, in the same or in opposite directions, we take $\ell^2$ for both vertices, $T_a=1$ and an arbitrary operator $T_b$ on $\ell^2$. Then isomorphism is similarity of the operators $T_b$.

If $a$ goes from $u$ to $v$ and $b$ from $v$ to $w$, with different vertices $u,v,w$, we take the space $\cH^{\mathcal P}$ of Section~\ref{sec:three} for $H=\cH$ at the three vertices, $T_a=G_{A(x)}$ and $T_b=D_\mu$, where $A(x)$ is as in Proposition~\ref{prop:sys}. If $R_u,R_v,R_w$ is an isomorphism of the representations for $x$ and $y$, then the operators $R_w,R_v,R_u$ satisfy the conditions in Lemma~\ref{lem:core} for $R_1,R_2,R_3$. So $A(x)$ and $A(y)$ are similar, and hence $x\mathrel Ey$. The converse follows with the orthogonal sums of copies of an operator $X$ as in Proposition~\ref{prop:sys}(a).

If $a$ goes from $v$ to $u$ and $b$ from $v$ to $w$, we take $\cH^{\mathcal P}$ at the three vertices, $T_a=G_{A(x)}$ and $T_b=D_\mu G_{A(x)}$. Let $R_u,R_v,R_w$ be an isomorphism of the representations for $x$ and $y$. Then $R_uG_{A(x)}=G_{A(y)}R_v$ and $R_wD_\mu G_{A(x)}=D_\mu G_{A(y)}R_v=D_\mu R_uG_{A(x)}$. The range of $G_{A(x)}$ is dense, and hence $R_wD_\mu=D_\mu R_u$. So the operators $R_w,R_u,R_v$ satisfy the conditions in Lemma~\ref{lem:core} for $R_1,R_2,R_3$, and we conclude as before.

If $a$ goes from $u$ to $v$ and $b$ from $w$ to $v$, we take the adjoints of the operators in the last case. If the operators $R_z$ form an isomorphism of two representations, then the operators $(R_z^*)^{-1}$ form an isomorphism of the adjoint representations, because $R_2T=T'R_1$ is equivalent to $(R_1^*)^{-1}T^*=T'^*(R_2^*)^{-1}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sub}]
(a) Let $K=\cH^{\mathcal P}$ and $D=D_\mu$ be as in Section~\ref{sec:three} for $H=\cH$, and let
\[
L_1=K\oplus K\oplus0,\qquad L_2=\{(\xi,0,D\xi):\xi\in K\},\qquad L_3(x)=\{(0,\xi,DG_{A(x)}\xi):\xi\in K\}
\]
in $K\oplus K\oplus K$. These are closed subspaces, and they depend on $x$ in a Borel way. Suppose that $R$ is invertible with $RL_1=L_1$, $RL_2=L_2$ and $RL_3(x)=L_3(y)$. Then $R$ induces an invertible operator $R_1$ on the quotient by $L_1$, which we identify with $K$, and there are invertible operators $R_2$ and $R_3$ on $K$ with $R(\xi,0,D\xi)=(R_2\xi,0,DR_2\xi)$ and $R(0,\xi,DG_{A(x)}\xi)=(0,R_3\xi,DG_{A(y)}R_3\xi)$. The third components give $R_1D=DR_2$ and $R_1DG_{A(x)}=DG_{A(y)}R_3$. Hence $DR_2G_{A(x)}=DG_{A(y)}R_3$, and since $D$ is injective, $R_2G_{A(x)}=G_{A(y)}R_3$. By Lemma~\ref{lem:core}, $A(x)$ and $A(y)$ are similar, and hence $x\mathrel Ey$. The converse follows as in the last proof.

(b) For an operator $T$ on $\ell^2$ let
\[
\Pi=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad\Pi_T=\begin{pmatrix}T&T\\1-T&1-T\end{pmatrix}\quad\text{on }\ell^2\oplus\ell^2 .
\]
Then $\Pi_T^2=\Pi_T$; compare \cite{GP72}, where one operator is coded by four subspaces of a finite-dimensional space. An invertible operator that commutes with $\Pi$ has the form $R_1\oplus R_2$. If it satisfies $(R_1\oplus R_2)\Pi_T=\Pi_{T'}(R_1\oplus R_2)$, then $R_1T=T'R_1=T'R_2$ and $R_2(1-T)=(1-T')R_1=(1-T')R_2$. Therefore $T'(R_1-R_2)=0$ and $(1-T')(R_1-R_2)=0$, hence $R_1=R_2$ and $R_1T=T'R_1$. Conversely, if $RT=T'R$, then $R\oplus R$ commutes with $\Pi$ and intertwines $\Pi_T$ and $\Pi_{T'}$. So similarity of operators has a Borel reduction to simultaneous similarity of pairs of idempotent operators.
\end{proof}

\section{Representations of groups}\label{sec:groups}

In this section we prove Theorem~\ref{thm:groups}. Let $G$ be a second countable locally compact group, and let $G_0$ be a countable dense subgroup of $G$. A representation $\pi$ is determined by its restriction to $G_0$. The families $(\pi(g))_{g\in G_0}$ that come from representations on $\ell^2$ form a Borel subset of the countable power of $\cB(\ell^2)$: the conditions are that $\pi$ is a homomorphism on $G_0$ with $\pi(1)=1$, that $\sup\{\|\pi(g)\|:g\in G_0\cap\cU\}<\infty$ for some neighborhood $\cU$ of $1$ in a countable basis, and that for every $\xi$ in a countable dense set and every rational $\delta>0$ there is such a neighborhood $\cU$ with $\|\pi(g)\xi-\xi\|\le\delta$ for all $g\in G_0\cap\cU$. In this sense the representations form a standard Borel space, the uniformly bounded representations form a Borel subset, because $\sup\{\|\pi(g)\|:g\in G_0\}$ is a Borel function of $\pi$, and equivalence is analytic.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:groups}(a)}]
Let $E$ be an analytic equivalence relation on $2^\N$, and let $N_x$, $x\in2^\N$, be the operators of Theorem~\ref{thm:nil}. Let $s=\varphi(g_0)\ne0$ for some $g_0\in G$. Choose $c>0$ with $c|s|\le\frac12$, and let $\pi_x(g)=\exp(c\varphi(g)N_x)$. If $N_x$ and $N_y$ are similar, then $\pi_x$ and $\pi_y$ are equivalent. Conversely, if $R\pi_x(g_0)=\pi_y(g_0)R$, then $R$ intertwines $csN_x$ and $csN_y$, because these operators are the sums of the logarithm series in $\pi_x(g_0)-1$ and $\pi_y(g_0)-1$, whose norms are at most $e^{1/2}-1<1$. For every $g\in G$ the operator $\pi_x(g)$ depends continuously on $x$. So $x\mapsto\pi_x$ is a Borel reduction of $E$ to equivalence of representations of $G$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:groups}(c)}]
Let $\pi$ be a uniformly bounded representation, and let $C=\sup\{\|\pi(g)\|:g\in G_0\}$. This is a Borel function of $\pi$. By the proof of the theorem of Day \cite{Day50} and Dixmier \cite{Dix50}, which uses an invariant mean, the set of all positive operators $A$ with $C^{-2}\le A\le C^2$ and $\pi(g)^*A\pi(g)=A$ for all $g\in G$ is not empty. It is weakly compact, and therefore $A$ can be chosen as a Borel function of $\pi$ by the selection theorem for Borel sets with compact sections \cite{Kec95}. Then $A^{1/2}\pi A^{-1/2}$ is a unitary representation that is equivalent to $\pi$. Equivalent unitary representations are unitarily equivalent. So $\pi\mapsto A^{1/2}\pi A^{-1/2}$ is a Borel reduction of equivalence of uniformly bounded representations to unitary equivalence of unitary representations, which is a Borel relation by \cite{HT12}.
\end{proof}

\begin{remark}\label{rem:typeI}
The conclusion of Theorem~\ref{thm:groups}(a) is also true if $G$ is not of type~I. In this case, by \cite[Theorem~G]{TomC}, there are a separable infinite-dimensional Hilbert space $L$ and for every operator $T$ on $\ell^2$ a representation $\pi_T$ of $G$ on $L\otimes\ell^2$ such that $S\pi_T(g)=\pi_{T'}(g)S$ for all $g\in G$ if and only if $S=1\otimes S_0$ with $S_0T=T'S_0$. So $\pi_T$ and $\pi_{T'}$ are equivalent if and only if $T$ and $T'$ are similar. For every $g\in G$ the operator $\pi_T(g)$ is the sum of an operator that does not depend on $T$ and of an operator that is, by \cite[Lemma~10.6]{TomC}, a norm limit of norm continuous functions of $T$, uniformly on bounded sets. Hence $x\mapsto\pi_{N_x}$ is a Borel reduction of $E$.
\end{remark}

\subsection{Free groups}
The letters $F$, $W$, $D$ and $Z$ have a new meaning in the rest of this section. Let $F$ be the free group with the generators $t_n$, $n\in\Z$, let $e$ be its unit element, and let $W$ be the set of all reduced words in $F$ that do not end with $t_0$ or $t_0^{-1}$; it contains the empty word $e$. Every element of $F$ can be written in a unique way as $wt_0^k$ with $w\in W$ and $k\in\Z$. Let $L=\ell^2(W)$ with the standard basis $(\delta_w)_{w\in W}$. For $\zeta\in\C$ with $|\zeta|=1$ and $x=wt_0^k\in F$ let $v_\zeta(x)=\zeta^k\delta_w$. There is a unitary representation $\pi_\zeta$ of $F$ on $L$ with $\pi_\zeta(g)v_\zeta(x)=v_\zeta(gx)$ for all $g,x\in F$; it is the representation that is induced by the character $t_0^k\mapsto\zeta^k$ of the subgroup $\langle t_0\rangle$ generated by $t_0$.

\begin{lemma}\label{lem:eig}
Let $H$ be a Hilbert space. If $n\ne0$, then the operator $\pi_\zeta(t_n)\otimes1$ on $L\otimes H$ has no eigenvectors. The eigenvectors of $\pi_\zeta(t_0)\otimes1$ are the vectors $\delta_e\otimes\xi$ with $\xi\in H$, $\xi\ne0$, and their eigenvalue is $\zeta$.
\end{lemma}

\begin{proof}
The operator $\pi_\zeta(t_n)$ permutes the lines $\C\delta_w$, $w\in W$, in the same way as $t_n$ permutes the cosets $w\langle t_0\rangle$. Suppose that $t_n^m$ with $m\ge1$ fixes $w\langle t_0\rangle$. Then $w^{-1}t_n^mw=t_0^k$ for some $k$. By counting the generators we see that $n=0$ and $k=m$, and then $w$ commutes with $t_0^m$ and belongs to $\langle t_0\rangle$. So $w=e$. Therefore all orbits are infinite, except for the orbit of the coset $\langle t_0\rangle$ for $n=0$. For an eigenvector the norms of the components in $\C\delta_w\otimes H$ are constant on the orbits, so they vanish on the infinite orbits.
\end{proof}

We fix two different numbers $\zeta_1,\zeta_2\in\C$ with $|\zeta_1|=|\zeta_2|=1$, and we write $\pi_1,\pi_2$ and $v_1,v_2$ for $\pi_{\zeta_1},\pi_{\zeta_2}$ and $v_{\zeta_1},v_{\zeta_2}$. Let $L_0$ be the linear span of the vectors $\delta_w$, $w\in W$. For a set $B\subseteq\Z\setminus\{0\}$ let $P_B:L_0\to L_0$ be the linear map with $P_B\delta_w=v_1(w')$ if $w=w't_n$ or $w=w't_n^{-1}$ is a reduced word with $n\in B$, and with $P_B\delta_w=0$ for all other $w\in W$. The idea to use operators that remove the last letter of a word is due to Pytlik and Szwarc \cite{PS86}.

\begin{lemma}\label{lem:coc}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $g\in F$ the map $\pi_1(g)P_B-P_B\pi_2(g)$ on $L_0$ extends to an operator $D_B(g)$ on $L$ with $\|D_B(g)\|\le2$, and $D_B(gh)=\pi_1(g)D_B(h)+D_B(g)\pi_2(h)$ for all $g,h\in F$.
\item Let $B_1$ and $B_2$ be disjoint infinite subsets of $\Z\setminus\{0\}$. If $c_1,c_2\in\C$ and an operator $X$ on $L$ satisfy $c_1D_{B_1}(g)+c_2D_{B_2}(g)=\pi_1(g)X-X\pi_2(g)$ for all $g\in F$, then $c_1=c_2=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $w\in W$, $w\ne e$, and suppose that the last letter $s$ of $w=w's$ is not cancelled in the product $gw$. Then $gw=(gw')s$ belongs to $W$, and the last letter of this reduced word is $s$. Hence $P_B\pi_2(g)\delta_w=P_B\delta_{gw}$ is equal to $v_1(gw')=\pi_1(g)v_1(w')=\pi_1(g)P_B\delta_w$ if $s=t_n^{\pm1}$ with $n\in B$, and both sides are $0$ otherwise. In all other cases $w$ is an initial segment of the reduced word $g^{-1}$. So $\pi_1(g)P_B-P_B\pi_2(g)$ vanishes on $\delta_w$ except if $w$ is one of the finitely many initial segments $w_1,\dots,w_r$ of $g^{-1}$ that belong to $W$. We show that the norm of $P_B$ on the span of $\delta_{w_1},\dots,\delta_{w_r}$ is at most $1$. It is sufficient to see that the vectors $P_B\delta_{w_i}\ne0$ are orthonormal. Let $w_i=w_i's$ and $w_j=w_j's'$ be two of these words, with last letters $s$ and $s'$, such that $w_i$ is shorter than $w_j$. Then $w_i$ is an initial segment of $w_j'$, and so $w_i'^{-1}w_j'$ is a reduced word that begins with $s\ne t_0^{\pm1}$. It does not belong to $\langle t_0\rangle$, and hence $v_1(w_i')$ and $v_1(w_j')$ are orthogonal. This proves the claim, and it holds for the initial segments of every element of $F$. The words $gw_i$ are initial segments of $g$, and if $gw_i=zt_0^k$ with $z\in W$, then $z$ is an initial segment of $g$ too, and $\pi_2(g)\delta_{w_i}=\zeta_2^k\delta_z$. Therefore the norm of $P_B\pi_2(g)$ on the span of $\delta_{w_1},\dots,\delta_{w_r}$ is at most $1$ too. This proves the estimate. The equation for $D_B(gh)$ is clear on $L_0$.

(b) Let $Y=c_1P_{B_1}+c_2P_{B_2}-X$ on $L_0$. Then $\pi_1(g)Y=Y\pi_2(g)$ for all $g\in F$. In particular, $\pi_1(t_0)Y\delta_e=Y\pi_2(t_0)\delta_e=\zeta_2Y\delta_e$, and Lemma~\ref{lem:eig} gives $Y\delta_e=0$, because $\zeta_1\ne\zeta_2$. Hence $Y\delta_w=Y\pi_2(w)\delta_e=\pi_1(w)Y\delta_e=0$ for all $w\in W$, and $X=c_1P_{B_1}+c_2P_{B_2}$ on $L_0$. In particular, $X\delta_{t_n}=c_1\delta_e$ for all $n\in B_1$. Since $B_1$ is infinite and $X$ is bounded, $c_1=0$. In the same way we get $c_2=0$.
\end{proof}

Let $B_1$ and $B_2$ be as in Lemma~\ref{lem:coc}(b). For an operator $T$ on a Hilbert space $H$ and $g\in F$ let
\[
D_T(g)=D_{B_1}(g)\otimes1+D_{B_2}(g)\otimes T,\qquad\pi_T(g)=\begin{pmatrix}\pi_1(g)\otimes1&D_T(g)\\0&\pi_2(g)\otimes1\end{pmatrix}
\]
on $M=(L\otimes H)\oplus(L\otimes H)$. By Lemma~\ref{lem:coc}(a) this is a representation of $F$ with $\|\pi_T(g)\|\le3+2\|T\|$ for all $g\in F$.

Let $F_2$ be the free group with two generators $a$ and $b$. The kernel of the homomorphism $F_2\to\Z$ with $a\mapsto1$ and $b\mapsto0$ is the free group with the generators $t_n=a^nba^{-n}$, $n\in\Z$, and we identify it with $F$. Let $\sigma_T$ be the representation of $F_2$ on $\ell^2(\Z,M)$ that is induced by $\pi_T$; it is given by
\[
(\sigma_T(g)f)(m)=\pi_T(a^{-m}ga^m)f(m)\quad(g\in F),\qquad(\sigma_T(a)f)(m)=f(m-1).
\]
We have $\|\sigma_T(g)\|\le3+2\|T\|$ for all $g\in F_2$.

\begin{proposition}\label{prop:free}
The representations $\sigma_T$ and $\sigma_{T'}$ of $F_2$ are equivalent if and only if $T$ and $T'$ are similar.
\end{proposition}

\begin{proof}
If $RT=T'R$ for an invertible operator $R$, then the orthogonal sum of copies of $1\otimes R$ intertwines $\sigma_T$ and $\sigma_{T'}$. Conversely, let $Z$ be an invertible operator with $Z\sigma_T(g)=\sigma_{T'}(g)Z$ for all $g\in F_2$, and let $(Z_{mn})_{m,n\in\Z}$ be its operator matrix. We use this equation for $g=a^nha^{-n}$ with $h\in F$ and get
\begin{equation}\label{eq:mack}
Z_{mn}\pi_T(h)=\pi_{T'}(a^{-l}ha^l)Z_{mn}\qquad(h\in F,\ l=m-n).
\end{equation}
Let $\begin{pmatrix}\alpha&\beta\\\gamma&\alpha'\end{pmatrix}$ be the operator matrix of $Z_{mn}$ for the decomposition of $M$. Then $\gamma(\pi_1(h)\otimes1)=(\pi_2(a^{-l}ha^l)\otimes1)\gamma$. For $h=t_0$ we have $a^{-l}ha^l=t_{-l}$. So for every $\xi$ the vector $\gamma(\delta_e\otimes\xi)$ is $0$ or an eigenvector of $\pi_2(t_{-l})\otimes1$ for the eigenvalue $\zeta_1$. By Lemma~\ref{lem:eig} there is no such eigenvector, neither for $l\ne0$ nor for $l=0$, because $\zeta_1\ne\zeta_2$. Therefore $\gamma(\delta_e\otimes\xi)=0$, and $\gamma=0$, because the vectors $\pi_1(h)\delta_e$, $h\in F$, span a dense subspace of $L$. The other entries of~\eqref{eq:mack} now give
\begin{equation}\label{eq:abd}
\begin{gathered}
\alpha(\pi_1(h)\otimes1)=(\pi_1(a^{-l}ha^l)\otimes1)\alpha,\qquad\alpha'(\pi_2(h)\otimes1)=(\pi_2(a^{-l}ha^l)\otimes1)\alpha',\\
\alpha D_T(h)+\beta(\pi_2(h)\otimes1)=(\pi_1(a^{-l}ha^l)\otimes1)\beta+D_{T'}(a^{-l}ha^l)\alpha' .
\end{gathered}
\end{equation}
Let $l\ne0$. By the same argument the first two equations give $\alpha=0$ and $\alpha'=0$, and then the third one gives $\beta=0$. So $Z_{mn}=0$ for $m\ne n$, and hence $Z_{00}$ is invertible.

From now on let $m=n=0$. By the first equation in~\eqref{eq:abd} and Lemma~\ref{lem:eig} we have $\alpha(\delta_e\otimes\xi)=\delta_e\otimes R\xi$ with an operator $R:H\to H'$, where $H'$ is the space of $T'$, and hence $\alpha=1\otimes R$. In the same way we get $\alpha'=1\otimes R'$. The operator $Z_{00}^{-1}$ has the same form, and therefore $R$ and $R'$ are invertible. The third equation in~\eqref{eq:abd} says that
\[
D_{B_1}(h)\otimes(R-R')+D_{B_2}(h)\otimes(RT-T'R')=(\pi_1(h)\otimes1)\beta-\beta(\pi_2(h)\otimes1)\qquad(h\in F).
\]
Let $\xi\in H$ and $\eta\in H'$, and let $X$ be the operator on $L$ with $\ip{Xu}v=\ip{\beta(u\otimes\xi)}{v\otimes\eta}$. Then $c_1D_{B_1}(h)+c_2D_{B_2}(h)=\pi_1(h)X-X\pi_2(h)$ for all $h\in F$ with $c_1=\ip{(R-R')\xi}\eta$ and $c_2=\ip{(RT-T'R')\xi}\eta$. By Lemma~\ref{lem:coc}(b) we have $c_1=c_2=0$ for all $\xi$ and $\eta$. Hence $R=R'$ and $RT=T'R$.
\end{proof}

\subsection{Acylindrically hyperbolic groups}
We extend the last proposition to representations that are induced from subgroups.

\begin{lemma}\label{lem:ind}
Let $\Gamma$ be a countable group with a subgroup $\Gamma_0$, let $\tau:\Gamma_0\to F_2$ be a surjective homomorphism, and let $b_0\in\Gamma_0$ be an element with $\tau(b_0)=b$. Suppose that every $y\in\Gamma$ for which there is $m\ge1$ with $y^{-1}b_0^my\in\Gamma_0$ belongs to $\Gamma_0$. For an operator $T$ let $\Sigma_T$ be the representation of $\Gamma$ that is induced by the representation $\sigma_T\circ\tau$ of $\Gamma_0$. Then $\Sigma_T$ and $\Sigma_{T'}$ are equivalent if and only if $T$ and $T'$ are similar.
\end{lemma}

\begin{proof}
The space of $\Sigma_T$ is the orthogonal sum of copies $K_c$ of the space $\ell^2(\Z,M)$ of $\sigma_T$ for the cosets $c\in\Gamma/\Gamma_0$. We choose a representative of every coset, and we choose $1$ for the coset $\Gamma_0$. An element $g\in\Gamma$ maps $K_c$ onto $K_{gc}$ by one of the operators $\sigma_T(\tau(h))$, $h\in\Gamma_0$. Hence $\|\Sigma_T(g)\|\le3+2\|T\|$. On the summand $K=K_{\Gamma_0}$ the restriction of $\Sigma_T$ to $\Gamma_0$ is $\sigma_T\circ\tau$. If $T$ and $T'$ are similar, then $\sigma_T$ and $\sigma_{T'}$ are equivalent, and hence $\Sigma_T$ and $\Sigma_{T'}$ are equivalent.

Conversely, let $Z$ be an invertible operator with $Z\Sigma_T(g)=\Sigma_{T'}(g)Z$ for all $g\in\Gamma$, and let $K'$ be the summand for the coset $\Gamma_0$ in the space of $\Sigma_{T'}$. First we show that $K'$ contains every eigenvector $\eta$ of $\Sigma_{T'}(b_0)$ whose eigenvalue $\zeta$ has absolute value $1$. Let $\eta_c$ be the component of $\eta$ for the coset $c=y\Gamma_0$. If $\eta_c\ne0$, then the cosets $b_0^mc$, $m\ge0$, are not pairwise different, because $\zeta^m\eta_{b_0^mc}=\Sigma_{T'}(b_0^m)\eta_c$ and therefore $\|\eta_c\|\le(3+2\|T'\|)\|\eta_{b_0^mc}\|$ for all $m$. So $b_0^mc=c$ for some $m\ge1$, that is, $y^{-1}b_0^my\in\Gamma_0$. By assumption $y\in\Gamma_0$, and $c=\Gamma_0$.

For a vector $\xi$ in the space $H$ of $T$ let $u_\xi,u_\xi'\in K$ be the functions on $\Z$ that vanish outside of $0$ and have the values $(\delta_e\otimes\xi,0)$ and $(0,\delta_e\otimes\xi)$ at $0$. The only initial segment of $t_0^{-1}$ that belongs to $W$ is $e$, and $P_B\delta_e=0$. By the proof of Lemma~\ref{lem:coc}(a) we have $D_B(t_0)=0$ for all $B$, and hence $D_T(t_0)=0$. Since $b=t_0$, it follows that $\Sigma_T(b_0)u_\xi=\zeta_1u_\xi$ and $\Sigma_T(b_0)u_\xi'=\zeta_2u_\xi'$. Therefore $Zu_\xi$ and $Zu_\xi'$ belong to $K'$ by the first step. The vectors $\sigma_T(g)u_\xi$ with $g\in F_2$ and $\xi\in H$ span a dense subspace of $\ell^2(\Z,(L\otimes H)\oplus0)$, and together with the vectors $\sigma_T(g)u_\xi'$ they span a dense subspace of $K$. Since $K'$ is invariant under $\Sigma_{T'}(\Gamma_0)$ and $\tau$ is surjective, we get $ZK\subseteq K'$. In the same way we get $Z^{-1}K'\subseteq K$. Therefore $Z$ restricts to an invertible operator from $K$ onto $K'$ that intertwines $\sigma_T\circ\tau$ and $\sigma_{T'}\circ\tau$. Hence $\sigma_T$ and $\sigma_{T'}$ are equivalent, and by Proposition~\ref{prop:free} $T$ and $T'$ are similar.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:groups}(b)}]
Let $\psi$ be a continuous homomorphism from $G$ onto an acylindrically hyperbolic group $\Gamma$. It is countable, because $G$ is second countable. By \cite[Theorem~1.2]{Osi16} the group $\Gamma$ contains a proper infinite subgroup that is hyperbolically embedded. By a theorem of Dahmani, Guirardel and Osin \cite[Theorem~2.24]{DGO17} it then also contains a hyperbolically embedded subgroup $\Gamma_0$ that is isomorphic to $F_2\times\Phi$ for a finite group $\Phi$, and by \cite[Proposition~2.10]{DGO17} the group $\Gamma_0\cap y\Gamma_0y^{-1}$ is finite for every $y\in\Gamma\setminus\Gamma_0$. Let $\tau:\Gamma_0\to F_2$ be the projection, and let $b_0$ be the element of $\Gamma_0$ that corresponds to $(b,1)$. If $y^{-1}b_0^my\in\Gamma_0$ for some $m\ge1$, then $\Gamma_0\cap y\Gamma_0y^{-1}$ contains the infinite group that is generated by $b_0^m$, and hence $y\in\Gamma_0$. So the assumptions of Lemma~\ref{lem:ind} are satisfied. If $\Gamma=F_2$, then we take $\Gamma_0=\Gamma$, and we do not need these theorems.

Let $E$ be an analytic equivalence relation on $2^\N$, and let $N_x$ be the operators of Theorem~\ref{thm:nil}. The space of $\Sigma_{N_x}$ does not depend on $x$, and we identify it with $\ell^2$. By Lemma~\ref{lem:ind} the representations $\Sigma_{N_x}\circ\psi$ and $\Sigma_{N_y}\circ\psi$ of $G$ are equivalent if and only if $x\mathrel Ey$. Their norms are at most $5$, and for every $g\in G$ the operator $\Sigma_{N_x}(\psi(g))$ depends continuously on $x$, because $T\mapsto\pi_T(h)$ is Lipschitz continuous for the norms with the constant $2$ for all $h\in F$. So $x\mapsto\Sigma_{N_x}\circ\psi$ is a Borel reduction of $E$ to equivalence of uniformly bounded representations of $G$.
\end{proof}

\subsection{Countable groups that are not amenable}\label{sec:amen}
In this subsection we prove Theorem~\ref{thm:groups}(d). The notation is independent of the previous subsections. We use the construction of \cite{OAI26}: the sparse assignments, the random vectors $v_l$ with the upper estimate in~\eqref{am:eq:rip} for small sets $J$, the operators $A$ and $T$ below and the bound for the differences $T-T^g$, the bounds for single rows of $T$ and single columns of $A-T$ (Lemma~\ref{am:lem:T}(c) for $X=1$), the comparison of the Hilbert--Schmidt norms of a row and of a column of an equivariant operator, and the triangular representations on orthogonal sums. For $c=1$ Lemma~\ref{am:lem:rig} is, up to the constant, \cite[Lemma~2.1]{OAI26}. New are the lower bounds in~\eqref{am:eq:rip} and in Lemma~\ref{am:lem:T}(a), Lemma~\ref{am:lem:rig} for arbitrary equivariant operators $c$, Lemma~\ref{am:lem:comp} with the choice of the parameters, and Proposition~\ref{am:prop:eq}, from which Theorem~\ref{thm:groups}(d) follows.

\subsubsection*{Notation}
In this subsection $G$ is a countable group with the unit element $e$. Let $U(g)\xi(x)=\xi(g^{-1}x)$ on $\ell^2(G;M)$ for a Hilbert space $M$. An operator between such spaces is \emph{equivariant} if it commutes with all $U(g)$. For an operator $X$ let $X^g=U(g)XU(g)^*$, $\partial_gX=X-X^g$ and $\|\partial X\|=\sup_g\|\partial_gX\|$. Let $\iota_x:M\to\ell^2(G;M)$ be the inclusion of the coordinate $x$, and $q_x=\iota_x^*$. If $X:\ell^2(G;M)\to\ell^2(G;M')$ is equivariant, then its matrix satisfies $X[x,y]=q_xX\iota_y=X[gx,gy]$, and hence
\begin{equation}\label{am:eq:two}
\|X\|_2:=\|X\iota_e\|_{\HS}=\|q_eX\|_{\HS}\in[0,\infty],
\end{equation}
where $\HS$ stands for the Hilbert--Schmidt norm. In particular $\|X^*\|_2=\|X\|_2$. The closures of the ranges of $X$ and of $X^*$ are the ranges of equivariant projections $f$ on $\ell^2(G;M')$ and $f'$ on $\ell^2(G;M)$. For an equivariant projection $f$ let $\operatorname{tr}f=\|f\|_2^2=\Tr(q_ef\iota_e)$. If $u$ is the partial isometry in the polar decomposition of $X$, then $\operatorname{tr}f=\|u\|_2^2=\operatorname{tr}f'\le\dim M$. So the trace of the range projection is at most the dimension of the fibre $M$ of the \emph{domain}, also if $M'$ has infinite dimension. For two equivariant projections we have $\operatorname{tr}(f\vee f_1)\le\operatorname{tr}f+\operatorname{tr}f_1$, because $f\vee f_1-f_1$ is the projection onto the closure of the range of $(1-f_1)f$, and the projection onto the closure of the range of the adjoint operator $f(1-f_1)$ is at most $f$.

\subsubsection*{Sparse assignments}
Suppose that $G$ is not amenable. Then $G$ has a finitely generated subgroup $G_1$ that is not amenable. Let $S$ be a finite symmetric set of generators of $G_1$, and let $p\ge2$ be the number of its elements. By Kesten's criterion \cite{Kes59} there is $\rho<1$ such that the average of the right translations by the elements of $S$ has norm at most $\rho$ on $\ell^2(G_1)$, and hence on $\ell^2(G)$, which is a multiple of this representation of $G_1$. For $\ell\ge1$ let $g_1,\dots,g_n$, $n=p^\ell$, be the list of all products of $\ell$ elements of $S$ with multiplicity, and let $r=\lceil n\rho^\ell\rceil+\ell$. Consider the \emph{edges} $(x,l)$, $x\in G$, $1\le l\le n$, from the row $x$ to the column $xg_l$. For finite sets $V,V'\subseteq G$ the number of edges from $V$ to $V'$ is at most $n\rho^\ell(|V||V'|)^{1/2}\le r(|V|+|V'|)$. We give $r$ places to every row and to every column. Then the edges of a finite set, whose rows form the set $V$ and whose columns form the set $V'$, are not more than the places of these rows and columns. By Hall's theorem, for infinite families of finite sets \cite{Hal48}, different edges can be assigned to different places such that every edge gets a place of its row or of its column. So at most $r$ edges are assigned to every row and to every column. Let $R_x$ be the set of all $l$ such that $(x,l)$ is assigned to the row $x$, and let $Q_y$ be the set of all $l$ such that $(yg_l^{-1},l)$ is assigned to the column $y$. So $|R_x|\le r$ and $|Q_y|\le r$.

\subsubsection*{Vectors}
There is an absolute constant $C_0$ such that for $k=\lceil C_0r\log(2n)\rceil$ and $n\ge C_0k$ there are unit vectors $v_1,\dots,v_n\in\C^k$ with
\begin{equation}\label{am:eq:rip}
\tfrac12\sum_{l\in J}|z_l|^2\le\Bigl\|\sum_{l\in J}z_lv_l\Bigr\|^2\le2\sum_{l\in J}|z_l|^2\quad(|J|\le2r),\qquad\frac n{2k}\le\sum_{l=1}^nv_lv_l^*\le\frac{2n}k .
\end{equation}
Indeed, let the coordinates of the vectors $v_l$ be independent random signs, multiplied by $k^{-1/2}$. For a fixed set $J$ the first estimate fails with a probability of at most $e^{C_1r-C_2k}$ with absolute constants $C_1,C_2>0$, by the usual argument with a net in the unit sphere of $\R^J$, and there are at most $(2n)^{2r}$ sets $J$; this is the restricted isometry property of such matrices \cite{BDDW08}. The matrix with the columns $v_l$ is real, so it is sufficient to consider real coefficients $z_l$. The second estimate holds with a probability close to $1$ if $k$ and $n/k$ are sufficiently large, by the standard bounds for the largest and the smallest singular value of the whole matrix \cite{Ver18}. The upper bound in~\eqref{am:eq:rip} also gives
\begin{equation}\label{am:eq:bes}
\sum_{l\in J}v_lv_l^*\le2\qquad(|J|\le2r).
\end{equation}
Let $w=(n/k)^{1/2}$. Since $\frac rn\log(2n)\to0$ and $r\to\infty$ for $\ell\to\infty$, we have $w\to\infty$ and $k\to\infty$, and the condition $n\ge C_0k$ is satisfied for all large $\ell$.

\subsubsection*{The operators $A$, $T$ and $T^c$}
On $H=\ell^2(G;\C^k)$ let
\[
A\xi(x)=\sum_{l=1}^nv_lv_l^*\xi(xg_l),\qquad T\xi(x)=\sum_{l\in R_x}v_lv_l^*\xi(xg_l),\qquad T^c=A-T .
\]
The operator $A$ is equivariant.

\begin{lemma}\label{am:lem:T}
Let $w\ge4$. For all $\xi\in H$ we have
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\frac w3\|\xi\|\le\|T\xi\|\le2w\|\xi\|$ and $\frac w3\|\xi\|\le\|(T^c)^*\xi\|\le2w\|\xi\|$; in particular $\|A\|\le4w$;
\item $\|\partial T\|\le2$;
\item if $X:\ell^2(G;M)\to H$ is equivariant, then $\|q_eTX\|_{\HS}\le2\|X\|_2$; if $X:H\to\ell^2(G;M)$ is equivariant, then $\|XT^c\iota_e\|_{\HS}\le2\|X\|_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By~\eqref{am:eq:rip}, $\|T\xi\|^2=\sum_x\|\sum_{l\in R_x}\ip{\xi(xg_l)}{v_l}v_l\|^2$ lies between $\frac12$ times and $2$ times
\[
\sum_x\sum_{l\in R_x}|\ip{\xi(xg_l)}{v_l}|^2=\sum_y\sum_{l\notin Q_y}|\ip{\xi(y)}{v_l}|^2 .
\]
This is at most $2w^2\|\xi\|^2$, and by~\eqref{am:eq:bes} it is at least $\sum_y(\frac{w^2}2-2)\|\xi(y)\|^2$. Since $\frac12(\frac{w^2}2-2)\ge\frac{w^2}9$ for $w\ge4$, the first claim follows. We have $(T^c)^*\xi(y)=\sum_{l\in Q_y}v_lv_l^*\xi(yg_l^{-1})$, and the second claim follows in the same way, because the edges that are assigned to columns are, seen from the row $x$, the edges $(x,l)$ with $l\notin R_x$.

(b) Let $T_1$ be defined like $T$ with sets $R'_x$ and $Q'_y$ of another assignment with the same bounds. In $(T-T_1)\xi(x)$ only labels in the symmetric difference of $R_x$ and $R_x'$ occur, with coefficients $\pm1$, and seen from the column $y$ only labels in the symmetric difference of $Q_y$ and $Q_y'$. All these sets have at most $2r$ elements. As in~(a) we get $\|(T-T_1)\xi\|^2\le2\sum_y\sum_{l\in Q_y\triangle Q_y'}|\ip{\xi(y)}{v_l}|^2\le4\|\xi\|^2$. The operator $T^g$ has the form $T_1$ for the translated assignment.

(c) Let $b=(XX^*)[x,x]$. This is a positive matrix on $\C^k$ that does not depend on $x$, and $\Tr b=\|X\|_2^2$. By~\eqref{am:eq:rip} we have $\|q_eTX\|_{\HS}^2=\|\sum_{l\in R_e}v_lv_l^*q_{g_l}X\|_{\HS}^2\le2\sum_{l\in R_e}\|v_l^*q_{g_l}X\|^2=2\Tr(b\sum_{l\in R_e}v_lv_l^*)\le4\Tr b$. The second statement is the first one for the adjoint operators, because $(T^c)^*$ has the same form as $T$ with $Q_y$ in place of $R_x$ and $g_l^{-1}$ in place of $g_l$.
\end{proof}

\begin{lemma}[Rigidity]\label{am:lem:rig}
Let $w\ge12$ and $\theta>0$. Let $c:H\to\ell^2(G;M)$ be equivariant and bounded, and suppose that $\theta cT+d$ is equivariant for an operator $d$ with $\|d\|\le B$. Then $\theta w\|c\|_2\le15B\sqrt k$.
\end{lemma}

\begin{proof}
Put $\nu=\theta cT+d-\theta cA=d-\theta cT^c$. This operator is equivariant and bounded. By Lemma~\ref{am:lem:T}(c)
\[
\|\nu\|_2=\|\nu\iota_e\|_{\HS}\le B\sqrt k+2\theta\|c\|_2 .
\]
In particular $\|\nu\|_2<\infty$, and $\|c\|_2\le\|c\|\sqrt k<\infty$. Let $f$ be the equivariant projection onto the closed span of the ranges of $c$ and $\nu$. Then $\operatorname{tr}f\le2k$, and $fd=d$. Hence $\|q_ed\|_{\HS}=\|q_efd\|_{\HS}\le B\|q_ef\|_{\HS}\le B\sqrt{2k}$. By Lemma~\ref{am:lem:T}(a) we have $\|q_ecT^c\|_{\HS}=\|(T^c)^*c^*q_e^*\|_{\HS}\ge\frac w3\|c\|_2$. So
\[
\|\nu\|_2=\|q_e\nu\|_{\HS}\ge\frac{\theta w}3\|c\|_2-B\sqrt{2k} .
\]
Therefore $\theta(\frac w3-2)\|c\|_2\le(1+\sqrt2)B\sqrt k$, and $\frac w3-2\ge\frac w6$.  This gives $\theta w\|c\|_2\le6(1+\sqrt2)B\sqrt k$.
\end{proof}

\subsubsection*{A compactness lemma and the choice of the parameters}
Let $\eta>0$; we may assume that $\eta\le1$. We choose, one after the other for $j=1,2,\dots$, numbers $\gamma_j$, a level $\ell_j$ with the corresponding $k_j$, $w_j$ and operators $T_j,T_j^c,A_j$ on $H_j=\ell^2(G;\C^{k_j})$, and a number $\zeta_j\in(0,1]$. Let $\gamma_j=8^j(1+\sum_{i<j}\gamma_i)$. We choose $\ell_j$ so large that $w_j\ge12$, that $\eps_j:=\gamma_j/w_j$ satisfies
\begin{equation}\label{am:eq:eps}
\eps_j\le\eta2^{-j-1},\qquad\eps_j\le\frac{\zeta_i}{i^2(1+2\gamma_i)}\quad(i<j),
\end{equation}
and that $\sum_{i<j}(1+2\gamma_i)\sqrt{k_i}\le2^{-j}\sqrt{k_j}$. Let $\cT_j=\eps_jT_j$. By Lemma~\ref{am:lem:T}
\begin{equation}\label{am:eq:cT}
\|\cT_j\|\le2\gamma_j,\qquad\|\partial\cT_j\|\le2\eps_j .
\end{equation}
The number $\zeta_j$ is given by the following lemma. It depends only on $j$, $\gamma_j$ and $\cT_j$.

\begin{lemma}\label{am:lem:comp}
There is $\zeta_j\in(0,1]$ with the following property. Let $\sigma\in\{0,\dots,j\}$, and let $h,Y,\beta$ be operators on $H_j$ with $0\le h\le j^2$, $\|\beta\|\le j^2$, $\|\partial h\|\le\zeta_j$, $\|\partial Y\|\le\zeta_j$ and $2^{-\sigma}h\cT_j+\beta=Y$. Then $\Tr(q_eh\iota_e)\le16j^22^\sigma k_j/\gamma_j$.
\end{lemma}

\begin{proof}
Otherwise there are, for every $m\ge1$, a number $\sigma$ and operators $h_m,Y_m,\beta_m$ that satisfy the assumptions with $1/m$ in place of $\zeta_j$, but with $\Tr(q_eh_m\iota_e)>16j^22^\sigma k_j/\gamma_j$. There are only finitely many values of $\sigma$, so we may pass to a subsequence with the same $\sigma$ for all $m$. The norms of the operators are bounded, and we may assume that they converge in the weak operator topology to $h,Y,\beta$. The multiplication from the right by the fixed operator $\cT_j$ and the conjugation by $U(g)$ are continuous for this topology, and norms do not increase in the limit. So $h$ and $Y$ are equivariant, $0\le h\le j^2$, $\|\beta\|\le j^2$ and $2^{-\sigma}h\cT_j+\beta=Y$. We apply Lemma~\ref{am:lem:rig} with $c=h$, $\theta=2^{-\sigma}\eps_j$, $d=\beta$ and $B=j^2$, and we get $2^{-\sigma}\gamma_j\|h\|_2\le15j^2\sqrt{k_j}$. Since $q_eh\iota_e$ is a positive matrix of size $k_j$, $\Tr(q_eh\iota_e)\le\sqrt{k_j}\|h\iota_e\|_{\HS}\le15j^22^\sigma k_j/\gamma_j$. But $\Tr(q_eh_m\iota_e)\to\Tr(q_eh\iota_e)$, because $k_j<\infty$. This is a contradiction.
\end{proof}

\subsubsection*{The reduction}
Let $\cH=\bigoplus_jH_j$, and let $U$ be the orthogonal sum of the representations on the spaces $H_j$. For $s\in\prod_{j\ge1}\{0,\dots,j\}$ let
\[
t_j=2^{-s_j}\cT_j,\qquad D_s(g)=\bigoplus_j\partial_gt_j,\qquad\pi_s(g)=\begin{pmatrix}U(g)&D_s(g)U(g)\\0&U(g)\end{pmatrix}\quad\text{on }\cH\oplus\cH .
\]
Since $\partial_{gg'}t=\partial_gt+(\partial_{g'}t)^g$, this is a representation of $G$. We have $\|D_s(g)\|\le2\sup_j\eps_j\le\eta$ and $\pi_s(g)=\begin{pmatrix}1&D_s(g)\\0&1\end{pmatrix}(U(g)\oplus U(g))$, so $\|\pi_s(g)\|\le1+\eta$. The map $s\mapsto\pi_s(g)$ is norm continuous for every $g$, because $\|\partial_gt_j\|\le2\eps_j$ tends to $0$ for $j\to\infty$, uniformly in $s$. The space $\cH$ carries a countable multiple of the left regular representation. So Theorem~\ref{thm:groups}(d) follows from the next proposition.

\begin{proposition}\label{am:prop:eq}
The representations $\pi_s$ and $\pi_{s'}$ are equivalent if and only if $\sup_j|s_j-s_j'|<\infty$.
\end{proposition}

\begin{proof}
If the supremum is finite, then the orthogonal sum of the operators $\operatorname{diag}(2^{s_j-s_j'},1)$ on $H_j\oplus H_j$ intertwines $\pi_s$ and $\pi_{s'}$. For the converse let $Z=\begin{pmatrix}a&b\\c&d\end{pmatrix}$ be an invertible operator on $\cH\oplus\cH$ with $Z\pi_s(g)=\pi_{s'}(g)Z$ for all $g$, and let $C\ge1$ be a bound for $\|Z\|$ and $\|Z^{-1}\|$. Let $t_j'=2^{-s_j'}\cT_j$, and let $a_{ij}:H_j\to H_i$ and so on be the entries of the four operators. Let $a_{\bullet j}:H_j\to\cH$ be the $j$-th column of $a$. In the following ``$j$ large'' means that $j$ is larger than a number that depends only on $C$. We show that $s_j'-s_j$ is bounded from above in terms of $C$ for large $j$. By exchanging the two representations we get the same for $s_j-s_j'$, and this proves the proposition.

\emph{Equivariant parts.} If we multiply $Z\pi_s(g)=\pi_{s'}(g)Z$ from the right by $U(g)^*$ and compare the entries, we get
\[
c=c^g,\qquad\partial_ga=D_{s'}(g)c,\qquad\partial_gd=-cD_s(g),\qquad\partial_gb=D_{s'}(g)d^g-aD_s(g).
\]
We use $\partial_g(XY)=X\,\partial_gY+(\partial_gX)Y^g$. It follows that the operators
\[
c_{ij},\qquad\delta_{ij}=c_{ij}t_j+d_{ij},\qquad\alpha_{ij}=a_{ij}-t_i'c_{ij},\qquad\nu_{ij}=\varphi_{ij}-t_i'\delta_{ij}\quad\text{with }\varphi_{ij}=a_{ij}t_j+b_{ij}
\]
are equivariant, and that
\begin{equation}\label{am:eq:da}
\partial_ga_{ij}=(\partial_gt_i')c_{ij},\qquad\partial_g\varphi_{ij}=(\partial_gt_i')\delta_{ij}.
\end{equation}
Indeed, $\partial_g(at)=aD_s(g)+D_{s'}(g)ct^g$, so $\partial_g\varphi=D_{s'}(g)(ct^g+d^g)=D_{s'}(g)\delta^g=D_{s'}(g)\delta$ in every column.

\emph{Step 1: $c$ is small.} By Lemma~\ref{am:lem:rig} for the operators $c_{\bullet j}$ and $d_{\bullet j}$ from $H_j$ to $\cH=\ell^2(G;\bigoplus_i\C^{k_i})$, with $\theta=2^{-s_j}\eps_j$ and $B=C$,
\begin{equation}\label{am:eq:c}
\|c_{\bullet j}\|_2\le15C\,2^{s_j}\sqrt{k_j}/\gamma_j\le15C\,4^{-j}\sqrt{k_j}.
\end{equation}

\emph{Step 2: the later blocks.} Let $j\ge2C$. Let $a^>$, $b^>$ and $\varphi^>$ be the columns with the entries $a_{ij}$, $b_{ij}$, $\varphi_{ij}$ for $i>j$, and let $\eps=\sup_{i>j}\eps_i$. By~\eqref{am:eq:cT} and~\eqref{am:eq:da} we have $\|\partial a^>\|\le2C\eps$ and $\|\partial\varphi^>\|\le2\eps\|\delta_{\bullet j}\|\le2C(1+2\gamma_j)\eps$; moreover $\|\varphi^>\|\le C(1+2\gamma_j)$. Let $h=(a^>)^*a^>$, $\beta=(a^>)^*b^>$ and $Y=(a^>)^*\varphi^>$. Then $2^{-s_j}h\cT_j+\beta=Y$, $0\le h\le C^2$, $\|\beta\|\le C^2$, and $\|\partial h\|$ and $\|\partial Y\|$ are at most $4C^2(1+2\gamma_j)\eps\le j^2(1+2\gamma_j)\eps\le\zeta_j$ by~\eqref{am:eq:eps}. Lemma~\ref{am:lem:comp} gives
\begin{equation}\label{am:eq:later}
\sum_{i>j}\|a_{ij}\iota_e\|_{\HS}^2=\Tr(q_eh\iota_e)\le16j^22^{s_j}k_j/\gamma_j\le16j^24^{-j}k_j .
\end{equation}

\emph{Step 3: the earlier blocks.} Let $i<j$. We have $a_{ij}=\alpha_{ij}+t_i'c_{ij}$ and $\|\alpha_{ij}\|\le C(1+2\gamma_i)$. So $\|\alpha_{ij}\iota_e\|_{\HS}=\|q_e\alpha_{ij}\|_{\HS}\le\sqrt{k_i}\,C(1+2\gamma_i)$ by~\eqref{am:eq:two}. With~\eqref{am:eq:c} and $\sum_{i<j}\gamma_i\le8^{-j}\gamma_j$ we get
\begin{equation}\label{am:eq:earlier}
\sum_{i<j}\|a_{ij}\iota_e\|_{\HS}\le C2^{-j}\sqrt{k_j}+\sum_{i<j}2\gamma_i\cdot15C2^{s_j}\sqrt{k_j}/\gamma_j\le31C2^{-j}\sqrt{k_j}.
\end{equation}

\emph{Step 4: the diagonal block.} Since $\|Z(\xi,0)\|\ge C^{-1}\|\xi\|$, we have $C^{-2}k_j\le\|a_{\bullet j}\iota_e\|_{\HS}^2+\|c_{\bullet j}\iota_e\|_{\HS}^2$. By~\eqref{am:eq:c}, \eqref{am:eq:later} and~\eqref{am:eq:earlier} it follows that for large $j$
\begin{equation}\label{am:eq:diag}
\|a_{jj}\iota_e\|_{\HS}\ge\frac1{2C}\sqrt{k_j}.
\end{equation}

\emph{Step 5: comparison of the constants.} Let $j$ be large, and let $\kappa=2^{s_j-s_j'}$. We may assume that $\kappa\le1/(120C^2)$. Let $\alpha=\alpha_{jj}=a_{jj}-t_j'c_{jj}$. By~\eqref{am:eq:c} $\|t_j'c_{jj}\iota_e\|_{\HS}\le2\cdot2^{-s_j'}\gamma_j\cdot15C2^{s_j}\sqrt{k_j}/\gamma_j=30C\kappa\sqrt{k_j}$, and hence
\begin{equation}\label{am:eq:al}
\frac1{4C}\sqrt{k_j}\le\|\alpha\|_2\le2C\sqrt{k_j}.
\end{equation}
We also have
\begin{equation}\label{am:eq:del}
\|\delta_{jj}\|_2\le\|q_ec_{jj}\|_{\HS}\|t_j\|+\|q_ed_{jj}\|_{\HS}\le31C\sqrt{k_j}.
\end{equation}
Let $\theta=2^{-s_j}\eps_j$, so that $t_j=\theta T_j$ and $\theta w_j=2^{-s_j}\gamma_j$. The operator $\nu_1=\nu_{jj}-\theta\alpha A_j$ is equivariant, and since $a_{jj}t_j=\theta\alpha T_j+\theta t_j'c_{jj}T_j$ and $T_j-A_j=-T_j^c$,
\[
\nu_1=-\theta\alpha T_j^c+\theta t_j'c_{jj}T_j+b_{jj}-t_j'\delta_{jj}.
\]
We compute $\|\nu_1\|_2$ by~\eqref{am:eq:two} in two ways. The operators $b_{jj}$ and $d_{jj}$ need not be equivariant; we use only that the operators $q_eb_{jj}$, $b_{jj}\iota_e$ and $q_ed_{jj}$ have rank at most $k_j$ and norm at most $C$, so that their Hilbert--Schmidt norms are at most $C\sqrt{k_j}$.

\emph{The row.} By Lemma~\ref{am:lem:T}(a) $\|q_e\alpha T_j^c\|_{\HS}\ge\frac{w_j}3\|\alpha\|_2$. By Lemma~\ref{am:lem:T}(c) $\|q_et_j'X\|_{\HS}\le2\eps_j\|X\|_2$ for equivariant $X$; we use this for $X=\delta_{jj}$ and for $X=c_{jj}$, where $\theta\|T_j\|\cdot2\eps_j\|c_{jj}\|_2\le2\cdot2^{-s_j}\gamma_j\cdot2\eps_j\cdot15C2^{s_j}\sqrt{k_j}/\gamma_j$. So
\[
\|\nu_1\|_2\ge2^{-s_j}\frac{\gamma_j}3\|\alpha\|_2-60C\eps_j\sqrt{k_j}-C\sqrt{k_j}-62C\eps_j\sqrt{k_j}\ge\frac{2^{-s_j}\gamma_j}{12C}\sqrt{k_j}-2C\sqrt{k_j}.
\]

\emph{The column.} By Lemma~\ref{am:lem:T}(c) $\theta\|\alpha T_j^c\iota_e\|_{\HS}\le2\eps_j\|\alpha\|_2\le4C\eps_j\sqrt{k_j}$ and
\[
\theta\|c_{jj}T_j\iota_e\|_{\HS}\le\theta\bigl(\|c_{jj}A_j\|_2+\|c_{jj}T_j^c\iota_e\|_{\HS}\bigr)\le\theta(4w_j+2)\|c_{jj}\|_2\le75C\sqrt{k_j}.
\]
With $\|t_j'\|\le2\cdot2^{-s_j'}\gamma_j$ and~\eqref{am:eq:del} we get
\[
\|\nu_1\|_2\le4C\eps_j\sqrt{k_j}+150C\,2^{-s_j'}\gamma_j\sqrt{k_j}+C\sqrt{k_j}+62C\,2^{-s_j'}\gamma_j\sqrt{k_j}\le212C\,2^{-s_j'}\gamma_j\sqrt{k_j}+2C\sqrt{k_j}.
\]
We compare the two estimates and multiply by $2^{s_j}/(\gamma_j\sqrt{k_j})$. This gives
\[
\frac1{12C}\le212C\kappa+4C\,2^{s_j}/\gamma_j\le212C\kappa+4C\,4^{-j}.
\]
So $\kappa\ge1/(5200C^2)$ for large $j$, that is, $s_j'-s_j\le\log_2(5200C^2)$.
\end{proof}

\begin{remark}\label{am:rem:unit}
None of the representations $\pi_s$ is equivalent to a unitary representation. So the construction gives again the theorem of \cite{OAI26} for countable groups, with essentially the same proof. Suppose that $\pi_s$ is equivalent to a unitary representation. Then the invariant subspace $\cH\oplus0$ has a closed invariant complement. This is the graph $\{(X\xi,\xi):\xi\in\cH\}$ of an operator $X$ on $\cH$, and its invariance means that $U(g)X+D_s(g)U(g)=XU(g)$, that is, $D_s(g)=\partial_gX$ for all $g$. So the operator $t_j-X_{jj}$ is equivariant for every $j$. We apply Lemma~\ref{am:lem:rig} with $c=1$, $\theta=2^{-s_j}\eps_j$, $d=-X_{jj}$ and $B=\|X\|$. Since $\|1\|_2=\sqrt{k_j}$, we get $4^j\le2^{-s_j}\gamma_j=\theta w_j\le15\|X\|$ for all $j$, a contradiction.
\end{remark}

\section{Questions}\label{sec:quest}

\begin{question}
Let $G$ be a countable group that is not amenable. Is equivalence of uniformly bounded representations of $G$ on $\ell^2$ a complete analytic equivalence relation?
\end{question}

By Theorem~\ref{thm:groups}(b) the answer is positive for acylindrically hyperbolic groups. By Theorem~\ref{thm:groups}(d) the complete $K_\sigma$ equivalence relation is a lower bound for all countable groups that are not amenable. The complete $K_\sigma$ equivalence relation is Borel, so this does not answer the question, and for $G=SL(3,\Z)$ we do not even know whether equivalence of uniformly bounded representations is a Borel relation.

\begin{question}
Is similarity a Borel relation on the set of all subnormal operators on $\ell^2$? Is it a Borel relation on the set of all Toeplitz operators on the Hardy space?
\end{question}

\begin{question}
Is quasisimilarity of operators on $\ell^2$ a Borel relation?
\end{question}

\begin{question}
Is the set of all strongly irreducible operators on $\ell^2$ a Borel set?
\end{question}

\begin{question}
Is there an operator from the classical literature whose similarity class is not a Borel set?
\end{question}

By Theorem~\ref{thm:borel} such an operator is not compact, its square is not $0$, and it does not belong to a Cowen--Douglas class of finite index.

\begin{question}\label{q:semi}
Is every countable commutative semigroup isomorphic to a semigroup of similarity classes of operators on $\ell^2$?
\end{question}

By Theorem~\ref{thm:gamma} the answer is positive for groups, and by Corollary~\ref{cor:cyc} it is positive for separative semigroups and for semigroups with one generator. By Theorem~\ref{thm:univ} it makes no difference whether one asks for bounded operators, for compact operators with cube zero, or for the objects of an arbitrary Banach category. For finitely generated projective modules over algebras without a norm the answer is positive by theorems of Bergman \cite{Ber74} and of Bergman and Dicks \cite{BD78}. Ara and Goodearl \cite{AG12} obtained every countable commutative semigroup as the semigroup of the isomorphism classes of nonzero finitely generated projective modules over the Leavitt path algebra of a separated graph, and they asked in \cite{AG11} whether the natural map from this semigroup to the corresponding semigroup for the $C^*$-algebra of the graph is an isomorphism. If this map is always injective, then by Theorem~\ref{thm:univ} the answer to Question~\ref{q:semi} is positive.

\begin{question}
Is there a Borel map that assigns to every infinite-dimensional closed subspace $X$ of $C[0,1]$ an operator $T_X$ on $\ell^2$ such that $T_X\sim T_Y$ if and only if $X\cong Y$, and such that $T_X\oplus T_Y\sim T_Z$ if $X\oplus Y\cong Z$?
\end{question}

By Corollary~\ref{cor:main}(c) there is a Borel map with the first property, and by Theorem~\ref{thm:univ} there are maps with both properties on every countable set of spaces.

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full
responsibility for its content.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}